\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,fancyhdr,xcolor,booktabs}
\usepackage[left=29mm,right=29mm,top=27mm,bottom=27mm,headheight=16pt,headsep=14pt,footskip=25pt]{geometry}
\definecolor{ink}{HTML}{163249}
\definecolor{accent}{HTML}{00655F}
\definecolor{graytext}{HTML}{495D70}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,pdfauthor={Sebastian Burciu and Sébastien Palcoux},pdftitle={Indices of Frobenius subalgebras in tensor categories}]{hyperref}
\usepackage{bookmark}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\Mod}{\mathcal M}
\newcommand{\kk}{\mathbb C}
\newcommand{\one}{\mathbf 1}
\newcommand{\id}{\mathrm{id}}
\newcommand{\fp}{\operatorname{FPdim}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\add}{\operatorname{add}}
\newcommand{\eps}{\varepsilon}
\newcommand{\githubroot}{https://github.com/sebastienpalcoux/Frobenius-Indices}
\newcommand{\suppcommit}{9596b4821d5fb773b970203b796ce8776dff3470}
\newcommand{\supplink}[2]{\href{\githubroot/blob/\suppcommit/verification/#1}{#2}}
\newcommand{\suppfile}[1]{\supplink{#1}{\texttt{\detokenize{#1}}}}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newtheoremstyle{articlethm}{6pt}{5pt}{\itshape}{}{\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{articlethm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheoremstyle{articlerem}{5pt}{4pt}{}{}{\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{articlerem}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\para}[1]{\par\addvspace{5pt}\noindent\textbf{\color{ink}#1.}\enspace}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-10pt plus -3pt minus -1pt}{6pt plus 1pt}{\normalfont\large\bfseries\color{ink}}}
\makeatother
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\allowdisplaybreaks[2]
\newtheorem{question}[theorem]{Question}
\makeatletter
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-9pt plus -2pt minus -1pt}{5pt plus 1pt}{\normalfont\normalsize\bfseries\color{ink}}}
\makeatother
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\QQ}{\mathbb Q}
\newcommand{\OO}{\mathcal O}
\newcommand{\ii}{\mathrm i}
\newcommand{\bQ}{\overline{\QQ}}

\numberwithin{equation}{section}
\newcommand{\E}{\mathcal E}
\newcommand{\M}{\mathsf M}
\newcommand{\Vect}{\mathrm{Vec}}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\Zc}{\mathcal Z(\C)}
\newcommand{\vv}{\mathbf{j}}
\begin{document}
\thispagestyle{opening}
\begin{center}
{\LARGE\bfseries\color{ink}Indices of Frobenius subalgebras\\[4pt] in tensor categories\par}
\vspace{7pt}
{\large Sebastian Burciu and Sébastien Palcoux\par}
\vspace{5pt}
{\small\itshape\color{graytext}GPT-6.3 Astra assisted with the research and preparation of this manuscript.\\
Complete human verification is pending.\par}
\end{center}

\begin{abstract}
Let $Y\subseteq X$ be a unital inclusion of Frobenius algebras in a complex
fusion category, with $X$ connected. We prove that the Frobenius--Perron
index $\fp(X)/\fp(Y)$ is an algebraic integer. More precisely, it is
totally positive and cyclotomic. We then compare the possible values of
this index with the indices of irreducible finite-depth subfactors.
The two sets agree through $q_{14}=3+2\cos(\pi/7)$. In $(4,q_{14}]$
the five values are the indices of the Haagerup, extended Haagerup,
Asaeda--Haagerup, $3311$ and $2221$ subfactors. We first classify
the possible largest conjugates of totally positive cyclotomic
integers in this interval. To rule out the eight additional values,
we compare left and right multiplication on two rooted graphs and
study spectral weights at primes dividing the index norm.
For one cubic candidate, integrality of two combinations of conjugate
weights reduces the problem to two trees. We show that a tree
forces a pivotal structure on the fusion category in the corresponding
diagonal corner.

We prove a product formula for indices up to categorical Morita equivalence.
It gives subfactor realizations for inclusions in a class closed under
Deligne products, finite group extensions and several other operations.
Besides weakly integral categories and Galois conjugates of unitary categories,
the class contains every categorification of Schopieray's rank-six ring.
Each such categorification admits precisely two braidings. In its
$n$-th Deligne power we count the module categories by rank and obtain
exactly $n+n(n+1)(n+2)/2$ distinct connected indices.

For pivotal dimensions we obtain a spectral integrality theorem, which
extends to counit-preserving inclusions of symmetric special algebras.
For Frobenius--Perron dimensions, the quotient remains integral over $\ZZ$ in a finite tensor
category if the module category of $Y$ is exact and indecomposable. Without exactness every rational
number greater than one occurs at finite depth in the direct-summand sense.
\end{abstract}

\begingroup
\linespread{1}\small
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{1.95em}}
\makeatother
\tableofcontents
\endgroup

\clearpage
\section{Introduction}
If $P$ is an intermediate factor of a finite-depth subfactor $N\subseteq M$, then
$[M:N]/[P:N]=[M:P]$ is an algebraic integer \cite{Bisch,Jones,Popa}. If $N\subseteq M$
is irreducible, $P$ and $M$ give connected algebra objects in the same fusion category.
Ghosh and Palcoux \cite[Speculation 13.22]{GP} asked whether divisibility persists for
Frobenius subalgebras at finite depth.

Let $Y\hookrightarrow X$ be a unital inclusion of Frobenius algebras in a
complex fusion category. Suppose $X$ is \emph{connected}, that is,
$\dim_{\kk}\Hom(\one,X)=1$. Then $Y$ is connected as well.
Writing $|V|=\fp(V)$, we prove that the Frobenius--Perron index
\[
   q=[X:Y]_{\rm FP}=q_{\rm FP}=\frac{|X|}{|Y|}
\]
is an algebraic integer. Indeed, $q$ is the largest eigenvalue of
$FF^{\mathsf T}$, where $F$ is the induction matrix from right
$Y$-modules to right $X$-modules. Moreover, $q$ is totally positive
and cyclotomic (Theorem~\ref{thm:main}).

Which algebraic integers occur? Let $\mathcal I$ be the set of all such
indices as the inclusion and the complex fusion category vary.
Let $\mathcal S$ be the set of indices
of finite-index, finite-depth irreducible $\mathrm{II}_1$ subfactors. The unitary construction gives $\mathcal
S\subseteq\mathcal I$ \cite[\S6.2]{BP}. By the Jones restriction and its categorical
analogue \cite{Jones,BP} the two sets agree up to four, with common values
\[
        4\cos^2(\pi/n)\quad(n=3,4,\ldots),\qquad 4.
\]
Above four, the classification of subfactors uses positivity of the planar algebra inner
products \cite{JMS}. No such positivity is assumed here.

\begin{theorem}\label{main}
Write $q_n=3+2\cos(2\pi/n)$, $h_d=(5+\sqrt d)/2$ and let $\eta$
be the largest root of $E(T)=T^3-8T^2+17T-5$. Then $\mathcal I$
and $\mathcal S$ agree through $q_{14}=3+2\cos(\pi/7)$. More precisely,
\[
 \mathcal I\cap(4,q_{14}]=\mathcal S\cap(4,q_{14}]
     =\{h_{13},\ \eta,\ h_{17},\ q_{12},\ h_{21}\}.
\]
\end{theorem}

Asaeda and Haagerup constructed subfactors of indices $h_{13}$
and $h_{17}$ \cite{AH}. Bigelow, Morrison, Peters and Snyder
constructed the extended Haagerup subfactor of index $\eta$
\cite{BMPS}. The values $q_{12}=3+\sqrt3$ and $h_{21}$ occur for
the $3311$ and $2221$ subfactors, respectively
\cite[Theorem~4.1 and the table in \S1]{JMS}.

\para{Arithmetic candidates}
A connected index is a totally positive cyclotomic integer at least
as large as each of its conjugates. We find exactly twelve such
numbers in $(4,q_{14})$. Besides the five in Theorem~\ref{main}
there are
\[
 q_7,\quad q_8,\quad q_9,\quad q_{10},\quad
 \alpha,\quad q_{11},\quad q_{13},
 \qquad F(\alpha)=0,\quad F(T)=T^3-7T^2+12T-5,
\]
where $\alpha=4.6510934089\ldots$ is the largest root of $F$.
All twelve and the endpoint occur without connectedness
(Corollary~\ref{cor:Jinterval}).
The arithmetic classification in Appendix~\ref{sec:arithmetic}
starts with a bound on the mean square of the conjugates after
translation by two. Expanding at prime divisors of the conductor
reduces the problem to a finite calculation in the real subfield
of $\QQ(\zeta_{420})$ and a short list of exceptional orbits.

\para{The obstruction}
A connected inclusion determines a simple object $m$ between two corners of a
multi-fusion category. The Gram matrices of its two rooted graphs have the same nonzero
eigenvalues, possibly with different multiplicities. If an eigenvalue $z$ is simple on both sides
and has prime norm, then $z$ divides its formal codegree. Crucially, $z$ can be smaller than
the Perron eigenvalue.

For $q=q_7$ or $q_8$ we prove that all eigenvalues above four are simple on both sides.
Ostrik's $d$-number theorem \cite{O} then relates reductions of the characteristic
polynomial at conjugate roots. Reduction modulo $7$ shows that the presence of $q_8$
forces $q_7$ to occur in the same spectrum. Reduction modulo $13$ rules out $q_7$ even
as a secondary eigenvalue.

\para{Repeated eigenvalues}
At $q_9$ we must deal with repeated eigenvalues. An irreducible
representation of a fusion ring is defined over a cyclotomic field,
but its matrices can have noncyclotomic eigenvalues. We prove that
left and right multiplication by $mm^*$ agree outside the eigenspaces
at zero and two. Consequently $mm^*$ acts by a scalar on any block
where it has an eigenvalue outside $\{0,2\}$
(Proposition~\ref{prop:coherence}). We then use the Galois action
on formal codegrees to compare the sums of spectral weights in two
residue classes modulo $17$. Their difference is the reciprocal of
a formal codegree divisible at the chosen prime. Integrality of the
two sums rules out $q_9$.

For $q_{10},q_{11},q_{13}$ and $q_{14}$ the same comparison leaves
room for more complicated branches. We prove that the graphs supporting
the difference between the two multiplication operators have norm
at most two. This suffices to force a cyclotomic spectrum.
We then compare residues modulo $11$, $89$, $233$ and $29$, respectively.

\para{The exceptional cubic}
The number $\alpha$ is the squared norm of the tree with four arms
of lengths $1,1,2,3$. It also occurs as an infinite-depth subfactor
index \cite[Table~4]{TL}. Its field coincides with that of the
extended Haagerup index, since $E(T)=-F(5-T)$. In particular, a
comparison modulo five must account for both cubic orbits.
We use Galois differences of the spectral weights to isolate two
integral traces. Positivity then leaves two possibilities for
these traces, and the adjacency equations leave just two rooted
trees. The last step uses a pivotal structure constructed from
the unique paths in a tree. No pivotal structure on the ambient
category is assumed.

For $15\le n\le23$ we obtain a necessary condition instead
(Proposition~\ref{prop:next}). A connected realization of $q_n$
would require a repeated noncyclotomic eigenvalue above four or
a further cyclotomic orbit with largest member in $(q_{14},q_n)$
outside the sequence $q_m$. The argument at $q_{18}$ illustrates
how two residue comparisons can be combined when one is insufficient.

These results leave open the following question.

\begin{question}\label{quest}
Is $\mathcal I=\mathcal S$? Equivalently, is the Frobenius--Perron dimension of every
connected Frobenius algebra in a complex fusion category the index of a finite-depth
irreducible subfactor?
\end{question}

Section~\ref{root} proves the equivalence by reduction to $Y=\one$. Our second result
limits the possible behavior of $\mathcal I$ in a larger interval.

\begin{theorem}\label{mainlim}
The only possible accumulation points of $\mathcal I\cap(4,6]$ are $5$, $3+2\sqrt2$ and
$6$. For $4<B<3+2\sqrt2$, all but finitely many elements of $\mathcal I\cap(4,B]$ have
the form
\[
                     q_n=3+2\cos(2\pi/n),\qquad n\ge7.
\]
\end{theorem}

In particular, $\mathcal I\cap(4,B]$ is finite for $B<5$. Even one
connected realization of $q_n$ with $n\ge7$ and $n\ne12$ would give a
negative answer to Question~\ref{quest} (Proposition~\ref{accpoints}).

\para{Subfactor realizations}
Suppose the indices in two categories are known to occur for subfactors.
An algebra in their Deligne product can couple the two factors
even when it intersects each trivially. We describe these
couplings using module functors. The resulting dimension formula gives
the following theorem.

\begin{theorem}\label{intro:closure}
Let $\mathfrak C$ be the smallest class of complex fusion categories
containing
\begin{enumerate}
\item all weakly integral fusion categories,
\item all categories Galois conjugate to unitary fusion categories, and
\item all categorifications of the rank-six fusion ring of
Section~\ref{sec:schop},
\end{enumerate}
and closed under tensor equivalence, Deligne products, reversal of the
tensor product, passage to fusion subcategories, categorical Morita
equivalence, dominant tensor images, finite group extensions and
equivariantizations, Drinfeld centers and transport of scalars by
automorphisms of $\kk$. Every connected index in a member of
$\mathfrak C$ belongs to $\mathcal S$.
\end{theorem}

The Galois conjugations may differ from factor to factor. Schopieray's
ring admits no pseudo-unitary categorification. We prove that each
categorification has exactly two braidings, inequivalent and mutually
reverse. In the $n$-th Deligne power, the indecomposable semisimple module
categories of rank $6^k$ are counted by the unsigned Stirling number
$c(n,k)$. Each rank contributes a disjoint set of indices, giving
$n+n(n+1)(n+2)/2$ values in all
(Propositions~\ref{prop:ranks} and~\ref{prop:count}).

\para{Two dimension functions}
For a pivotal structure write $d$ for categorical dimension.
\begin{theorem}[Induction and dimension]\label{thm:main}
Let $Y\hookrightarrow X$ be a unital inclusion of Frobenius algebras in
a complex fusion category, with $X$ connected. Write $F$ for the matrix
of induction of right modules, with inputs indexing the rows.
\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item $q=\rho(FF^{\mathsf T})$ is a totally positive cyclotomic integer. If $q<4$,
then $q=4\cos^2(\pi/n)$ for an integer $n\ge3$.
\item For any pivotal structure with $d(X)\ne0$, one has $d(Y)\ne0$ and
$q_d=d(X)/d(Y)$ is a totally positive cyclotomic integer. For every embedding
$\sigma\colon\mathbb Q(q_d)\to\kk$,
\[
             \sigma(q_d)\in\operatorname{Spec}(FF^{\mathsf T}),
             \qquad 0<\sigma(q_d)\le q.
\]
\end{enumerate}
\end{theorem}

The first assertion recovers the Jones restriction of \cite[Theorem 6.1]{BP}. The second
allows $q_d<1$, even for a unit inclusion in the Yang--Lee category.
Section~\ref{sec:exact} proves the theorem and treats exact denominators in finite
tensor categories. Sections~\ref{root}--\ref{accum} prove Theorems~\ref{main}
and~\ref{mainlim}, with the cyclotomic classification in Appendix~\ref{sec:arithmetic}.
Sections~\ref{sec:morita}--\ref{sec:closure} develop the product
formula and the closure argument. Sections~\ref{sec:schop} and~\ref{sec:center}
complete the proof of Theorem~\ref{intro:closure}.
\para{Beyond the connected case}
For a counit-preserving inclusion of symmetric special Frobenius algebras we prove the
categorical assertion without connectedness (Section~\ref{sec:sym}). In the
pseudo-unitary case the resulting set $\mathcal J$ consists exactly of the cyclotomic
squared norms of finite bipartite multigraphs with an edge. Every such value occurs in a
unitary fusion category (Section~\ref{graphs}). In particular $\mathcal
I\subsetneq\mathcal J$.

Sections~\ref{sec:block}--\ref{sec:bad} test the hypotheses. In a single
nonsemisimple finite tensor category we realize every rational index greater
than one with connected Frobenius algebras. The examples answer
\cite[Speculation 13.22 and Question 9.20]{GP} in the negative.

\para{Supplementary material}
The \supplink{README.md}{verification guide} lists the programs used
in the finite calculations. The \supplink{certificate.json}{computational
certificate} records the root intervals in Proposition~\ref{prop:list}
and the two trees in Lemma~\ref{lem:cubictrees}. Instructions for
reproducing the calculations appear at the end of Appendix~\ref{sec:arithmetic}.

\clearpage
\section{Dimension quotients and induction}\label{sec:exact}
\subsection{Exact denominators}
We work over $\kk$ with tensor categories in the sense of \cite{EGNO}.
Algebras are nonzero and unital. A \emph{Frobenius algebra} $(A,m,\eta,\Delta,\eps)$ is an algebra
equipped with a counital coassociative coalgebra structure for which
$\Delta$ is a bimodule map. It is self-dual with evaluation $\eps m$ and
coevaluation $\Delta\eta$. Equivalently, one can specify a counit whose
product pairing is nondegenerate. Write $i^*$ for the transpose using these
dualities. A \emph{Frobenius subalgebra} in the sense of
\cite[Definition 3.6]{GP} is a unital algebra monomorphism $i\colon Y\to X$
with $i^*i=\id_Y$ and $i^{**}=i$. In particular, $\eps_Xi=\eps_Y$.
Theorem~\ref{thm:main} only uses the unital algebra inclusion.

Let $\C$ be finite. Write $\C_Y$ for the category of right $Y$-modules.
An algebra $Y$ is \emph{exact} if $P\otimes M$ is projective in $\C_Y$ for
every projective $P\in\C$ and every $M\in\C_Y$. When $\C$ is a fusion category this is
equivalent to semisimplicity of $\C_Y$, since the unit is projective.
An algebra is \emph{separable} when multiplication admits a bimodule section.
This implies exactness. Indeed $P\otimes M$ is then a summand of the free
module on the projective object $P\otimes M$ of $\C$.

\begin{proposition}[Dimension over an exact algebra]\label{prop:eg}
Suppose $Y$ is exact and $\C_Y$ is indecomposable. For a right $Y$-module
$M$ and a left $Y$-module $N$ one has
\begin{equation}\label{eq:eg}
              |M\otimes_Y N|=\frac{|M|\,|N|}{|Y|}.
\end{equation}
For every nonzero $Y$-bimodule $Z$, the number
$|Z|/|Y|=\fp_{{}_Y\C_Y}(Z)$ is an algebraic integer.
\end{proposition}
\begin{proof}
The functor $-\otimes_Y N$ to $\C$ is a module functor out of an exact
module category, so it is exact \cite[Proposition 7.6.9]{EGNO}.
The nonnegative additive function $M\mapsto|M\otimes_Y N|$ transforms under
$V\otimes-$ by $|V|$. Add $|M|$ to this function to make it strictly positive.
Uniqueness up to scale \cite[\S2.6]{EG} and subtraction show that the original function
is a multiple of $|M|$. Evaluate at $M=Y$ to obtain \eqref{eq:eg}. The formula
makes $Z\mapsto |Z|/|Y|$ a positive unital character of the dual tensor
category of bimodules, hence its Frobenius--Perron dimension.
\end{proof}
The fusion case of \eqref{eq:eg} is \cite[Lemma 6.1]{EGO}. The bimodule
quotient is explicit in \cite[\S2.7, (4) and Proposition 2.7]{EG}.
For inclusions in a connected algebra see \cite[Lemma 2.2]{Robin}.
In \cite[Exercise 7.16.9(i)]{EGNO} the notation $d(Z)$ denotes the ambient
Frobenius--Perron dimension.

\begin{corollary}\label{cor:fusion}
If $Y$ is a connected Frobenius algebra in a fusion category, then $\C_Y$
is semisimple and indecomposable. Thus $|X|/|Y|$ is an algebraic integer
for every unital inclusion $Y\hookrightarrow X$.
\end{corollary}
\begin{proof}
If $J$ is a nonzero right ideal then $\eps_Y|_J\ne0$, since otherwise the
pairing $\eps_Ym_Y$ vanishes on $J\otimes Y$. The epimorphism $J\to\one$
splits in $\C$. Its section in $Y$ is a nonzero multiple of the unit by
connectedness, so $J=Y$. The simple algebra $Y$ is exact by
\cite[Theorem 7.1]{CSZ}. Its regular module is simple and every module
is a quotient of a free one, proving indecomposability.
\end{proof}
More generally, a connected exact algebra in a finite tensor category has
indecomposable module category since $\End_{\C_Y}(Y)\cong\Hom(\one,Y)$.
This covers Frobenius subalgebras of connected separable Frobenius algebras
by \cite[Propositions A.2--A.3]{Robin}.

\para{Normalization in the connected case}
In a fusion category every unital inclusion $i\colon Y\hookrightarrow X$
of connected Frobenius algebras is a Frobenius subalgebra in the above
sense once $\eps_Y\eta_Y=\eps_X\eta_X=1$. These scalars are nonzero
before normalization, by connectedness and semisimplicity. Indeed, the
unit is the unique copy of $\one$ and the counit is nonzero. Choose a
$Y$-bimodule retraction $E$ of $i$, using Corollary~\ref{cor:fusion}
and \cite[Theorem~2.18]{ENO}. Then $\eps_Y E=\eps_X$, since both forms
agree on the unit. Bimodule linearity gives
\[
 \eps_X m_X(i\otimes\id_X)=\eps_Y m_Y(\id_Y\otimes E),\qquad
 \eps_X m_X(\id_X\otimes i)=\eps_Y m_Y(E\otimes\id_Y).
\]
Thus $i^*=E$ and $E^*=i$.

\para{The dimension field}
For any unital inclusion $Y\hookrightarrow X$ in a finite tensor category,
$|Y|$ and $q$ belong to $\mathbb Q(|X|)$. Any Galois automorphism
fixing $|X|$ fixes the dimensions of all simple constituents of $X$.
Indeed each dimension bounds the moduli of its conjugates. Equality in the
triangle inequality for their sum forces every term to be fixed.
Apply this to the constituents of $Y$ as in \cite[Lemma 2.2]{Robin}.

\subsection{Categorical dimension and the regular character}\label{sec:pivot}
Fix a pivotal structure and let $d$ be the categorical dimension obtained by
closing the rightmost factor, using \cite[(4.8)]{EGNO} with the pivotal map
inserted. For a self-dual object the two pivotal dimensions agree. In
particular the quotient for Frobenius algebras is independent of this choice
of side. We do not assume sphericity.

For a left $Y$-module $N$ with action $\lambda_N$ let
\[
   \chi_N=\tr_N(\lambda_N)\colon Y\longrightarrow\one
\]
be the partial pivotal trace over $N$. Thus $\chi_N\eta_Y=d(N)$. We write
$\chi_Y$ for the character of the left regular module and $\chi_X i$ for
the character of $X$ restricted along an algebra map $i\colon Y\to X$.

\begin{proposition}\label{prop:character}
Let $Y$ be separable in a pivotal tensor category. If a $Y$-bimodule $Z$
satisfies $\chi_Z=c\chi_Y$, then for every right $Y$-module $M$,
\begin{equation}\label{eq:ind}
                 d(M\otimes_Y Z)=c\,d(M).
\end{equation}
If $d(Y)\ne0$, then $c=d(Z)/d(Y)$, an algebraic integer when $\C$ is finite.
\end{proposition}
\begin{proof}
Choose a bimodule section $s$ of $m_Y$ and put $e=s\eta_Y$. The map
\[
 P_{M,N}=(\rho_M\otimes\lambda_N)(\id_M\otimes e\otimes\id_N)
\]
is balanced by bimodule linearity of $s$. For the quotient map $\pi$ to $M\otimes_Y N$
one has $\pi P_{M,N}=\pi$ since $m_Ys=\id$. Thus $P_{M,N}=j\pi$ with $\pi j=\id$.
Its partial trace is $\rho_M(\id_M\otimes(\id_Y\otimes\chi_N)e)$.
By cyclicity $\tr(P_{M,N})=d(M\otimes_Y N)$. Comparing $N=Z$ with $N=Y$
gives \eqref{eq:ind}.
For $N=Z$ the projector is natural in $M$ and right $Y$-linear. Hence
$T_Z=-\otimes_Y Z$ is a direct summand of the exact functor $M\mapsto M\otimes Z$ with action on
$Z$. When $\C$ is finite its Grothendieck matrix, with inputs indexing columns, is integral. Since $d$ is
additive by \cite[Proposition 4.7.5]{EGNO}, if $d(Y)\ne0$ the row of dimensions
is a nonzero left eigenvector for $c$.
\end{proof}

\para{What connectedness gives}
If $Y$ is connected Frobenius, then $\Hom(Y,\one)=\kk\eps_Y$ by self-duality.
Provided $d(Y)\ne0$, every left module $N$ therefore satisfies
\begin{equation}\label{eq:conn}
            \chi_N=\frac{d(N)}{d(Y)}\chi_Y .
\end{equation}
\begin{corollary}\label{cor:pivotal}
Let $Y$ be connected Frobenius in a pivotal finite tensor category with
$d(Y)\ne0$. For every $Y$-bimodule $Z$ and every right $Y$-module $M$,
\[
 d(M\otimes_Y Z)=\frac{d(Z)}{d(Y)}d(M),
 \qquad \frac{d(Z)}{d(Y)}\text{ is an algebraic integer}.
\]
\end{corollary}
\begin{proof}
It remains to prove separability, also a consequence of \cite[Lemma 9.2]{AGP}.
Since $\chi_Y\eta_Y=d(Y)\ne0$, rescale $\eps_Y,\Delta_Y$ inversely to have
$\eps_Y\eta_Y=1$. Then $\chi_Y=d(Y)\eps_Y$. Take $M=N=Y$ in the expression
for the endomorphism $P_{M,N}$ with $e=\Delta_Y\eta_Y$, without assuming $\Delta_Y$ is a section.
The Frobenius identity gives $P_{Y,Y}=\Delta_Ym_Y$. The partial trace
calculation above uses only the expression for $P_{Y,Y}$ and gives
$\tr_Y(P_{Y,Y})=d(Y)\id_Y$ by counitality. Its full trace is $d(Y)^2$.
Since $m_Y\Delta_Y=\beta\id_Y$ by right linearity and connectedness,
cyclicity gives $\beta d(Y)=d(Y)^2$. Thus $\Delta_Y/d(Y)$ is a bimodule
section. Apply \eqref{eq:conn} and Proposition~\ref{prop:character}.
\end{proof}
For related formulas in the braided commutative and modular settings see
\cite[Theorem 1.18]{KO} and \cite[after (3.8)]{FFRS}, respectively.

\subsection{One induction matrix for both dimensions}\label{sec:gram}
Let $\C$ be semisimple, and suppose that the right module categories for a
unital inclusion $Y\hookrightarrow X$ are semisimple. For simple right
$Y$-modules $M_a$, simple right $X$-modules $N_b$ and a dimension character
$\delta$ of $\C$, put
\[
 F_{ab}=[M_a\otimes_Y X:N_b],\qquad
 u_a=\delta(M_a),\qquad v_b=\delta(N_b).
\]
Evaluate $\delta$ on the underlying objects. By adjunction $F_{ab}$ is the
multiplicity of $M_a$ in the restriction of $N_b$. Thus all rows and columns
have finite support.

\begin{lemma}\label{lem:gram}
Suppose $\delta(M\otimes_Y X)=c\,\delta(M)$ for every right $Y$-module $M$. Then
\begin{equation}\label{eq:gram}
          Fv=cu,\qquad F^{\mathsf T}u=v,\qquad FF^{\mathsf T}u=cu.
\end{equation}
In a fusion category, if $u\ne0$ then $c$ is either zero or a totally positive algebraic
integer, and every conjugate lies in $[0,\rho(FF^{\mathsf T})]$.
If $\delta$ is positive, $c=\rho(FF^{\mathsf T})$ in the fusion case and,
in any rank,
\begin{equation}\label{eq:jones}
 c\in\{4\cos^2(\pi/n):n\in\mathbb Z,\ n\ge3\}\ \cup\ [4,\infty).
\end{equation}
\end{lemma}
\begin{proof}
The first two identities express induction and restriction. In finite rank, if $u\ne0$,
$FF^{\mathsf T}$ is integral and positive semidefinite, so each conjugate of
its eigenvalue $c$ is a nonnegative real eigenvalue. If $c\ne0$, none is zero.
A strictly positive $u$ gives the largest eigenvalue.

For positive $\delta$, evaluation at $M=Y$ gives $c=\delta(X)/\delta(Y)>0$.
The bipartite graph of $F$ has a positive eigenfunction $(\sqrt c\,u,v)$ of
eigenvalue $\sqrt c$. Every finite subgraph therefore has norm at most $\sqrt c$.
If $c<4$, each component is finite, since an infinite locally finite connected
graph contains arbitrarily long paths whose norms approach two. On one
component, the finite argument gives that $c$ is the largest of its conjugates
and that they lie in $(0,4)$. Hence the roots of $t^2-(c-2)t+1$ are algebraic
integers with all conjugates on the unit circle. By Kronecker's theorem they
are roots of unity, of order $n\ge3$. The largest conjugate of $c$ is then
$2+2\cos(2\pi/n)$, proving \eqref{eq:jones}.
\end{proof}

\para{When a denominator vanishes}
For $A$ in a pivotal fusion category with $\C_A$ semisimple, apply
\eqref{eq:gram} to $\one\hookrightarrow A$ with $\delta=d$ and $c=d(A)$.
Using the Hermitian inner product and the real matrix $F$, we get
\begin{equation}\label{eq:norm}
      \sum_{N\in\operatorname{Irr}(\C_A)} |d(N)|^2
        =\|F^{\mathsf T}u\|^2
        =d(A)\sum_{V\in\operatorname{Irr}(\C)} |d(V)|^2 .
\end{equation}
Thus $d(A)=0$ forces $d(N)=0$ for every right $A$-module.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Both algebras are connected. Corollary~\ref{cor:fusion} gives semisimplicity of
both module categories. Apply \eqref{eq:eg} and Lemma~\ref{lem:gram} with
$\delta=\fp$. If $d(X)\ne0$, then $d(Y)\ne0$ by \eqref{eq:norm}, since $X$ is
a right $Y$-module. Corollary~\ref{cor:pivotal} now supplies the induction identity
for $\delta=d$. Since $d(Y)\ne0$, the vector $u$ is nonzero. Apply
Lemma~\ref{lem:gram} again to the same $F$. Both $\fp$ and $d$, when defined, are
one-dimensional representations of the fusion ring. Their values lie in cyclotomic
fields by \cite[Corollary 8.53]{ENO}, so the same holds for each quotient.
\end{proof}

\begin{corollary}\label{cor:small}
Under the hypotheses of Theorem~\ref{thm:main}(2), if $q_{\rm FP}<4$ then
$q_d=4\cos^2(\pi r/n)$ for coprime integers $r,n$ with $0<r<n/2$.
\end{corollary}
\begin{proof}
All conjugates of $q_d$ lie in $(0,4)$. The same root-of-unity argument
applies to $t^2-(q_d-2)t+1$, without choosing the largest conjugate.
\end{proof}

\subsection{Symmetry of a connected Frobenius algebra}\label{sec:symmetry}
Let $\C$ be pivotal. A Frobenius algebra $A$ is \emph{symmetric} if the two
maps $A\to A^*$ obtained by currying $\eps_A m_A$ on opposite sides agree
under the pivotal identification of left and right duals. We call $A$ \emph{special}
if $m_A\Delta_A=\beta_A\id_A$ with $\beta_A\ne0$. This implies separability.
We do not include $\eps_A\eta_A\ne0$ in this convention.

\begin{lemma}\label{lem:sym}
In a pivotal fusion category every symmetric special Frobenius algebra $A$
has $d(A)\ne0$. For a connected Frobenius algebra $A$,
\[
           d(A)\ne0\quad\Longleftrightarrow\quad
           A\text{ is symmetric special}.
\]
\end{lemma}
\begin{proof}
For a symmetric Frobenius algebra the two currying maps agree, so the
Frobenius evaluation and coevaluation compute the pivotal closure. Thus
\begin{equation}\label{eq:reg}
 \chi_A=(\eps_A m_A)(m_A\otimes\id_A)(\id_A\otimes\Delta_A\eta_A)
       =\eps_A m_A\Delta_A .
\end{equation}
In the special case $\chi_A=\beta_A\eps_A$ and $d(A)=\beta_A\eps_A\eta_A$.
Compare \cite[Lemmas 3.9 and 3.11, (3.50)]{FRS}.

Suppose now that $A$ is symmetric special and $d(A)=0$.
Separability makes $\C_A$ semisimple. By \eqref{eq:norm} all simple right $A$-modules have
dimension zero. Every right $A$-linear endomorphism of $A$ then has pivotal
trace zero. Indeed, on a simple module summand with multiplicity, its trace
contribution is the ordinary trace on the multiplicity space times the
dimension of the simple module. Choose $a\colon\one\to A$ with $\eps_Aa=1$
by semisimplicity of $\C$. Left multiplication by $a$ is right $A$-linear
and has trace $\chi_Aa=\beta_A\ne0$, a contradiction.

Conversely, if $A$ is connected and $d(A)\ne0$, then $\eps_A$ is proportional
to the regular character by $\Hom(A,\one)=\kk\eps_A$ and $\chi_A\eta_A=d(A)$.
The pairing $\chi_A m_A$ is symmetric. Indeed, by associativity it is
the partial trace of $m_A(\id_A\otimes m_A)$ over the last input.
Rotating the first input around this trace exchanges the two actions
by pivotal cyclicity, which is precisely the equality of the two
currying maps. This is the argument of
\cite[Lemma 3.9(i) and Corollary 3.10]{FRS}, which uses no braiding. Specialness follows from the
calculation in Corollary~\ref{cor:pivotal}.
\end{proof}

\section{Rooted graphs and formal codegrees}\label{root}
\subsection{The two graphs of a connected inclusion}
Let $Y\hookrightarrow X$ be as in Theorem~\ref{thm:main}. Consider the multi-fusion
category of $\C$-module endofunctors of $\C_Y\oplus\C_X$. The summands have distinct
labels $i,j$, even if the module categories are equivalent. We compose from left to
right. Extension of scalars gives a simple object $m:i\to j$, since endomorphisms of the
corresponding $Y$-$X$ bimodule $X$ inject into $\End_X(X)=\kk$. The right adjoint is
restriction. Thus
\[
    A=mm^*,\qquad A'=m^*m,\qquad |A|=q.
\]
Indeed, $A$ corresponds to $X$ as a $Y$-bimodule, so the last identity follows from
Proposition~\ref{prop:eg}. This is the reduction of Burciu--Palcoux \cite[Theorem 6.1
and (6.1)]{BP}.

Pass to the full multi-fusion subcategory generated by $m,m^*$ and both units. Its
diagonal corners are generated by $A$ and $A'$, respectively, since composable words
alternate. Write $\D$ for the first diagonal corner.

The even vertices are $a\in\Irr(\D)$ and the odd vertices are all
simple summands $b$ of the $am$. The unit $\one_i$ is the root.
If $[V:W]$ is the multiplicity of the simple $W$ in $V$, set
\begin{equation}\label{eq:incidence}
 P_{ab}=[am:b],\qquad L=PP^{\mathsf T},\qquad L_{ac}=[aA:c].
\end{equation}
The last equality follows from $[bm^*:c]=[cm:b]$ by rigidity. Thus
$L$ represents right multiplication by $A$ with inputs in the rows.
The graph is connected by generation. Since $(\fp(a))_a$ is a strictly positive eigenvector for $L$
of eigenvalue $q$, the spectral radii of $L$ and the adjacency
matrix are $q$ and $\lambda=\sqrt q$, respectively.
The dual rooted graph uses $m^*$ and the other root. Write
$p(T)=\det(TI-L)$ and let $c(T)$ be the cofactor of the root diagonal
entry of $TI-L$.

We write $\Gamma$ for the first rooted graph. The matrix $P$ can be smaller than the
induction matrix $F$ in Theorem~\ref{thm:main}. It sees only the simple summands reached
by alternating products starting at the root. Both $PP^{\mathsf T}$ and $FF^{\mathsf T}$
have spectral radius $q$.

\para{Reducing to the unit}
The set $\mathcal I$ is unchanged if one requires $Y=\one$
and a Frobenius subalgebra in the sense of \cite{GP}. For a simple block
object $b$, choose $b\simeq b^{**}$, which exists since the two duals of
a simple object are isomorphic by semisimplicity. The internal end $bb^*$
has the usual matrix multiplication. Its evaluation $bb^*\to\one$ defined
using this identification gives a perfect product pairing by the duality
identities. It is nonzero on the unique unit summand. Normalize it to take
value one there. Thus the unit and counit are mutual Frobenius transposes,
and $\one\hookrightarrow bb^*$ realizes $|bb^*|$. Taking $b=m$ gives the
assertion. We will also use this for other odd vertices.

A computation of $q$ only requires the fusion rules in a
corner and the class of the internal end. A Galois conjugate of a unitary
inclusion leaves both the based ring and the multiplicities unchanged.
It cannot produce a new numerical index.

\subsection{Characters at simple eigenvalues}\label{sec:link}
The simple-eigenvalue argument for one corner appears in
\cite[Lemma~3.0.3]{CMS}. We need the interaction of two corners.
The following observation applies to a simple object $m$ between two distinct corners of
any complex multi-fusion category, with the same convention on generation.
\begin{lemma}\label{cyclo}
The two Gram matrices have the same set of nonzero eigenvalues. Every eigenvalue $z$ of
multiplicity one of $L$ is a cyclotomic integer. Its eigenvector normalized to be one at
the root is a ring character of $K_0(\D)$ with values in $\OO_{\QQ(z)}$.
\end{lemma}
\begin{proof}
Let $R$ be the complexified Grothendieck algebra of the generated
linking category. Write $e=[\one_i]$ and $e'=[\one_j]$ for the orthogonal idempotents with
$e+e'=1$. With simples
orthonormal, rigidity makes left multiplication by the dual adjoint
to left multiplication by the original simple. Extend duality conjugate-linearly. The faithful regular
image is closed under adjoints and semisimple. Indeed for any radical
element $x$, the positive operator $x^*x$ is nilpotent, so $x=0$.

\para{The two corners of a single block}
In a simple matrix summand $\End(V)$ of $R$, the corner algebras
are $\End(eV)$ and $\End(e'V)$. The images of $m,m^*$ are matrices
$U:e'V\to eV$ and $W:eV\to e'V$, with products $UW$ and $WU$.
Their nonzero spectra coincide as sets. Right multiplication on a
matrix algebra of size $d$ repeats every eigenvalue at least $d$ times,
once per row. It follows that both Gram matrices have the same nonzero
spectra as sets. Their multiplicities can differ.

A simple eigenvalue $z$ on the first side therefore comes from a scalar
corner $\dim eV=1$ and a character $\chi_z:K_0(\D)\to\kk$ with
$\chi_z(A)=z$. Its values lie in a cyclotomic field by \cite[Corollary~8.53]{ENO}
and are integral as eigenvalues of integral multiplication matrices.
The vector $u_a=\chi_z(a)$ satisfies $Lu=zu$ by~\eqref{eq:incidence} and
$u_{\one_i}=1$. Uniqueness of this normalized solution gives
$u_a\in K=\QQ(z)\subset\mathbb R$. The finite-dimensional
$*$-algebra $eRe$ decomposes orthogonally into matrix summands.
Projection to the scalar summand respects the adjoint, so
$\chi_z(a^*)=\overline{\chi_z(a)}=\chi_z(a)$.
\end{proof}

\para{Formal codegrees}
For a character of degree one the formal codegree is the sum
$f_z=\sum_a|\chi_z(a)|^2$. It is a $d$-number by
\cite[Def.~1.1 and Thm.~1.2]{O}, meaning that its principal ideal
in the ring of all algebraic integers is Galois invariant.

Equivalently, the quotient of any two Galois conjugates of $f_z$ is an algebraic unit.
In particular they have the same value at any fixed nonarchimedean valuation of
$\overline{\QQ}$.

The spectral projection onto $u$ is $\operatorname{adj}(zI-L)/p'(z)$
by the spectral theorem. Its root entry is $1/f_z$, so
\begin{equation}\label{eq:cofactor}
 f_z=\sum_a\chi_z(a)\chi_z(a^*)=u^{\mathsf T}u=\frac{p'(z)}{c(z)}.
\end{equation}

\subsection{Divisibility in the eigenvalue field}
The next lemma uses simplicity in both graphs. The field in which the ideal $(z)$ is
factored matters, since ramification in an extension can destroy square-freeness.

\begin{lemma}\label{lem:link}
Let $m:i\to j$ be a simple object between distinct corners in a complex
multi-fusion category. Use the subcategory generated by $m,m^*$ and both
units. Suppose $z\ne0$ is a simple eigenvalue of right multiplication by
$mm^*$ and by $m^*m$ in the respective complexified diagonal corner rings.
If $(z)$ is square-free in $\OO_{\QQ(z)}$, the first-corner formal codegree
satisfies $f_z/z\in\OO_{\QQ(z)}$. In particular this holds if
$|N_{\QQ(z)/\QQ}(z)|$ is prime.
\end{lemma}
\begin{proof}
The first simplicity hypothesis gives $\dim eV=1$ in the block
above. Since $UW=z\ne0$, we have $W\ne0$ and $(WU)W=zW$.
Thus the second simplicity hypothesis gives $\dim e'V=1$. The entries for
$m,m^*,b,b^*$ in this block are now scalars. By rigidity and reality,
$w_b=(P^{\mathsf T}u)_b=\chi_z(bm^*)=\chi_z(mb^*)$. Hence
\begin{equation}\label{eq:link}
 w_b^2=\chi_z(bm^*)\chi_z(mb^*)=z\chi_z(bb^*),\qquad
 \sum_b w_b^2=u^{\mathsf T}Lu=zf_z.
\end{equation}
At each normalized prime-ideal valuation of $K=\QQ(z)$ we have
$2v(w_b)\ge v(z)\in\{0,1\}$. Since $w_b\in K$, the integer
$v(w_b)$ is at least $v(z)$ when $w_b\ne0$. Thus $w_b/z\in\OO_K$.
We obtain
\begin{equation}\label{eq:mass}
 \boxed{\displaystyle f_z=z\sum_b(w_b/z)^2.}\qedhere
\end{equation}
\end{proof}

Taking $z=q$ gives the normalized Perron weights on $\Gamma$. Indeed, $u_a=|a|$ and
$w_b=|bm^*|$. The first identity of \eqref{eq:link} uses only simplicity of the
eigenvalue on both sides, which holds for $q$ by connectedness. The weights
\begin{equation}\label{eq:weights}
  d_a=|a|,\qquad d_b=\frac{|bm^*|}{\sqrt q},\qquad d_b^2=|bb^*|
\end{equation}
satisfy the adjacency equations for $\lambda=\sqrt q$ and are all at least one. Here
$d_a,d_b$ are graph weights, independent of a pivot. At the root and its unique neighbor
$m$ they are $1$ and $\lambda$.

\subsection{The role of the two hypotheses}\label{sec:examples}

In each example the quotient in Lemma~\ref{lem:link} is $3/2$.
The first example shows where~\eqref{eq:link} can fail. In the second,
that identity holds but does not imply divisibility.

\para{Character calculation}
For a finite group $G$, characters identify the complexified representation
ring with the algebra of class functions under pointwise multiplication.
Thus each conjugacy class contributes one eigenvalue, given by evaluation
on the class. The formal codegree of evaluation at $g\in G$ is the order
of its centralizer $C_G(g)$. Indeed, expand the indicator of the class of
$g$ in the orthonormal basis of irreducible characters and evaluate at $g$.
This gives $1=\sum_{\chi}|\chi(g)|^2/|C_G(g)|$.

\para{Simplicity in the first corner alone}
Let $G=A_5$ act on $\Omega=\{1,2,3,4,5\}$, and put $X_i=\{*\}$, $X_j=\Omega$.
Use the multi-fusion category whose $(r,s)$ corner consists of
$G$-equivariant vector bundles on $X_r\times X_s$. These are families of
complex vector spaces with $G$ acting compatibly on fibers and base.
Products and duals are given by
\begin{equation}\label{eq:examples-bundles}
 (VW)_{xz}=\bigoplus_{y\in X_s} V_{xy}\otimes W_{yz},
 \qquad (V^*)_{yx}=(V_{xy})^* .
\end{equation}
The units are the diagonal line bundles. On each orbit, taking a fiber
identifies bundles with representations of the stabilizer.

Take $m$ to be the trivial line bundle on $\{*\}\times\Omega$, simple by
transitivity. Then $mm^*$ is the permutation representation on $\Omega$.
Its third tensor power contains the regular representation, since $G$
acts freely and transitively on ordered triples of distinct points.
Hence the generated first corner is all of $\operatorname{Rep}(G)$.
The permutation character counts fixed points. It takes the value $2$
precisely on the $3$-cycles, a single class with centralizer of order $3$.
Thus $z=2$ is simple, $(2)$ is square-free in $\ZZ$, and $f_2=3$.

The generated $(j,i)$ corner is $\operatorname{Rep}(H)$ for
$H=\operatorname{Stab}_G(5)=A_4$. Indeed $m^*V$ has fiber $V|_H$ at $5$,
and restricting the regular representation of $G$ gives copies of the
regular representation of $H$. If $P'$ is the incidence matrix for $m^*$,
then $(P')^{\mathsf T}P'$ acts here by the restricted permutation character.
The eight $3$-cycles in $H$ split into two classes of size four.
Hence $2$ has multiplicity two, also for $P'(P')^{\mathsf T}$.

In fact, choose $b:i\to j$ with fiber at $5$ a nontrivial one-dimensional
representation of $H$ modulo its normal Klein four subgroup.
At $g=(123)$ the two fixed
fibers at $5,4$ have inverse primitive cube roots as eigenvalues, since
$(12)(45)$ exchanges these points and conjugates $g$ to $g^{-1}$.
Thus $w_b=-1$ and $\chi_2(bb^*)=2$, so~\eqref{eq:link} would give $1=4$.

\para{Dropping square-freeness}
Use the same construction with $G=S_3$ and two singleton sets.
Take $m$ to be the two-dimensional summand of the permutation representation
on three points complementary to the constants. Its character has values
$2,0,-1$ at the identity, transpositions and $3$-cycles, respectively.
Squaring gives $4,0,1$, the sum of the trivial, sign and two-dimensional
characters. Thus both diagonal corners are full and $z=4$ is simple on
each side. Here $f_4=6$, but $(4)=(2)^2$. The trivial off-diagonal
representation $b$ occurs in $mm^*m$, and $w_b=2$ satisfies
$w_b^2=4$ while $w_b/4=1/2$.

\subsection{The first two levels}
The internal end $A=mm^*$ has one copy of the unit. The following
constraint on its complement uses the two corners of the linking category.

\begin{proposition}\label{two}
If $4<q<3+\sqrt5$, except at $5$ and
$(1+2\cos(2\pi/7))^2$, then $A=\one\oplus a$ for a self-dual simple
$a$. In particular this holds throughout $(4,5)$.
\end{proposition}
\begin{proof}
The invertible summands form the stabilizer
$H=\{g\in\mathrm{Inv}(\D):gm\simeq m\}$, each with multiplicity one.
Their sum is a connected Frobenius algebra with a unital inclusion
in $A$. Indeed the multiplication composes isomorphisms, and projection
onto the identity summand gives a perfect pairing. Hence $q/|H|$
is a connected index. If $|H|=2$ it is strictly between $2$ and
$(3+\sqrt5)/2$, contrary to Theorem~\ref{thm:main}. For $|H|\ge3$
it would have to be one, forcing $q=5$. Thus $H$ is trivial.

Each noninvertible simple has dimension at least $\sqrt2$ by applying
the Jones restriction to its internal end. Since $2+\sqrt5<3\sqrt2$,
a nonsimple complement must have two summands, counted with multiplicity.
Suppose first that the smaller dimension $\alpha$ is below two.
Then $\alpha=2\cos(\pi/n)$ with $n\ge4$. If the two simples are
exchanged by duality then $q=1+2\alpha$ has a negative conjugate.
Indeed $\alpha$ has conjugate $-\alpha$ for even $n$ and
$-2\cos(2\pi/n)$ for odd $n$. Thus a simple $x$ of dimension $\alpha$
in the complement is self-dual.

The matrix of the left action of $x$ on odd vertices is symmetric,
has positive eigenvector $(d_b)_b$ with eigenvalue $\alpha$, and has
a loop at $m$ since $[xm:m]=[A:x]$. Its component at $m$ is a path
with one loop at an end. A double edge, a cycle or two loops would
give norm at least two. A branch would also do so, by taking a path
from the loop to the first branch and two one-edge arms there, with
weights one along the path and $1/2$ on the tips. This also excludes
two ordinary edges at the loop itself.

For $\ell\ge2$ vertices the path recurrence gives
$\alpha=2\cos(\pi/(2\ell+1))$. The weights from the unlooped end
are proportional to $\sin(j\pi/(2\ell+1))$, $1\le j\le\ell$.
Thus at that end $c$ one has $d_c^2=q(2-\alpha)$. Since
$d_c^2=|cc^*|\in\mathcal I$, it is either one or at least two.
For $\ell=2$ this lies in $(1,2)$, and for $\ell\ge4$ it is below
one. For $\ell=3$ it is below two, so it must equal one, giving the
second exceptional value by the sine addition formula.

If both dimensions are at least two, their sum is less than $2+\sqrt5$.
By \cite[Theorem 1.0.5]{CMS}, applied to the simple dimensions, the
only remaining pair besides $(2,2)$ is $|x|=(\sqrt3+\sqrt7)/2$ and
$|y|=2$. Both are self-dual. Since $xm,ym$ contain $m$, rigidity gives
\[
  1\le [xym:m]=\dim_{\kk}\Hom(xy,A)=[xy:x]+[xy:y],
\]
where $x,y$ are distinct self-dual simples. But $[xy:y]=[y^2:x]=0$ since $3-|x|\in(0,1)$.
Thus $x^2$ contains $\one+y$, leaving dimension $(\sqrt{21}-1)/2$,
contrary to the Perron bound on its conjugate.
\end{proof}

\begin{remark}
Both exceptions in Proposition~\ref{two} are necessary. At $5$ take the graded group
algebra in $\mathrm{Vec}_{C_5}$. At $(1+2\cos(2\pi/7))^2$ take $m=U_2$ in
$\mathrm{SU}(2)_5$, where $U_j$ denotes the simple of highest weight $j$. Then
$U_2^2=\one\oplus U_2\oplus U_4$. The strict upper bound is also sharp. For
$m=U_1\boxtimes U_1$ in $\mathrm{SU}(2)_2\boxtimes\mathrm{SU}(2)_3$, the internal end
has dimension $2(3+\sqrt5)/2$ and four simple summands. In the last two examples one may
regard $m$ as an off-diagonal object by using two copies of the regular module category.
\end{remark}

\begin{corollary}[Cyclotomic square root]\label{square}
Among $q\in\mathcal I$ for which $\sqrt q$ belongs to a cyclotomic field, the
possible values in $4<q<(76/33)^2$ are exactly
\[
 \frac{5+\sqrt{21}}2,\quad 5,\quad
 (1+2\cos(2\pi/7))^2,\quad 3+\sqrt5,\quad \frac{7+\sqrt{13}}2 .
\]
\end{corollary}
\begin{proof}
Apply \cite[Theorem 1.0.5]{CMS} to $\sqrt q$, which equals its
\emph{house}, the largest modulus of its conjugates.
The examples in \cite[\S3.1]{CMS} realize the five square roots as
dimensions of objects. These objects are simple, since a reducible
object of dimension greater than two has dimension at least
$1+\sqrt2>76/33$. Use $\one\subseteq VV^*$ for the corresponding
simple $V$. In general only $q$ is known to be cyclotomic.
\end{proof}

\section{The first five connected indices above four}\label{gap}
\subsection{Cyclotomic candidates}
A cyclotomic integer is an algebraic integer in some $\QQ(\zeta_n)$,
where $\zeta_n=\exp(2\pi\ii/n)$. We use the following classification
proved in Appendix~\ref{sec:arithmetic}.

\begin{proposition}\label{prop:list}
Let $y$ be a totally real cyclotomic integer with all conjugates in
$[0,q_{14}]$. If some conjugate exceeds four, its largest conjugate
is one of the following thirteen numbers, listed in increasing order.
Conversely, each of them occurs.
\begin{equation}\label{eq:order}
\begin{aligned}
 q_7<h_{13}<\eta<q_8<q_9<h_{17} &< q_{10}<\alpha<q_{11}\\
                                &< q_{12}<q_{13}<h_{21}<q_{14}.
\end{aligned}
\end{equation}
\end{proposition}

The \supplink{certificate.json}{certificate} gives rational isolating
intervals for all roots of the thirteen polynomials. The program
\suppfile{check_certificate.py} checks these intervals and the order
in \eqref{eq:order}.

We will apply the proposition also to eigenvalues other than the
Perron root. The distinction between a conjugate above four and
the largest one matters here. For instance $3+2\cos(4\pi/13)>4$
is a smaller conjugate of $q_{13}$.

The minimal polynomials of the first six entries, grouped by degree, are
\begin{equation}\label{eq:list}
\begin{aligned}
 Q(T)&=T^2-6T+7, &G(T)&=T^3-8T^2+19T-13,\\
 H(T)&=T^2-5T+3, &E(T)&=T^3-8T^2+17T-5,\\
 H_{17}(T)&=T^2-5T+2, &F_9(T)&=T^3-9T^2+24T-17 .
\end{aligned}
\end{equation}

Each polynomial in~\eqref{eq:list} has exactly one root above four.
For $G,E,F_9$ this follows by checking signs at $0,1,2,3,4,5$.
The largest root of $F_9$ is $q_9$ by the triple-angle identity.
The largest root of $H_{17}$ is $(5+\sqrt{17})/2$, which lies strictly
between $q_9$ and $q_{10}$. The other four largest roots are
\[
                \begin{array}{c|cccc}
                   &G&H&E&Q\\ \hline
                 \text{largest root}&\gamma=3+2\cos(2\pi/7)&(5+\sqrt{13})/2&\eta&3+\sqrt2
                \end{array}
\]
Here $\gamma$ is obtained by summing the seventh roots of unity. The ordering also
follows by isolating the roots of $G,H,E$ in $(4.24,4.25)$, $(4.30,4.31)$ and
$(4.37,4.38)$.

The last quadratic indices $q_{12}$ and $h_{21}$ have polynomials
$T^2-6T+6$ and $T^2-5T+1$, and $q_{14}$ has polynomial
$T^3-10T^2+31T-29$. The other polynomials appear in the proofs below.
In particular, the ordering in \eqref{eq:order} can be checked by
rational root isolation.

To exclude the largest roots of $G$ and $Q$ as indices, we control
the root cofactor $c(T)$ in both graphs. This allows us to use \eqref{eq:cofactor} after
reduction at two primes.

\subsection{A nonvanishing criterion}\label{sec:tree}

In a finite rooted tree choose a path from the root to a leaf.
Each component left on deleting this path is required to be a path
attached at one of its ends to a single vertex of the chosen path.
We call such a component a \emph{pendant arm} and count its length in edges from the
attachment vertex to its tip. Several arms may meet the same vertex of the path.

\begin{lemma}\label{lem:spine}
Let $P$ be the incidence matrix of a finite bipartite tree rooted at an even vertex.
Suppose the tree admits such a path with arm lengths at most four. Over any
algebraically
closed field, if $x$ is an eigenvalue of $PP^{\mathsf T}$ with
$x(x-1)(x-2)(x^2-3x+1)\ne0$, its eigenspace is one-dimensional and
its root cofactor is nonzero. The last factor may be dropped if all
arm lengths are at most three.
\end{lemma}
\begin{proof}
Choose $t^2=x$. Every eigenvector $w$ lifts to the adjacency eigenvector
$(w,t^{-1}P^{\mathsf T}w)$ for $t$. For arm lengths one through four the
determinants of $tI$ minus the arm adjacency matrix are $t$, $x-1$,
$t(x-2)$ and $x^2-3x+1$, by the path recurrence. Each arm is therefore
determined by its attachment value. Propagation along the chosen path
determines all coordinates from the root value. Hence the kernel
of $xI-L$ has dimension one with a generator nonzero at the root.
Its adjugate is a nonzero multiple of the outer product of this generator
with itself by symmetry. This proves the cofactor assertion even when
$x$ is a repeated root of the reduced characteristic polynomial.
\end{proof}

\subsection{The shapes of the two graphs}\label{sec:short}
\begin{proposition}\label{prop:arms}
Suppose $q\in\{\gamma,3+\sqrt2\}$ is a connected index. Each of the two rooted graphs is
a tree admitting a path as in Lemma~\ref{lem:spine}, with all pendant arms of length at
most four.
\end{proposition}
\begin{proof}
Use the weights of \eqref{eq:weights} on either graph. A double edge adjacent to another
edge would give norm at least $\sqrt5$ on a subgraph. Since the root has a single edge,
all edges are simple. By Proposition~\ref{two} the root is followed by $m$ and a single
vertex of weight $q-1$ at depth two, with $m^*$ replacing $m$ on the other side. Thus no
cycle can first be reached before depth two. For $\gamma$ this suffices.

\para{One further level for $q=3+\sqrt2$}
Write $K=\QQ(\sqrt2)$ and $e_b=d_b/\lambda$ for an odd vertex. By Lemma~\ref{lem:link}
and its proof, $e_b\in\OO_K$ since $q$ has norm seven.

Let a bar denote the nontrivial automorphism of $K$. Every conjugate
of $\fp(bb^*)$ has modulus at most $\fp(bb^*)$ by the spectral radius of
its fusion matrix. Thus $|\bar e_b|\le\sqrt{q/\bar q}\,e_b<7e_b/4$.
If $e_b=u+v\sqrt2\le1+\sqrt2$, then $u,v\in\ZZ$ since
$\OO_K=\ZZ[\sqrt2]$. Taking half the sum and $1/(2\sqrt2)$ times
the difference of the two conjugates gives $u,v>-1$, using
$e_b<5/2$. Hence $u,v\ge0$ in this range, and all $e_b\ge1$ since $e_b$ is positive.

At the depth-two vertex the forward $e_b$'s sum to $q-2=1+\sqrt2$. The only possible
split is $1,\sqrt2$. At the neighbor with $e_b=1$ the remaining even weight is
$q-(q-1)=1$. This gives a single even leaf, since its incident edge already accounts for
its full weight equation. Thus a branch at depth two has a pendant arm of length two and
no cycle is reached before depth three.

\para{Paths, cycles and branches}
For an edge issuing from a given vertex, its contribution is the
neighbor's weight divided by the weight at the vertex. Contributions
sum to $\lambda$. A direction containing a path of length $k$ contributes
at least $p_k$, with equality only for a bare arm of this length, where
\begin{equation}\label{eq:arm}
 p_0=0,\qquad p_{k+1}=\frac1{\lambda-p_k},\qquad
 p_k\nearrow r=\frac{\lambda-\sqrt{q-4}}2.
\end{equation}
This follows by applying the weight equation backwards from the tip.
The recurrence is increasing below the smaller fixed point $r$.
Set $h=3$ for $3+\sqrt2$ and $h=2$ for $\gamma$. In both cases
\begin{equation}\label{eq:branches}
 3r>\lambda,\quad 2/\lambda>r,\quad
 2r+p_h>\lambda,\quad r+p_h+p_{h+1}>\lambda .
\end{equation}
For $3+\sqrt2$ one has $3p_1+p_3=3p_4=\lambda$ by $Q(q)=0$.
For $\gamma$ one has $3p_1+p_2>\lambda$ and $3p_3>\lambda$.
These comparisons follow by substitution into~\eqref{eq:arm}, with
rational bounds recorded in \suppfile{check_residues.py}.

If a cycle existed, the first vertex reached on a cycle would receive
at least $p_h$ from the root direction and at least $r$ from each cycle
direction. Indeed, follow the cycle repeatedly in either direction and
apply the same backwards estimate to the lifted weights on arbitrarily
long paths. This contradicts~\eqref{eq:branches}. In the resulting tree
any degree at least four must occur at depth at least $h$ by the first
levels. Its contribution sum is at least $3p_1+p_h$, forcing precisely
the star $(1,1,1,3)$ in the equality case. This star has the required path.

Suppose now that all branches are trivalent. A direction reaching another branch
contributes more than $r$. Indeed at the next branch the two forward contributions have
sum at least $2/\lambda>r$, and the inequality propagates backwards along the
intervening path. Since $3r>\lambda$, all branches lie on a single path. If there are
several branches, the first one reached from the root is an endpoint of this path. At
depth at least $h$ two further branch directions would contradict $2r+p_h>\lambda$, and
at smaller depth one of the two forward arms ends at a leaf by the first-level analysis.

At an internal branch the remaining arm has length less than $h$ by the same inequality.
At the first branch, an arm of length at least $h+1$ is excluded by
$r+p_h+p_{h+1}>\lambda$ if the root has distance at least $h$ from it. Otherwise we
already know the spare arm has length two. At the last branch continue the path along
the longer arm. The shorter one has length at most $h$ by the same comparison.

If the tree has just one branch, the arm ending at the root has maximal length. Indeed
the leaf weight along
an arm of length $k$ is the branch weight times $p_1\cdots p_k$, strictly
decreasing in $k$. Since the root has minimum weight one, the claim follows. Leave the
shortest arm off the path. Its length is at
most four for $3+\sqrt2$ and at most two for $\gamma$ by the comparisons
with $3p_4$ and $3p_3$. A tree without branches is already a path.
\end{proof}

\begin{corollary}\label{cor:both}
Under the hypotheses of Proposition~\ref{prop:arms}, every eigenvalue above four of
either Gram matrix is simple. On either side the root cofactor is nonzero at every
eigenvalue reducing to $-1,5$ modulo seven or $11,6$ modulo thirteen, in the
corresponding residue field.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:spine} in characteristic zero and over algebraic closures of the
residue fields. In characteristic zero the matrices are real symmetric. The excluded
values $0,1,2$ cause no difficulty.

The extra determinant $x^2-3x+1$ is positive for $x>4$ and has residues
$5,4$ at $-1,5$ modulo $7$ and $11,6$ at $11,6$ modulo $13$.
\end{proof}

\subsection{Reflection at the primes seven and thirteen}\label{sec:reflection}

Factor $p=BJ$, where $B$ contains, with multiplicity, the irreducible
factors having a root above four. Every root $z$ of $J$ has all
conjugates in $[0,4]$ by positive semidefiniteness. Thus
$z=2+\xi+\xi^{-1}$ for a root of unity $\xi$. Indeed the roots of
$X^2-(z-2)X+1$ are integral with all conjugates of absolute value one.
Their powers have bounded degrees and bounded integral minimal polynomial
coefficients, so two powers coincide.

\begin{samepage}
\begin{lemma}\label{lem:reflection}
Let $L$ be a rooted Gram matrix~\eqref{eq:incidence} for a simple linking
object in a complex multi-fusion category, and factor $p=BJ$ as above.
Choose a row in the table and a valuation $v$ on $\bQ$ over $\ell$. Suppose the
root cofactor is nonzero modulo $v$ at $a$ and $a'$ whenever these are
eigenvalues after reduction. If a root of $J$ and a root of $B$ both
reduce to $a$, then a root of $B$ reduces to $a'=4-a$ as well.
The last two columns apply whenever $B\mid QGHE$ in~\eqref{eq:list}.
\begin{center}
\begin{tabular}{cccccc}
\toprule
$\ell$ & $a$ & $a'$ & order of $\widetilde\xi$ & possible factor at $a$ & at $a'$\\
\midrule
$7$ & $-1$ & $5$ & $8$ & $Q$ & $G$\\
$13$ & $11$ & $6$ & $12$ & $G$ & none\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}
\end{samepage}
\begin{proof}
Tildes denote reduction. At either residue in the selected row,
$(\widetilde\xi+\widetilde\xi^{-1})^2$ equals $2$ modulo $7$ or $3$
modulo $13$. Thus $\widetilde\xi$ satisfies $X^4+1=0$ or $X^4-X^2+1=0$,
respectively. Hence its order is $8$ or $12$, and the order of $\xi$ is divisible by
four. For any root of unity of order $n$ divisible by four, $-\xi=\xi^{1+n/2}$ is
conjugate to $\xi$, since $\gcd(1+n/2,n)=1$.

Let $J_0$ be the product, with multiplicities, of the factors of $J$ for which the order
of the corresponding root of unity is divisible by four. Thus $J_0(4-T)=\pm J_0(T)$ and
$J/J_0$ is a unit at both residues. Choose a root $z$ of $J_0$ over $a$. Both $z$ and
$z'=4-z$ have unit cofactors. They are simple in characteristic zero, since a repeated
eigenvalue of a real symmetric matrix has zero adjugate. Formula~\eqref{eq:cofactor}
shows that their formal codegrees are conjugate. By the $d$-number property we get
$v(p'(z))=v(p'(z'))$. Write
\[
   p'(z)=B(z)J_0'(z)(J/J_0)(z).
\]
Canceling the equal valuations of $J_0'(z)$ and $J_0'(z')$ gives
\begin{equation}\label{eq:reflect}
 v(B(z'))=v(B(z))>0.
\end{equation}
The strict inequality follows from the shared residue. The last two
columns follow by substitution into~\eqref{eq:list}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} below $q_9$]
Let $q\in\mathcal I\cap(4,q_9)$. The Perron root $q$ of $L$ is
simple, hence cyclotomic by Lemma~\ref{cyclo}, with all conjugates
in $[0,q]$. By Proposition~\ref{prop:list}, $q$ is the largest
root of one of $G,H,E,Q$.
In particular $q\le3+\sqrt2$.
Suppose $q$ is $\gamma$ or $3+\sqrt2$. By Corollary~\ref{cor:both} all eigenvalues above
four are simple on both sides. Each is cyclotomic by Lemma~\ref{cyclo} and has all its
conjugates in $[0,q]$. Proposition~\ref{prop:list} thus gives
\[
                   B\mid QGHE,\qquad Q\mid B\ \text{or}\ G\mid B .
\]
For each prime we fix an extension $v$ of its valuation to $\overline{\QQ}$.

\para{Reduction at seven}
Suppose $Q\mid B$. Its largest root has norm seven, so it divides its formal codegree by
Lemma~\ref{lem:link}.

Since $Q\equiv T(T+1)\pmod7$, its two roots $z_0,z_1$ reduce to
$0,-1$ respectively. Conjugating the divisibility gives $z_0\mid f_{z_0}$.
The $d$-number property now gives $v(f_{z_1})=v(f_{z_0})>0$.
Hence $p'(z_1)=c(z_1)f_{z_1}$ vanishes modulo $v$.
Only one root of $B$ reduces to $-1$, so a root of $J$ does too.
Lemma~\ref{lem:reflection} forces $G\mid B$.

\para{Reduction at thirteen}
We now have $G\mid B$ in either case. By Lemma~\ref{cyclo}, $\gamma$ occurs on both
sides, even if $q>\gamma$. By Corollary~\ref{cor:both} it is simple on both sides, so
Lemma~\ref{lem:link} applies to this root of norm thirteen.

At a valuation over $13$ the roots of $G$ reduce to $0,11,10$
since $G\equiv T(T+2)(T+3)\pmod{13}$. Divisibility at the root over
zero forces positive valuation of the codegree at the root over $11$.
As above, the derivative vanishes there after reduction, so a root
of $J$ lies over $11$. Lemma~\ref{lem:reflection} requires a root of
$B$ over $6$, which is impossible.

This excludes both $q_7$ and $q_8$.
\end{proof}

\subsection{The two multiplication operators at \texorpdfstring{$q_9$}{q9}}\label{sec:graph}

Suppose $q=q_9$ is a connected index. Keep the notation
of Section~\ref{root} and put $t=2\cos(2\pi/9)$, $s=t^2-2$,
$K=\QQ(q)$ and $\lambda=\sqrt q$.

\begin{lemma}\label{startpath}
Both graphs begin with a single path through depth three.
\end{lemma}
\begin{proof}
By Proposition~\ref{two}, $a=A-\one$ is simple with dimension
$q-1$. Write $e_b=d_b/\lambda$ for the normalized weight of an
odd vertex. Since $q$ has norm $17$, Lemma~\ref{lem:link} gives
$e_b\in\OO_K$ and $q e_b^2=|bb^*|$.
Suppose $a$ has several forward neighbors, counted with multiplicity.
Choose one, $b$, with smallest normalized odd weight $e=e_b$.
It cannot be a leaf since $(q-1)/q$ is not integral. Consequently
the adjacency equations give $1\le e\le(q-2)/2<1.27$.
The conjugates of $t$ are $t,s,-t-s$ in cyclic order.
At the other two embeddings, $|e'|<1.5$ and $|e''|<2.6$, since
$qe^2$ dominates the absolute values of its conjugates by~\eqref{eq:weights}.
We have $\OO_K=\ZZ+\ZZ t+\ZZ s$, by taking real elements in
$\ZZ[\zeta_9]=\ZZ[t]+\zeta_9\ZZ[t]$, where $\zeta_n=\exp(2\pi\ii/n)$.
Writing $e=u+vt+ws$, we obtain
\[
 3u=\Tr(e),\qquad 9v=\Tr((2t+s)e),\qquad 9w=\Tr((t+2s)e).
\]
Using $1.532<t<1.533$ gives $|3u|<6$, $-9<9v<18$ and
$-9<9w<18$. Hence $|u|\le1$ and $v,w\in\{0,1\}$.
Only $e=1$ lies in the required interval.

The other even weights incident to $b$ now sum to $q-(q-1)=1$.
Thus $b$ is adjacent to one invertible $g\ne\one$ and $gm\simeq b$.
It follows that $g+ga=gA=bm^*=g+a$. As in the proof of Proposition~\ref{two}, the stabilizer of $a$ is
trivial since $(q-1)^2$ is a unit, a contradiction. The forward
weight sum $q-2$ is positive, so there is exactly one forward edge.
\end{proof}

We give a local argument for the two multiplication operators. The
difference can propagate past a branch only if the two directions
have equal weight to transfer. Positivity of a Gram matrix then
forces the arms carrying the difference to terminate.

\begin{proposition}\label{prop:coherence}
In each generated diagonal category, $A$ acts by a scalar in every
irreducible representation in which it has an eigenvalue outside
$\{0,2\}$. Consequently $A(A-2\one)$ is central in the Grothendieck
ring and every eigenvalue of $L$ is cyclotomic.
\end{proposition}

\begin{proof}
Let $M$ denote the adjacency matrix on all vertices of $\Gamma$,
and let $C$ denote left multiplication by $A$ on both the even and
the odd classes. The matrix $M$ represents right multiplication
by $m+m^*$, with noncomposable products understood to be zero.
Thus $CM=MC$. Both $C$ and $M^2$ are Gram matrices of nonnegative
integral vectors. Indeed, on the even classes $C$ is conjugate to
$PP^{\mathsf T}$ by duality. On the odd classes it is conjugate
by duality to $(P')^{\mathsf T}P'$, where $P'$ is the incidence
matrix of $\Gamma'$. Both graphs are simple of maximum degree four.
A double edge with an adjacent edge or a vertex of degree five
would give squared norm at least five.

Use column vectors and identify vertices with their basis vectors. Put
\[
                            D=C-M^2 .
\]
Call a vertex $v$ fixed if $Dv=0$. The root is fixed. Also $Dw=0$
for the positive Perron vector $w$ of $M$, since its line is
$D$-invariant and the root coordinate of $Dw$ is zero.

\para{Contributions at a vertex}
The contribution of a neighbor $u$ at $v$ is $w_u/w_v$. The
contributions sum to $\lambda$. Put
\[
 g(h)=\frac{1}{\lambda-h},\qquad p_0=0,\quad p_{j+1}=g(p_j),
 \qquad r=\frac{\lambda-\sqrt{q-4}}2 .
\]
A nonbacktracking walk of length $j$ in a given direction implies a
contribution at least $p_j$, by applying the weight equations backwards.
Equality holds for a bare arm of length $j$ ending in a leaf. A direction
starting with a branch contributes at least $b_1=g(2p_1)$, and a
branch at the second step gives at least $b_2=g(b_1)$.

Neither graph has a cycle of length $4,6$ or $8$. On a cycle of
length $l$ choose a vertex nearest the root and normalize its weight
to one. Cut there and solve the path recurrence with endpoints of
weight one. The solution at position $j$ is
$(r^j+r^{l-j})/(1+r^l)$. Extra edges can only increase the
interior weights, since the resolvent of the interior path at
$\lambda>2$ is entrywise nonnegative. By Lemma~\ref{startpath}
the rootward edge contributes at least $p_3$, whereas
\[
 p_3+2\frac{r+r^{l-1}}{1+r^l}
 \ \ge\ p_3+2\frac{r+r^7}{1+r^8}>\lambda
                 \qquad(l=4,6,8).
\]
In particular, both $C$ and $M^2$ have off-diagonal entries at most one.

We record the comparisons used below. Each follows by substitution
of $2.128870<\lambda<2.128871$, obtained from~\eqref{eq:list}.
\begin{equation}\label{ineq}
\begin{aligned}
 p_3+2p_1+p_2&>\lambda,&
 p_2+p_1+g(3p_1)&>\lambda,\\
 p_3+p_1+g(p_1+p_4)&>\lambda,&
 p_3+p_1+g(2p_2)&>\lambda,\\
 2p_3+b_1&>\lambda,&
 p_3+2b_2&>\lambda,\\
 2p_3+g(g(p_1+p_2))&>\lambda,&
 p_3+p_1&<\lambda-g(p_1+p_3)<p_4+p_1 .
\end{aligned}
\end{equation}
For orientation, $p_1,p_2,p_3,p_4$ are approximately
$0.470,0.603,0.655,0.679$, and $b_1,b_2$ are approximately
$0.841,0.776$.

\para{The first nonzero column}
Since $D$ commutes with $M$, at a fixed vertex the columns of $D$
at its neighbors sum to zero. If some column is nonzero, choose
such a vertex $x$ of least depth. Write $\ldots,p,B,x$ for the
end of a shortest path from the root. The vertex $B$ must have
at least two nonfixed neighbors. It is a branch and has depth
at least three, by Lemma~\ref{startpath}. In particular $p$ is fixed.

When $p$ has degree two, all the forward neighbors of $B$ share a
single Gram coordinate for $C$. Indeed let $t_0$ be the vertex
two steps before $p$ along the path. The binary vector representing
$p$ in the Gram matrix $C$ has two nonzero coordinates since
$C_{pp}=2$. One is shared with $t_0$, since $C_{t_0p}=1$.
Each forward neighbor $v$ of $B$ has $C_{pv}=1$ and $C_{t_0v}=0$
by fixedness of $p,t_0$ and the depth difference. All use the
remaining coordinate.

If $B$ has degree four, all three neighbors other than $p$ are
leaves by the first inequality of~\eqref{ineq}. Also $p$ has degree
two by the second. Hence $C$ agrees with $M^2$ between distinct
leaves. Their three columns of $D$ sum to zero, and outside the
three leaf rows and the fixed row $p$ their entries are nonnegative.
It follows that the columns vanish, a contradiction.

Thus $B$ is trivalent. Let $x,y$ be its neighbors other than $p$.
Both have depth one greater than $B$, and $Dx=-Dy$. By symmetry,
\[
                    D_{xx}=D_{yy}=-D_{xy}=d\in\{0,1\}.
\]
Let $U$ consist of the endpoints of two nonbacktracking steps
from $x$ starting away from $B$, and define $V$ from $y$ in the
same way. These sets are disjoint by the cycle bound. Since
$Cx+Cy=M^2x+M^2y$ and the $p$ entry of $Dx$ vanishes,
\begin{equation}\label{transfer}
 Dx=d(x-y)-\sum_{u\in U_0}u+\sum_{v\in V_0}v,
                  \qquad U_0\subseteq U,\quad V_0\subseteq V .
\end{equation}

\para{The case $d=1$}
Here $C_{xy}=0$, so the common-coordinate argument forces $p$
to branch. Write $S$ for the contribution at $p$ from all neighbors
except $B$. Then $S=p_3+p_1$ or $S\ge p_4+p_1$. Indeed $p$ has
depth at least three. Its rootward edge contributes exactly $p_3$
at depth three and at least $p_4$ later. An extra direction contributes
$p_1$ or at least $p_2$.

If $u,v$ are the two contributions at $B$ from $x,y$, then
$S+g(u+v)=\lambda$. The second row of~\eqref{ineq} forces one
direction to be a leaf and the other to be a bare arm of length
at most three. A branch in the first two steps would already
contribute at least $b_2>p_4$. Length three is excluded by the
last comparison in~\eqref{ineq} and the two possibilities for $S$.
Thus $U=V=\varnothing$. By~\eqref{transfer}, $Dx=x-y$, so $Dw=0$
forces $w_x=w_y$. Both vertices are leaves.

\para{The case $d=0$}
Since $Dx\ne0$ and $\langle Dx,w\rangle=0$, each of $U_0,V_0$
is nonempty. Both directions from $B$ therefore extend at least
three steps. By $2p_3+b_1>\lambda$, $x,y$ have degree two.
Write $x_1,y_1$ for their respective forward neighbors.

Suppose $x_1$ branches. Then $y_1$ does not, by $p_3+2b_2>\lambda$.
By $2p_3+g(g(p_1+p_2))>\lambda$, the only forward neighbors of
$x_1$ are two leaves. Normalize $w_B=1$. Each of these leaves has
weight $h=1/(\lambda(q-3))$, and $w_x=b_2$. The unique weight in
$V$ is $(q-1)w_y-\lambda$. For the two sums in~\eqref{transfer} to
have equal weight, the contribution of $p$ at $B$ must be
\[
             \lambda-b_2-\frac{\lambda+jh}{q-1},
                           \qquad j=1,2 .
\]
For $j=1$ this lies in $(0.662,0.664)$, strictly between $p_3$ and
$p_4$. For $j=2$ it is below $0.58<p_3$. Neither is possible,
since the rootward contribution is $p_3$ at depth three and at least
$p_4$ later. The same argument applies to $y_1$.

Thus $U=\{x_2\}$ and $V=\{y_2\}$, so $Dx=y_2-x_2$. We show that
neither of the arms in the diagram can extend any farther.
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(182,65)
\color{ink}\linethickness{.7pt}
\put(8,32){\line(1,0){40}}
\put(48,32){\line(2,1){34}}
\put(48,32){\line(2,-1){34}}
\put(82,49){\line(1,0){90}}
\put(82,15){\line(1,0){90}}
\put(8,32){\circle*{4}}\put(48,32){\circle*{4}}
\multiput(82,49)(45,0){3}{\circle*{4}}
\multiput(82,15)(45,0){3}{\circle*{4}}
\put(8,22){\makebox(0,0){$p$}}
\put(48,22){\makebox(0,0){$B$}}
\put(82,59){\makebox(0,0){$x$}}
\put(127,59){\makebox(0,0){$x_1$}}
\put(172,59){\makebox(0,0){$x_2$}}
\put(82,5){\makebox(0,0){$y$}}
\put(127,5){\makebox(0,0){$y_1$}}
\put(172,5){\makebox(0,0){$y_2$}}
\end{picture}
\end{center}
\noindent Write $X_3,Y_3$
for the sums of the neighbors of $x_2,y_2$ other than $x_1,y_1$,
respectively. Commutation gives $Dx_1=MDx=-Dy_1$, whence
\[
 Cx_1=x_1+y_1+B+Y_3,\qquad Cy_1=x_1+y_1+B+X_3.
\]
The quadratic form of $C$ vanishes on $x_1-y_1$. Since $C$ is
positive semidefinite, $Cx_1=Cy_1$. The two sums $X_3,Y_3$ have
disjoint supports by the exclusion of cycles of length at most eight,
so both vanish. The two arms terminate after three edges.
Commuting once more gives $Dx_2=y-x=-Dy_2$.

\para{Passage to the spectrum}
In either case all the columns on the two terminal arms are supported
on those arms and have been determined. Choose a nonfixed vertex of
least depth outside the arms already treated. Each treated pair meets the remaining graph at a fixed trivalent
attachment with just one incident edge outside the pair. A shortest
path to the chosen vertex avoids the pair and its attachment.
Iteration exhausts the graph.

Every eigenvector of $M$ of eigenvalue $\mu$ with $\mu^2\notin\{0,2\}$
takes identical values on the two arms in each pair. Indeed, the path
matrices on one or three vertices have spectra contained in
$\{0,\sqrt2,-\sqrt2\}$, so the common attachment value uniquely
determines the entries on either arm. Thus $D$ kills every such
eigenvector.

An eigenvector for right multiplication by $A$ on the even classes
with eigenvalue $z\notin\{0,2\}$ extends to an eigenvector of $M$
of eigenvalue $\sqrt z$ by adjoining the odd part $P^{\mathsf T}v/\sqrt z$
to its even part $v$. Left multiplication therefore acts on it by $z$
as well. In a simple matrix block of the complexified ring with
such an eigenvalue, take a nonzero row $\ell$ satisfying $\ell A=z\ell$.
For every column $v$, the matrix $v\ell$ is a right eigenvector.
Thus $Av=zv$ for every $v$. The resulting scalar is cyclotomic by
taking the trace and applying \cite[Theorem~8.51]{ENO}. In every
remaining block $A$ is diagonalizable with spectrum in $\{0,2\}$,
since $L$ is symmetric. Hence $A(A-2\one)=0$ there. This proves both
claims.
\end{proof}

\subsection{The spectral weights modulo seventeen}\label{sec:17}

The program \suppfile{check_q9.py} verifies the graph inequalities
of Section~\ref{sec:graph} and the residue calculations below.
The following observation lets us compare residues even when the
eigenvalues have different multiplicities. As usual, $\tau$ denotes
the coefficient of the unit in the Grothendieck ring.

\begin{lemma}\label{lem:fieldweight}
Let $\D$ be any complex fusion category and $A=A^*$ an object.
For each eigenvalue $z$ of multiplication by $A$ let $w_z$ be the
root entry of its spectral projection. Then
\[
  w_z\in\QQ(|\D|)\cap\QQ(z),\qquad
  w_{\sigma z}=\sigma(w_z)\qquad
  (\sigma\in\operatorname{Gal}(\overline{\QQ}/\QQ)).
\]
At a fixed prime over a rational prime $p$, the sum of the $w_z$
over all distinct eigenvalues reducing to a given residue is integral
at that prime.
\end{lemma}

\begin{proof}
Write $f_E$ for the formal codegree of an irreducible representation
$E$ of the complexified Grothendieck ring. By
\cite[Proposition~7.2, (7.5)]{BP}, for each $\sigma$ there is an
object containing $\one$ whose class acts on every $E$ by the
scalar $f_E/\sigma(f_E)$. If $\sigma$ fixes $|\D|$, the formal
codegree of the Frobenius--Perron character, this object has
dimension one and is therefore $\one$. It follows that
$f_E\in\QQ(|\D|)$ for every $E$.

The trace decomposition $\tau=\sum_E\operatorname{Tr}_E/f_E$
follows by restricting $\tau$ to each simple matrix block. There
it is a multiple of the ordinary trace, with reciprocal multiplier
$f_E$ by the definition of the formal codegree. Thus for the
spectral idempotent $e_z$ of $A$ we get
\[
                w_z=\tau(e_z)=\sum_E m_{E,z}/f_E
\]
where $m_{E,z}$ is the multiplicity of $z$ on $E$. This proves
membership in $\QQ(|\D|)$. Interpolation gives Galois equivariance
and hence membership in $\QQ(z)$. Over a valuation ring containing
all eigenvalues, factor the minimal polynomial into the product of
the linear factors over the specified residue and the complementary
product. They are coprime after reduction. The Chinese remainder
theorem expresses the sum of the corresponding $e_z$ as a polynomial
in $A$ with integral coefficients in that valuation ring.
Applying $\tau$ proves the last assertion.
\end{proof}

\begin{proof}[Exclusion of $q_9$]
Suppose $q_9\in\mathcal I$ and keep the notation of the preceding
subsection. The first diagonal category has $|\D|\in K$ by
Lemma~\ref{cyclo}. Fix a prime over $17$. By
Proposition~\ref{prop:coherence} the entire spectrum of $L$ is
cyclotomic. The largest root of $H_{17}$ exceeds $q_9$, so $H_{17}$ cannot
occur in the characteristic polynomial. Among the other five
polynomials in~\eqref{eq:list} only
$F_9$ has a root over $10$ or $11$, since their values reduce as follows.
\[
\begin{array}{c|rrrrr}
       &Q&G&H&E&F_9\\ \hline
10     &13&3&2&8&0\\
11     &11&15&1&1&13
\end{array}
\qquad
 F_9(T)\equiv T(T-10)(T+1)\pmod{17}.
\]
Write $z_0,z_{10},z_{16}$ for the roots of $F_9$ according to their
residues. By Proposition~\ref{prop:list} every other eigenvalue over
$10$ or $11$ has all conjugates in $[0,4]$. It is therefore
$2+\xi+\xi^{-1}$ for a root of unity $\xi$.

The reductions of such $\xi$ have order exactly sixteen. Indeed,
$10$ and $11$ are roots of $(T-2)^4-4(T-2)^2+2$ modulo $17$,
so $\bar\xi^4+\bar\xi^{-4}=0$. Thus the original orders are
$16\cdot17^k$, $k\ge0$. For each eigenvalue $z$ of this kind,
$\QQ(z)\cap K=\QQ$ by coprimality of conductors. Its weight is
rational by Lemma~\ref{lem:fieldweight}. A Galois automorphism acting
on sixteenth roots by a suitable odd power and fixing the $17$-power
roots bijects these eigenvalues over $10$ with those over $11$.
Indeed the two primitive sixteenth roots over each residue are
inverse to one another, and reduction kills the $17$-part.
The bijection preserves the weights.

Subtracting the two integral sums of Lemma~\ref{lem:fieldweight}
therefore shows that
\[
           \sum_{z\equiv10}w_z-\sum_{z\equiv11}w_z
                 =w_{z_{10}}=\frac1{f_{z_{10}}}
\]
is integral at the chosen prime. Here the last equality uses
simplicity of the Perron eigenvalue and its conjugates. But
$N_{K/\QQ}(q_9)=17$, so Lemma~\ref{lem:link} gives
$z_0\mid f_{z_0}$. The $d$-number theorem \cite[Theorem~1.2]{O}
gives the same positive valuation for $f_{z_{10}}$. This is a
contradiction.
\end{proof}

\subsection{The initial path at the five remaining candidates}
The indices $h_{17}$, $q_{12}$ and $h_{21}$ are realized by subfactors.
By \eqref{eq:order} we have five candidates left to exclude,
\begin{equation}\label{eq:remaining}
             q_{10},\quad \alpha,\quad q_{11},\quad q_{13},\quad q_{14}.
\end{equation}
Their norms are $11,5,89,233,29$, respectively. Suppose one of them
is a connected index $q$. Use the graphs of Section~\ref{root}
and write $K=\QQ(q)$, $\lambda=\sqrt q$ and $f=|\D|$.
For every odd vertex $v$ put $g_v=d_v/\lambda$.
By Lemma~\ref{lem:link} and \eqref{eq:weights},
\[
 g_v\in\OO_K,\qquad qg_v^2=|vv^*|,\qquad f=q\sum_v g_v^2\in K .
\]

\begin{lemma}\label{path}
For every value in \eqref{eq:remaining}, both graphs of a putative
realization are paths through depth three.
\end{lemma}
\begin{proof}
We work in either graph. The graph is simple and has maximum degree at most
four. A multiple edge together with an adjacent edge, or a vertex
of degree five, would give squared norm at least five, while an
isolated double edge gives four. By Proposition~\ref{two},
$A=\one+a$ with $a$ simple of dimension $q-1$. Suppose $a$ has
two or more forward neighbors. Choose one, $v$, minimizing $e=g_v$.
It cannot be a leaf, since $(q-1)/q$ is not integral. The other
even neighbors of $v$ have total dimension $h=1+q(e-1)\ge1$.
The sum of the normalized forward weights at $a$ is $q-2$, so
\begin{equation}\label{branchtest}
 1\le e\le(q-2)/2,\quad
 |\sigma(e)|\le e\sqrt{q/\sigma(q)},\quad
 |\sigma(h)|\le h
\end{equation}
for all embeddings. Here $qe^2=\fp(vv^*)$, and Frobenius--Perron
dimensions dominate their conjugates.

We give details of the small integral lattice tests in
\eqref{branchtest}. For $q=q_{10}$ write $e=i+j(1+\sqrt5)/2$.
Subtracting the two embeddings gives $|j|<2$ and the interval
leaves only $e=1$. For $q=q_p$ with $p=11,13$, set $d=(p-1)/2$
and $D_i=2\cos(2\pi i/p)$. The $D_i$, $1\le i\le d$, form an
integral basis, since they sum to $-1$ and span the real
cyclotomic integers. The matrix $(D_{ij})$ has inverse
$((D_{ij}-2)/p)$ by summing the roots of unity. Thus each coefficient
of $e$ has absolute value at most
\[
 \frac{q-2}{2p}\sum_{j=1}^d (2-D_{ij})\sqrt{\frac{q}{3+D_j}}<3.
\]
Testing \eqref{branchtest} on the $5^d$ vectors leaves only the
all-minus-one vector, representing $1$. These inequalities are
checked with rational bounds in \suppfile{path_residues.py}.

For $q=\alpha$, the ring of integers is $\ZZ[q]$ as proved at
the start of Section~\ref{sec:cubicweights}. The bounds on the
other two embeddings in \eqref{branchtest} are $2.18$ and $3.63$.
Lagrange interpolation, as in Lemma~\ref{lem:cubictrees} below,
bounds the coefficients in the basis $1,q,q^2$ by $18,23,7$,
respectively. The test in \suppfile{cubic_graphs.py} leaves only
$e=1$, even without the bound on $h$.

For $q=q_{14}$ put $t=q-3$. Its field is the maximal real subfield
of the seventh cyclotomic field and has integral basis $1,t,t^2-2$.
The matrix of their embeddings has determinant $\pm7$.
The three roots of $T^3-10T^2+31T-29$ lie respectively in
$(4.80193,4.80194)$, $(3.44504,3.44505)$ and $(1.75302,1.75303)$.
Applying the inverse embedding matrix to the bounds on $e$ in
\eqref{branchtest} bounds all three coefficients strictly by two
in absolute value. The same inequalities on the resulting $27$
triples leave only $e=1$. The bounds and the test are reproduced in \suppfile{local_checks.py}.

In every case $h=1$ gives an invertible $g\ne\one$ with $gm=v$
and $ga=a$, since $gA=vm^*=g+a$. Let $S$ be the stabilizer of
$a$. Its sum of invertibles in $aa^*$ is a connected Frobenius
subalgebra, since the products compose isomorphisms and projection
onto the unit pairs inverse summands perfectly. Thus
$(q-1)^2/|S|$ is an algebraic integer by Theorem~\ref{thm:main}.
Also $|S|\le q-1$, since the distinct $gm$ for $g\in S$ are
summands of $am$ and the stabilizer of $m$ is trivial.
Taking norms gives $|S|^{[K:\QQ]}\mid N_{K/\QQ}(q-1)^2$.
The absolute norm of $q-1$ is one except at $q_{10}$ and $q_{14}$,
where it is five and seven, respectively. In the two exceptional
cases $|S|>1$ would therefore imply $|S|\ge5$, whereas $|S|\le q-1<4$.
Thus $|S|=1$ in every case, a contradiction.
\end{proof}

\subsection{Cyclotomicity beyond the Perron eigenvalue}\label{sec:local}

\begin{proposition}\label{prop:alpha-local}
For each of the five numbers in \eqref{eq:remaining}, a realization forces
every eigenvalue of both Gram matrices to be cyclotomic.
\end{proposition}

We give a common proof. Its starting point is the comparison of left
and right multiplication in Proposition~\ref{prop:coherence}. At the upper
end of our interval the comparison must allow affine Dynkin diagrams.
The relevant norm bound is therefore non-strict.

\subsubsection{The two operators}
Fix either graph and denote the positive eigenvector of
\eqref{eq:weights} by $w$. Identify vertices with coordinate columns.
The adjacency matrix $M$ acts by right multiplication by $m+m^*$.
Let $C$ act by left multiplication by $A$ and put $D=C-M^2$.
Duality identifies the even block of $C$ with $L$ and the odd block
with $(P')^{\mathsf T}P'$ for the incidence matrix $P'$ of the other
graph. Thus both $C$ and $M^2$ are Gram matrices of nonzero binary
vectors. Call a vertex $v$ \emph{fixed} if $Dv=0$. We have
\[
             DM=MD,\qquad Dw=0.
\]
The first identity is associativity. For the second, $D$ preserves
the Perron line and its root row vanishes. At any fixed vertex the
columns of $D$ at its neighbors sum to zero. Starting at the root,
Lemma~\ref{path} therefore gives four fixed vertices.

We will cover the nonfixed vertices by sets $S$ with three properties.
\begin{enumerate}
\item The columns $Dv$ for $v\in S$ are supported on $S$.
\item Each vertex outside $S$ adjacent to $S$ is fixed and has at
most one neighbor outside $S$.
\item The graph induced on $S$ has norm at most two.
\end{enumerate}
Here and below a graph norm means the spectral radius of its
adjacency matrix. To see why these properties suffice, take
$M\xi=\mu\xi$ with $|\mu|>2$. Then $M D\xi=\mu D\xi$ and $D\xi$
vanishes at every fixed vertex by symmetry. Its restriction to any
such $S$ satisfies the same eigenvalue equation on the induced
graph, by the second property, so it vanishes by the third.
This argument allows the sets to overlap. The first two properties
are preserved under unions and will be used to continue the construction.

\subsubsection{Geometry near a branch}
The contribution at a vertex $v$ from a neighbor $u$ is $w_u/w_v$.
The contributions sum to $\lambda$. Put
\[
 g(t)=\frac1{\lambda-t},\qquad p_0=0,\quad p_{j+1}=g(p_j),\qquad
 r=\frac{\lambda-\sqrt{q-4}}2,\qquad b_i=g^i(2p_1),
\]
where powers of $g$ denote iteration. A nonbacktracking walk of
length $j$ gives a lower bound $p_j$ in that direction, by reading
the weight equations backwards. A path of $j$ edges ending in a
leaf with no intermediate branch, called a bare arm, contributes
exactly $p_j$. If the first branch is $i$ steps away, the contribution
is at least $b_i$. Since $p_j\uparrow r$ and $b_i\downarrow r$,
any contribution below $r$ determines a bare arm.

For clarity, all decimal inequalities used in the proof are strict
rational bounds. They follow by interval substitution using the
following brackets for $\lambda$, certified by polynomial signs.
The script \suppfile{local_checks.py} verifies the comparisons.
\[
\begin{array}{c|ccccc}
 q&q_{10}&\alpha&q_{11}&q_{13}&q_{14}\\ \hline
 \text{lower}&2.1489611&2.15663937&2.1639101&2.18424175&2.1913324110\\
 \text{upper}&2.1489612&2.15663939&2.1639102&2.18424176&2.1913324111
\end{array}
\]

We will use the following observation repeatedly. An incoming edge
at depth three contributes $p_3$, by Lemma~\ref{path}. At depth
at least four it contributes at least $p_4$. More generally an
incoming contribution below $r$ equals some $p_j$, since the
direction is then a bare path to the root.

Cut a cycle of length $m=4$ or $6$ at its nearest vertex to the root.
The incoming contribution is at least $p_3$. An additional edge
at any other vertex is impossible. Indeed, let $H$ be the path
matrix on the remaining $m-1$ vertices and $V=e_1+e_{m-1}$.
If the extra edge is at distance $i$ from the cut, replacing the
extra direction by a leaf and solving along the path gives
\[
 \lambda\ \ge p_3+V^{\mathsf T}(\lambda I-H-p_1e_ie_i^{\mathsf T})^{-1}V
 \ >\ \lambda\qquad (1\le i\le m/2).
\]
The inverse is nonnegative. The path with that leaf has norm
less than $\lambda$, as is also seen by the positive elimination
pivots in \suppfile{local_checks.py}. The bound still holds for a
chord, since the extra neighbor contributes at least $p_1$. For a square the contribution
from its two directions would now be $2\lambda/(q-2)$.
But $\lambda-2\lambda/(q-2)$ is less than $p_3$ for $q<q_{14}$
and lies strictly between $p_3$ and $p_4$ for $q=q_{14}$.
Even an extra leaf at the cut would contribute more than the
available difference $p_4-p_3$. Thus there are no squares.
All off-diagonal entries of $C$ and $M^2$ are consequently at most
one, since the same argument applies to the other graph.
No vertex of degree
four lies on any cycle, since its two cycle directions each contribute
at least $r$ and $2r+2p_1>\lambda$.

\para{The first nonzero column}
Let $U$ be the union of the sets already chosen, initially empty.
Choose a nonfixed vertex $x$ outside $U$ of least depth, if one exists.
Let $p,B,x$ end a shortest path. Then $B$ lies outside $U$ and is
fixed. It cannot touch $U$, since otherwise $x$ would be its only
neighbor outside $U$ and commutation would put $Dx$ in the span
of $U$. By symmetry and the first property it is orthogonal to
that span, contradicting the choice of $x$. Thus $p$ also lies outside $U$ and is fixed. The vertex
$B$ must branch.

We distinguish two possibilities. If $B$ has degree four it lies on
no cycle, so all its neighbors other than $p$ have the depth of $x$.
If $B$ is trivalent with other neighbors $x,y$, then $Dy=-Dx$.
Thus $y$ too is nonfixed and has the depth of $x$ by minimality.

Suppose $p$ has degree two. Then the forward neighbors of $B$ share
one Gram coordinate for $C$. Indeed, the binary vector for $p$ has
two nonzero coordinates, one shared with the vertex two steps before
$p$. This earlier vertex is fixed or belongs to $U$. In either case
it has zero $C$-entry against all the forward neighbors by depth or
separation. Each has $C$-entry one against $p$ and must therefore
share its other coordinate.

If $B$ has degree four, $p$ has degree two because
$p_2+p_1+g(3p_1)>\lambda$ would contradict branching at $p$. At most one of the three forward
neighbors is a nonleaf, by $p_3+p_1+2p_2>\lambda$.
For each forward leaf $l$, the common coordinate gives $C$-entry
one against all other neighbors of $B$, and $C_{ll}\ge1$.
Thus $Dl$ is nonnegative and vanishes by $Dw=0$. Commutation
forces all three columns to vanish, a contradiction.

Hence $B$ is trivalent. Symmetry gives
\[
 d=D_{xx}=D_{yy}=-D_{xy}\in\{0,1\}.
\]
If $B$ lies on a hexagon then it is the only attachment, and
$x,y$ are its two cycle neighbors. The opposite vertex has entry
one in both $M^2x,M^2y$, hence also in $Cx,Cy$ by equality of
the sums. Thus $Dx=d(x-y)$, forcing $d=1$ and $p$ to branch
by the common-coordinate argument. The two cycle directions
contribute $2b_2$ by symmetry and the path equations. This is
impossible since $g(p_3+p_1)+2b_2>\lambda$.

Let $U_x,U_y$ be the endpoints of two nonbacktracking steps from
$x,y$ respectively, initially away from $B$. They are disjoint
by the cycle restrictions. Comparing $Cx+Cy=M^2x+M^2y$ and
using fixedness of $p$ gives
\begin{equation}\label{eq:alpha-split}
 Dx=d(x-y)-\sum_{s\in S_x}s+\sum_{t\in S_y}t,
 \qquad S_x\subseteq U_x,\quad S_y\subseteq U_y .
\end{equation}
Write $u=w_x/w_B$, $v=w_y/w_B$. In what follows, successors
are the neighbors other than the indicated predecessor. Unless
specified otherwise we take for $S$ the two arms excluding $B$.
\subsubsection{No shared coordinate}
Here $d=1$. Since $C_{xy}=0$, the common-coordinate argument forces $p$ to
branch. In particular $p$ has depth at least three, so
\[
  u+v\le T:=\lambda-g(p_3+p_1)<2r.
\]
Put $a=g^2(p_1+p_2)$. We have
\[
 T<\min\{p_2+b_1,\ p_3+b_2,\ p_2+a\}.
\]
Suppose first that neither $x$ nor $y$ is a leaf. Then $u,v\ge p_2$,
so neither $x$ nor $y$ branches. Denote their successors by $x_1,y_1$.
If $x_1$ branches, then $u\ge b_2$, and hence $v<p_3$.
The $y$ arm has length two, giving $v=p_2$. Also $u<a$, so $x_1$
has precisely two leaf children. Their combined weight divided by
$w_B$ is $(q-1)u-\lambda=(q-1)(u-v)$. By \eqref{eq:alpha-split}
and orthogonality the selected leaves would account for a fraction
$1/(q-1)$ of that sum, impossible for two equal weights.
The same argument applies at $y_1$.

Thus each side has at most one second successor.
Let $\epsilon,\delta\in\{0,1\}$ record whether it is selected
on the respective side in the expression for $Dx$.
The weight of the second successor of $x$, divided by $w_B$, is
$(q-1)u-\lambda$ when present and this expression vanishes otherwise.
Hence $Dw=0$ gives
\[
 u-v=\epsilon\bigl((q-1)u-\lambda\bigr)
       -\delta\bigl((q-1)v-\lambda\bigr).
\]
If $\epsilon\ne\delta$ then $(q-2)u+v=\lambda$ up to symmetry.
This is impossible since $u,v\ge p_2=\lambda/(q-1)$, strictly
on the selected side. Thus $\epsilon=\delta$ and $u=v<r$.
The two arms are bare paths of equal length. Commutation along them
shows that all their columns are supported on the arms, starting
with $Dx=-Dy$ and using that $B$ is fixed.

Now let $x$ be a leaf. Then $M Dx=DB=0$ and
\[
 v\le T-p_1<
 \min\{g(p_1+p_2),\ g^2(3p_1),\ g^2(p_1+b_1),\ g^2(p_1+a)\}.
\]
If $y$ branched, all its forward neighbors would be leaves by the
first comparison. This would give $Dx=x-y$, contrary to $M Dx=0$.
If $y$ is a leaf the two columns are supported on the two leaves.
Otherwise $y$ has a unique successor $y_1$, fixed by commutation
at $y$. Since $M Dx=0$, exactly one child $s$ of $y_1$ is selected,
and it is a leaf. Thus $Dx=x-y+s$. The second comparison allows
at most one additional child $h$ of $y_1$. If there is none,
$Ds=Dx$ by commutation at $y_1$.

Suppose $h$ is present. We have $Ds+Dh=Dx$. Since
$M^2s=s+y+h$, symmetry and the Gram-entry bounds give
\[
 Ds=x-y+j s+k h+Z,\qquad j\ge0,\quad k\in\{-1,0\},
\]
where $Z$ is a sum of distinct second successors of $h$. Indeed,
any positive entry away from $x,y,s,h$ must cancel a negative one
in $Dh$. Let $H$ be the sum of the forward neighbors of $h$.
Comparing the $y_1$ coordinate and all remaining coordinates in
$M Ds=0$ gives $j+k=1$ and $MZ=-kH$.

If $k=0$, then $Ds=Dx$ and $Dh=0$. In this case mark only
$x,y,s$. The two boundary vertices $B,y_1$ are fixed, each with
at most one remaining neighbor.
If $k=-1$, then $j=2$ and $Dh=h-s-Z$. The third comparison above
excludes branching at $h$. If $h$ is a leaf, $Z=0$. Otherwise
$h$ has a single successor $h_1$, and $MZ=h_1$ forces $Z$ to
consist of one leaf at $h_1$. By the fourth comparison $h_1$
has at most one more successor, also a leaf. Here $MDh=0$ gives
$Dh_1=0$. The columns at the leaves of $h_1$ sum to $-Dh$ and
are nonnegative off the arms, so each is supported there.
The longer arm is a diagram of type $D_4$, $D_6$ or
$\widetilde D_6$.

In every case the indicated set has the three required properties.
Its only outside contact is $B$ except in the case $k=0$ just described.

\subsubsection{A shared coordinate}
Here $d=0$.
Both selected sets are nonempty by orthogonality to the Perron
vector. Thus both directions extend at least three steps.

\para{A branch at the first step} Suppose $x$ branches. It has a leaf $h$ and one nonleaf
successor $x_1$, since
\[
 2p_3+g(3p_1)>\lambda,\qquad 2p_3+g(2p_2)>\lambda.
\]
The inequalities
\[
 2p_3+g(p_1+b_1)>\lambda,\qquad
 p_3+g(p_1+p_2)+b_2>\lambda
\]
exclude branching at $x_1$, at $y$ or at its successor $y_1$.
Let $s,t$ be the unique successors of $x_1,y_1$, respectively.
Then $Dx=t-s$, and commutation at $y$ gives
\[
 Cy_1=y_1+B+x_1+\sum_{z\sim s,\ z\ne x_1}z.
\]
The diagonal entry at $y_1$ is one, so every vertex in this column
shares a Gram coordinate with $B$. Any such $z$ would give
$C_{Bz}>0$, impossible since $B$ is fixed and lies on no square
or hexagon. Thus $s$ is a leaf. Since $w_s=w_t$, we have
\[
 u=g(p_1+p_2),\qquad
 (q-1)v-\lambda=u p_2 p_1,\qquad v=p_4.
\]
The last identity follows by the path recurrence.
Each arm therefore induces a path on four vertices.
Commutation along the $y$ arm and at $x$ determines its columns
and the sum $D(x_1+h)$ on the opposite arm. The two columns in
this sum are nonnegative off the arms, since $B$ is fixed, so each
is supported on the arms. Commuting at $x_1$ gives the same for $Ds$.

\para{Two forks} Now suppose both $x,y$ have degree two. Neither of their successors
$x_1,y_1$ can have degree four, since $2p_3+g^2(3p_1)>\lambda$.
Suppose first that both branch. Denote their respective successors
by $s,h$ and $t,k$. The entry $C_{x_1y_1}$ equals the number of
selected successors on each side by commutation at $x,y$. It is
therefore one, so $Dx=t-s$ after relabeling.
We claim that each fork has at least one leaf. Put $a'=g^2(2p_2)$.
If both $s,h$ were nonleaves, we would have $u\ge a'$ and
$v\le\lambda-p_3-a'$. Since $k$ contributes at least $p_1$ at $y_1$,
\[
 \frac{w_s}{w_B}\ge p_2(\lambda a'-1)>
 (q-2)(\lambda-p_3-a')-\lambda+p_1
 \ge\frac{w_t}{w_B},
\]
contrary to $w_s=w_t$. The other fork is treated symmetrically.

In fact $s,t$ are either both leaves or both nonleaves.
If $s$ were a leaf and $t$ a nonleaf, we would have
$v\ge a=g^2(p_1+p_2)$ and
\[
 \frac{w_s}{w_B}\le p_1\bigl(\lambda(\lambda-p_3-a)-1\bigr)
 <p_2(\lambda a-1)\le\frac{w_t}{w_B}.
\]
When both are leaves, $w_s/w_B=p_1(\lambda u-1)$ and similarly
for $t$, so $u=v$. Otherwise $h,k$ are leaves, giving
$w_s/w_B=(q-2)u-(\lambda-p_1)$ and similarly for $t$, again
yielding $u=v$. Since
\[
 p_3+2g^2(p_1+r)>\lambda,
\]
the remaining direction at each fork is a bare arm. Both components
are finite diagrams of type $D$.

Commuting at $x,y$, then at $x_1,y_1$, gives columns supported
on the arms for $x_1,y_1$ and the sums $D(s+h),D(t+k)$.
Off the arms each column in these sums is nonnegative, so
vanishes there. Commuting along each remaining path proves the
same for every column.

\para{Two unbranched successors}
If neither $x_1$ nor $y_1$ branches, let $s,t$ be their respective successors.
Then $Dx=t-s$. Write $X,Y$ for the sums of the further neighbors
of $s,t$, respectively. Commuting at $x,y$ gives
\[
 Cx_1=x_1+y_1+B+Y,\qquad Cy_1=x_1+y_1+B+X.
\]
The quadratic form of $C$ vanishes on $x_1-y_1$, so positivity gives
$X=Y$. By the absence of squares, these sums are zero or consist
of one common vertex $z$. We find $Dx_1=y_1-x_1=-Dy_1$ and
$Ds=y-x=-Dt$. If present, $z$ is fixed by commutation at $s$,
and has degree at most three since it lies on a cycle. Exclude $z$ from $S$ when present. The two remaining paths have length two each.

\subsubsection{One fork opposite a path}
Continue to assume $d=0$ and that $x,y$ have degree two. Suppose $x_1$ has two successors $s,h$ and $y_1$ has a single
successor $t$. Selecting both $s,h$ would give $C_{x_1y_1}=2$
by commutation at $y$. After relabeling, $Dx=t-s$. Now
\[
 Cy_1=y_1+B+x_1+\sum_{e\sim s,\ e\ne x_1}e.
\]
All vertices in this column share a Gram coordinate since
$C_{y_1y_1}=1$. Any such $e$ would give $C_{Be}>0$, impossible
since $B$ is fixed and lies on no square or hexagon. Hence $s$
is a leaf.

Set $H=w_h/w_{x_1}$ and denote by $R$ the incoming contribution
at $B$. The weight equations and $w_s=w_t$ give
\[
 u=g^2(p_1+H),\qquad v=p_1+\frac{u}{q-1},\qquad
 R(H)=\lambda-u-v\ge p_3.
\]
In fact $w_s/w_B=u-p_1$ and $w_t/w_B=(q-1)v-\lambda$.
In this configuration we have the stronger inequality $R(H)\ge p_4$.
Otherwise $B$ would lie at depth three, with $R=p_3$ and
$w_B=\lambda(q-2)$. Solving for $u$ would give
\[
 w_x=\lambda(q-2)u=\frac{(q-1)(q^2-4q+3)}q,
\]
which is not integral since $q$ has prime norm greater than three.
The function $R$ decreases strictly, and $R(b_1)<p_4$, so
$h$ has at most one successor. Write $Z$ for this successor
or zero if absent. Write $T$ for the sum of the successors
of $t$. Here and below successors are all neighbors other than
the specified predecessor, and we identify sets with their
sums of coordinate vectors. Commuting at $x,y_1,t$ gives
\[
 Cx_1=2x_1+B+y_1+Z+T,\qquad Ct=x+t+h,\qquad CT=x_1+Z+T.
\]
In particular $Z$ and $T$ are disjoint by the off-diagonal bound.
By symmetry, taking the $x_1$ entry of $CT$ gives $|T|=1$.
Write $T=c$ and denote the successors of $c$ by $V$. The dashed segments indicate the possible continuations.
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(263,98)
\color{ink}\linethickness{.65pt}
\put(9,41){\line(1,0){37}}
\put(46,41){\line(2,1){40}}
\put(46,41){\line(2,-1){40}}
\put(86,61){\line(1,0){42}}
\put(128,61){\line(2,1){38}}
\put(128,61){\line(2,-1){38}}
\put(86,21){\line(1,0){42}}
\put(128,21){\line(1,0){38}}
\put(166,21){\line(1,0){42}}
\put(9,41){\circle*{4.8}}
\put(46,41){\circle*{4.8}}
\put(86,61){\circle*{4.8}}
\put(128,61){\circle*{4.8}}
\put(166,80){\circle*{4.8}}
\put(166,42){\circle*{4.8}}
\put(86,21){\circle*{4.8}}
\put(128,21){\circle*{4.8}}
\put(166,21){\circle*{4.8}}
\put(208,21){\circle*{4.8}}
\put(9,31){\makebox(0,0){$p$}}
\put(46,31){\makebox(0,0){$B$}}
\put(86,71){\makebox(0,0){$x$}}
\put(128,71){\makebox(0,0){$x_1$}}
\put(166,90){\makebox(0,0){$s$}}
\put(166,52){\makebox(0,0){$h$}}
\put(86,11){\makebox(0,0){$y$}}
\put(128,11){\makebox(0,0){$y_1$}}
\put(166,11){\makebox(0,0){$t$}}
\put(208,11){\makebox(0,0){$c$}}
\put(213,42){\makebox(0,0){$Z$}}
\put(252,21){\makebox(0,0){$V$}}
\multiput(169,42)(5,0){7}{\line(1,0){2}}
\multiput(211,21)(5,0){7}{\line(1,0){2}}
\end{picture}
\end{center}

If $Z=0$, then $H=p_1$ and $v=p_5$ identically, so the $y$ arm
is a bare path of length five. Its terminal vertex $k$ satisfies
$Ck=s+k$ by commutation at $c$. All columns of $D$ on the two
arms are supported there. For $s,h$ this follows first for their
sum by commuting at $x_1$, then individually by nonnegativity
away from the arms. The components after removing $B$ have types
$D_4$ and $A_5$.

Suppose now $Z=z$ and let $W$ denote the successors of $z$.
Commuting at $c,x_1$ and then on $s+h$ yields
\begin{align*}
 CV&=s+h+W+V,\\
 C(s+h)&=2s+2h+x+y+t+W+V,\\
 Cz&=x_1-c+M(V+W).
\end{align*}
Since $C_{zc}=1$, taking the $c$ coordinate in the last identity gives
\[
                  |V|+|V\cap W|=2.
\]
Neither $V$ nor $W$ contains $x,y,s,h,t$, by the degrees
already established. Since $Ct=x+t+h$, we have $C_{ht}=1$
and $C_{st}=0$. If $C_{hs}=1$, the column sum for $s,h$
would give $C_{hh}=1$. Then $h,s,t$ would share a Gram coordinate,
impossible. Thus $C_{hs}=0$ and $C_{ss}=2$. Using symmetry and
$C_{sx}=0$, $C_{sy}=1$ yields
\[
       Ds=y-x+s-h+J,\qquad J\subseteq V\cup W .
\]
Commuting at $s$ gives
\begin{equation}\label{eq:mixed13}
                         MJ=c+z.
\end{equation}

If $V=\{k\}$ with $k\in W$, then $Ck=s+h+W+k$.
Thus $k\in J$, and \eqref{eq:mixed13} gives $J=\{k\}$ and $Mk=c+z$. Direct substitution gives
\[
 Dz=0,\qquad Dh=Dx=-Dk,\qquad Dc=-Dx_1.
\]
The two arms up to but excluding $z$ again give $D_4$ and $A_5$.
The common tip $z$ lies on a cycle, so has degree at most three
since $2r+2p_1>\lambda$. It has at most one neighbor off the arms.

Otherwise $V$ consists of two vertices and is disjoint from $W$.
By \eqref{eq:mixed13}, $J$ consists of one leaf at $c$ and one at $z$.
Write $V=\{k,l\}$, where $k$ is the chosen leaf at $c$, and let
$L'$ denote the successors of $l$. We obtain
\[
                   Cz=x_1+c+MW+L'.
\]
The diagonal entry at $z$ is $|W|$, hence positive. If $|W|=1$,
the Gram vectors for $z,c$ have norm one and inner product one,
so $Cz=Cc=x_1+c+z$. Thus $L'=0$ and the unique successor of $z$
is a leaf. The arms are two copies of $D_6$.

Suppose $|W|\ge2$. Since $R(g^2(2p_2))<p_3$ and $2p_2<3p_1$,
the set $W$ consists of one leaf $e$ and one other vertex $f$.
With $P=w_f/w_z$, the incoming contribution is
$R_1(P)=R(g^2(p_1+P))$. We have
\[
 R_1(p_4)<p_4,\qquad
 R_1(p_3)\begin{cases}
 <p_4 & (q<q_{14}),\\
 \in(p_4,p_5) & (q=q_{14}).
 \end{cases}
\]
Neither $P\ge p_4$ nor $P=p_3$ is possible. Thus $P=p_1$ or $p_2$.

Suppose $P=p_2$. Then $f$ has a single leaf child $f_1$, and
$J=k+e$ by \eqref{eq:mixed13}. Here $H=g^2(p_1+p_2)$ and
\[
 g^4(p_1+r)<v<g^4(p_1+b_2).
\]
Since $k$ is a leaf, the contribution from $l$ at $c$ lies in
$(r,b_2)$. Thus $l$ has a single successor $l_1$, itself of degree
two, with no leaf neighbor. On the other hand
$Cs=y+2s+k+e$. The Gram vector for $s$ has two coordinates in
its support. One is shared with $y$, which shares none with $k,e$
since $Cy=2y+p+x+s$ and $p$ is not a leaf. Hence $k,e$ share the other coordinate.
The vector $Q=Ce-s-e-k$ is therefore nonnegative and integral, and
\[
  MQ=Cz-x_1-z-c=z+f_1+l_1.
\]
The coordinate $f_1$ requires $Q$ to contain $f$. Thus $Q-f$ is
nonnegative and $M(Q-f)=l_1$, which would give a leaf neighbor
of $l_1$, a contradiction.

Consequently $P=p_1$, so $H=b_2$, and
$v=g^4(p_1+p_3)$ by the recurrence. The direction through $l$
at $c$ is a bare arm of length three. The two components are
the affine diagrams $\widetilde D_6$ and $\widetilde E_7$,
both of norm two.

In the disjoint cases all the columns of $D$ on the arms are
supported there. This holds for $s,h$ and $k,l$ by the column
sums for $C$ and nonnegativity. Commutation at $l$ and its
successor gives the assertion along the possible length-three
arm. Finally commutation at $z$ gives it for $DW$, hence
individually for the leaves of $W$. 

\subsubsection{Conclusion of the comparison}
All the indicated sets satisfy the first two properties. In the
cases with a common tip we omit that fixed tip, and in the case
$k=0$ of the two unequal arms we use the smaller set specified there.
Every induced component is a path, a finite diagram of type $D$,
or one of $\widetilde D_6,\widetilde E_7$. The latter two have norm
two. For $\widetilde D_6$ assign weight two along the path joining
the branch vertices and one on its leaves. For $\widetilde E_7$
assign four at the center and decrease linearly to zero one step
past the end of each arm of lengths $1,3,3$. The finite diagrams
have norm less than two, as proper subgraphs of a cycle or
an affine diagram of type $D$. Thus the third property also holds.
Each step covers at least one more nonfixed vertex, so the construction
terminates.

\begin{proof}[Proof of Proposition~\ref{prop:alpha-local}]
Let $L\xi=z\xi$ with $z>4$. Adjoining $P^{\mathsf T}\xi/\sqrt z$
gives an $M$-eigenvector of eigenvalue $\sqrt z$. By the covering
argument, $D$ annihilates this vector. Thus left and right
multiplication by $A$ agree on the $z$-eigenspace of $L$.
In a simple matrix block contributing $z$, choose a nonzero row
$\ell$ with $\ell A=z\ell$. Every matrix $v\ell$ lies in that
eigenspace, so $Av=zv$ for every column $v$. It follows that
$z$ is the character value of $A$ divided by the size of the block,
hence cyclotomic by \cite[Theorem~8.51]{ENO}. Its conjugates are
cyclotomic as well. For any remaining eigenvalue $t$ all conjugates
lie in $[0,4]$. Kronecker's theorem applied to the roots of
$X^2-(t-2)X+1$ gives the result.
\end{proof}

\subsection{Reduction at the norm of the index}\label{sec:norm}

For any eigenvalue $z$ of $L$ write $w_z$ for the root diagonal
entry of its orthogonal spectral projection. From this point the
subscript distinguishes spectral weights from the vertex weights
of Section~\ref{sec:local}. The spectral weight is positive and the
weights sum to one. By Lemma~\ref{lem:fieldweight},
\begin{equation}\label{eq:field}
 w_z=\sum_V\frac{m_{V,z}}{f_V}\in K\cap\QQ(z),
 \qquad w_{\sigma z}=\sigma(w_z),\qquad w_q=1/f .
\end{equation}
Here $V$ runs through the irreducible representations of the
complexified Grothendieck algebra, $m_{V,z}$ is the multiplicity
of $z$ on $V$ and $f_V$ its formal codegree.
Write $y_\sigma$ for the integral central class in the proof
of Lemma~\ref{lem:fieldweight}, acting on $V$ by $f_V/\sigma(f_V)$.
Recall that $f_V\in\QQ(f)\subseteq K$.

Fix a prime of a common splitting field. Throughout we reduce
algebraic integers at this prime. For any residue $c$ we have
\begin{equation}\label{eq:sum}
                   \sum_{z\equiv c}w_z
       \quad\text{integral at the chosen prime}.
\end{equation}
The proof of Lemma~\ref{lem:fieldweight} also gives this assertion
with $R(z)\sigma(w_z)$ in place of $w_z$ for every $R\in\ZZ[T]$.
Indeed, before applying $\tau$, multiply the sum of the spectral
idempotents by $R(A)y_\sigma$.

\begin{proposition}\label{prop:norm-primes}
None of $q_{10},q_{11},q_{13},q_{14}$ belongs to $\mathcal I$.
\end{proposition}
\begin{proof}
Suppose one of the four occurs, and take a prime over the rational
prime $\ell=N_{K/\QQ}(q)$. By \eqref{eq:mass}, $q$ divides $f$.
The formal codegree $f$ is a $d$-number \cite[Theorem~1.2]{O}, so
all its conjugates have the same valuation at this prime.
The product of the conjugates of $q$ is $\ell$, so at least one
is divisible by the chosen prime. It follows that every weight
on the orbit of $q$ has negative valuation.

Proposition~\ref{prop:alpha-local} and Proposition~\ref{prop:list} give a
short list of possible eigenvalues with a conjugate above four.
We use two residues $s,t$ in each case.
\[
\begin{array}{c|r|rr|rr|l}
 q&\ell&s&t&r&k&\text{minimal polynomial of }q\\ \hline
 q_{10}&11&7&8&12&5&T^2-7T+11\\
 q_{11}&89&50&79&9&2&T^5-14T^4+74T^3-183T^2+210T-89\\
 q_{13}&233&50&8&116&3&
 T^6-17T^5+115T^4-394T^3\\
 &&&&&&\qquad{}+717T^2-654T+233\\
 q_{14}&29&25&7&5&2&T^3-10T^2+31T-29
\end{array}
\]
In each row $s$ is a simple root of the indicated polynomial
modulo $\ell$, and $t$ is not a root. Neither is a root of any
of the polynomials of the \emph{smaller} candidates in
Proposition~\ref{prop:list}. Larger candidates cannot occur in the
spectrum because all conjugates are bounded by $q$. These
substitutions are checked in \suppfile{path_residues.py} and \suppfile{local_checks.py}.
Thus exactly one conjugate of $q$ lies over $s$, and all other
terms over $s,t$ are of the form $z=2+\xi+\xi^{-1}$ for a root
of unity $\xi$, by Kronecker's theorem.

For these terms the reduced root of unity has order $r$ in the
table, and its $k$th power carries the inverse pair over $s$ to that
over $t$. For example both assertions follow by iterating
$C_0=2$, $C_1=X$, $C_{j+1}=XC_j-C_{j-1}$ at $X=s-2$.
Here $r$ is the first positive $j$ with $C_j=2$ modulo $\ell$,
and $2+C_k=t$ there. We have $\gcd(k,r\ell)=1$.
The original orders are $r\ell^j$ for $j\ge0$. In each row
these orders are prime to the conductor of $K$, respectively
$5,11,13,7$. Hence all these weights are rational by \eqref{eq:field}.
The power map on the roots is a Galois automorphism and pairs the
two sets of cosine terms bijectively, preserving their weights.
Subtracting \eqref{eq:sum} for the two residues proves integrality
of the one weight on the orbit of $q$ over $s$, a contradiction.
\end{proof}

\subsection{The three conjugate spectral weights at the cubic index}\label{sec:cubicweights}

Write $a=\alpha>b>c$ for the roots of $F(T)=T^3-7T^2+12T-5$
and $K=\QQ(a)$. This is a cyclic cubic field with
$\mathcal O_K=\ZZ[a]$ and discriminant $13^2$. Indeed,
\[
 F(T+11)=T^3+26T^2+221T+611
\]
is Eisenstein at $13$, so $13$ ramifies. Since the polynomial
discriminant is $13^2$, the index of $\ZZ[a]$ is one, and the
square discriminant gives cyclicity. In particular, any cyclotomic
field containing $K$ has conductor divisible by $13$.

Assume until the end of the proof of Theorem~\ref{main} that $\alpha$ occurs. Fix one of the two rooted graphs and use the spectral weights of \eqref{eq:field}. Put
\[
 x=w_b-w_a,\qquad y=w_c-w_a,\qquad
 \begin{pmatrix}X\\Y\end{pmatrix}
 =\begin{pmatrix}a-b&b-c\\c-b&a-c\end{pmatrix}
   \begin{pmatrix}x\\y\end{pmatrix}.
\]
Our goal is to bound $x$ and $y$ without knowing the rank of the category. The first step is to isolate the contribution of $a,b,c$ to the first moment.
We use the cyclotomicity of Proposition~\ref{prop:alpha-local} and the conductor calculation in Proposition~\ref{prop:list}. Among eigenvalues with a conjugate above four, those of
conductor divisible by $13$ belong to the orbits of $a$, the Haagerup
index or the extended Haagerup index. The last orbit, with polynomial
\[
 E(T)=-F(5-T)=T^3-8T^2+17T-5,
\]
requires special care, since its field is also $K$.

\begin{lemma}\label{lem:cubicpacket}
The numbers $X$ and $Y$ are integers.
\end{lemma}
\begin{proof}
Let $G=\operatorname{Gal}(K/\QQ)$ and choose $h\in G$ with $h(a)=b$.
Use \eqref{eq:field} with $q=a$. For $k=h,h^2$ define
\[
 V_z=\bigl(\sigma(k w_z-w_z)\bigr)_{\sigma\in G}.
\]
At any prime of a common splitting field and for each residue $u$,
\begin{equation}\label{eq:cubicpacket}
  \sum_{z\equiv u} R(z)V_z
  \quad\text{is integral at that prime for all }R\in\ZZ[T].
\end{equation}
Indeed, let $e_z$ be the spectral idempotent of $A$ for $z$.
For the integral classes $y_\sigma$ from the proof of Lemma~\ref{lem:fieldweight},
$\tau(y_\sigma e_z)=\sigma(w_z)$ by the trace decomposition.
Here one can choose any extension of $\sigma$ to $\overline{\QQ}$
since every $f_V$ belongs to $K$. Multiply the sum of idempotents
used in \eqref{eq:sum} by $R(A)(y_{\sigma k}-y_\sigma)$, then
apply $\tau$ to obtain \eqref{eq:cubicpacket}.

Since $[K:\QQ]=3$, a nonzero $V_z$ requires $K\subseteq\QQ(z)$.
This excludes the quadratic Haagerup orbit. Outside the roots
of $EF$, all conjugates of any such $z$ therefore lie in $[0,4]$.
Kronecker's theorem applied to the roots of $T^2-(z-2)T+1$ gives
\[
 z=2+\xi+\xi^{-1},\qquad 13\mid\operatorname{ord}(\xi),
\]
where $\xi$ is a root of unity. Call these remaining contributions
the cosine terms. Under a Galois automorphism $\rho$, all $V_z$
change by the same coordinate permutation, since $G$ is abelian.

Fix a prime above $\ell\ne13$. Suppose that the cosine terms over
some residue have nonintegral vector sum.
Their reduced roots of unity form an inverse pair of common order $r$
divisible by $13$. Raising roots to a power prime to $r\ell$ transports
this sum, up to coordinate permutation, to the corresponding sum for
the new inverse pair. Indeed, all lifts involved have orders $r\ell^j$,
so the power map is a Galois automorphism on the field of those roots,
with an inverse of the same form. Thus each of the $\varphi(r)/2\ge6$
residues from primitive $r$th roots would have to contain a root
of $EF$, by \eqref{eq:cubicpacket} with $R=1$. Hence $r=13$ or
$26$, and the two sets of six residues coincide. Their sum is
$11$ or $13$, respectively, whereas the roots of $EF$ sum to $15$.
Thus $\ell=2$ and $r=13$. But if $t$ has order $13$ in characteristic
two, the degree of $t+t^{-1}$ over $\mathbb F_2$ is six, since six
is the least positive $i$ with $2^i\equiv\pm1\bmod 13$.
This contradicts the cubic equations and proves integrality of
all the cosine sums.

The reductions of $a,b,c$ are distinct. Since $E-F=T(5-T)$
and $F(0)=-5$, $F(5)=5$, the two cubics have no common root
modulo $\ell$ except at zero in characteristic five.
Thus \eqref{eq:cubicpacket} gives integrality of at least two
of $V_a,V_b,V_c$. The third is integral as well because the
three sum to zero.

At $13$ the roots of $F$ reduce to $11$ and those of $E$ to $7$.
A cosine term over $11$ has
$\xi$ reducing to $2$ or $7$, both of order $12$ in $\mathbb F_{13}^\times$.
The fifth power sends this pair to $\{6,11\}$, giving residue $6$
for $z$. The orders before reduction are $12\cdot13^j$, so this
again gives a bijection of cosine terms. To transport the weighted
sum with $R(T)=T$, take an inverse exponent $s$ modulo the least
common multiple of the orders involved. For $z'=2+\xi^5+\xi^{-5}$
one has $z=2+C_s(z'-2)$, where $C_s(t+t^{-1})=t^s+t^{-s}$
and $C_s\in\ZZ[T]$ by the two-term recurrence.
Apply \eqref{eq:cubicpacket} at residue $6$ with this polynomial,
then subtract the transported sum at residue $11$.

Consequently $\sum_{t\in\{a,b,c\}}tV_t$ is integral at every prime.
Its identity coordinate is $\Tr_{K/\QQ}(a(k w_a-w_a))$, hence an
integer. Taking $k=h,h^2$ gives $X,Y$, respectively.
\end{proof}

\begin{proposition}\label{prop:cubicweights}
One has $X=1$ and $Y\in\{0,1\}$. In particular,
\begin{equation}\label{eq:cubicxy}
  x=\frac{a-c-(b-c)Y}{13},\qquad
  y=\frac{b-c+(a-b)Y}{13}.
\end{equation}
\end{proposition}
\begin{proof}
Normalize the positive adjacency eigenvector $(d_v)$ to be one at
the root. For a vertex $v$ of parity $j\in\{0,1\}$ put
$g_v=d_v/a^{j/2}$ and denote its conjugate under $a\mapsto t$
by $g_v(t)$. These numbers belong to $\mathcal O_K$ by
\eqref{eq:weights} and \eqref{eq:mass}, since $a$ has norm five.
For $t=a,b,c$ let $U_t$ and $H_t$ be the columns of the $g_v(t)$
on the even and odd vertices, respectively. Then
\[
 LU_t=tU_t,\qquad H_t=P^{\mathsf T}U_t/t,\qquad
 \|U_t\|^2=1/w_t,\qquad \|H_t\|^2=1/(t w_t).
\]
Indeed the eigenvalues are simple, the root coordinate is one,
and the second identity follows by conjugating the adjacency equations.
Both triples are orthogonal. Each even dimension dominates the
absolute values of its conjugates, strictly at the depth-two vertex
of dimension $a-1$. Thus $x,y>0$.

For any subset $S$ of vertices of parity $j$, put
$u_v=(g_v(b),g_v(c))^t$. Orthogonality and $w_b>x$, $w_c>y$ give
the strict positive definite inequality
\begin{equation}\label{eq:cubicgram}
   \begin{pmatrix}1/(b^j x)&0\\0&1/(c^j y)\end{pmatrix}
      -\sum_{v\in S}u_v u_v^t\ \succ\ 0.
\end{equation}
Take the two vertices at depths one and three, whose normalized
weights are $1$ and $a-2$. The diagonal inequalities give
\[
  x<\frac1{b(1+(b-2)^2)}<0.539,\qquad
  y<\frac1{c(1+(c-2)^2)}<0.555.
\]
It follows that $0<X<2.2$ and $-0.6<Y<2.3$.
The determinant of the matrix defining $X,Y$ is $13$ by Vieta's
formulas. Substitution of its inverse in \eqref{eq:cubicgram}
gives the following intervals for the determinant of the latter
matrix at these two vertices.
\[
\begin{array}{c|ccc}
  &Y=0&Y=1&Y=2\\ \hline
 X=1 &(10,11)&(1,2)&(-2,-1)\\
 X=2 &(-3,-2)&(-2,-1)&(-2,-1)
\end{array}
\]
All comparisons follow by interval substitution using
$4.651093<a<4.651094$, $1.726109<b<1.726110$ and
$0.622797<c<0.622798$, obtained by the signs of $F$.
Lemma~\ref{lem:cubicpacket} now leaves the two asserted pairs.
\end{proof}

\subsection{The two remaining trees}\label{sec:cubicgraphs}

The two conjugates of the Perron vector give more information together
than separately. In particular, the determinant in
\eqref{eq:cubicgram} controls the possible extensions of each
partial graph. We use it first to obtain two trees, then use the
unique paths in a tree to construct a pivot on the even category.

\begin{lemma}\label{lem:cubictrees}
If $\alpha$ is a connected index, its rooted
graph is one of the following two trees. Number the even vertices
from zero, starting at the root. The first five odd vertices have
respective neighbor sets
\[
 \{0,1\},\quad \{1,2,3\},\quad \{3,4\},\quad
 \{4,5,6\},\quad \{6,7,8\}.
\]
The last two odd vertices have neighbor sets
\[
 \begin{array}{c|cc|c}
    &\multicolumn{2}{c|}{\text{neighbor sets}} & \text{number of even vertices}\\ \hline
    \Gamma_{11}&\{7,9\}&\{8,10\}&11\\
    \Gamma_9   &\{8\}&\{8\}&9 .
 \end{array}
\]
In both cases $(X,Y)=(1,0)$. Filled vertices in the diagrams are even.
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(329,112)
\color{ink}\linethickness{.65pt}
\put(61,72){\line(-1,0){23}}
\put(61,72){\line(1,0){23}}
\put(107,72){\line(-1,0){23}}
\put(107,72){\line(1,1){23}}
\put(107,72){\line(1,0){23}}
\put(153,72){\line(-1,0){23}}
\put(153,72){\line(1,0){23}}
\put(199,72){\line(-1,0){23}}
\put(199,72){\line(1,1){23}}
\put(199,72){\line(1,0){23}}
\put(245,72){\line(-1,0){23}}
\put(245,72){\line(1,1){23}}
\put(245,72){\line(1,0){23}}
\put(291,95){\line(-1,0){23}}
\put(291,95){\line(1,0){23}}
\put(291,72){\line(-1,0){23}}
\put(291,72){\line(1,0){23}}
\put(61,15){\line(-1,0){23}}
\put(61,15){\line(1,0){23}}
\put(107,15){\line(-1,0){23}}
\put(107,15){\line(1,1){23}}
\put(107,15){\line(1,0){23}}
\put(153,15){\line(-1,0){23}}
\put(153,15){\line(1,0){23}}
\put(199,15){\line(-1,0){23}}
\put(199,15){\line(1,1){23}}
\put(199,15){\line(1,0){23}}
\put(245,15){\line(-1,0){23}}
\put(245,15){\line(1,1){23}}
\put(245,15){\line(1,0){23}}
\put(292,27){\line(-2,-1){24}}
\put(292,3){\line(-2,1){24}}
\put(38,72){\circle*{4.8}}
\put(61,72){\color{white}\circle*{5}\color{ink}\circle{5}}
\put(84,72){\circle*{4.8}}
\put(107,72){\color{white}\circle*{5}\color{ink}\circle{5}}
\put(130,72){\circle*{4.8}}
\put(153,72){\color{white}\circle*{5}\color{ink}\circle{5}}
\put(176,72){\circle*{4.8}}
\put(199,72){\color{white}\circle*{5}\color{ink}\circle{5}}
\put(222,72){\circle*{4.8}}
\put(245,72){\color{white}\circle*{5}\color{ink}\circle{5}}
\put(268,72){\circle*{4.8}}
\put(130,95){\circle*{4.8}}
\put(222,95){\circle*{4.8}}
\put(268,95){\circle*{4.8}}
\put(314,95){\circle*{4.8}}
\put(291,95){\color{white}\circle*{5}\color{ink}\circle{5}}
\put(314,72){\circle*{4.8}}
\put(291,72){\color{white}\circle*{5}\color{ink}\circle{5}}
\put(38,15){\circle*{4.8}}
\put(61,15){\color{white}\circle*{5}\color{ink}\circle{5}}
\put(84,15){\circle*{4.8}}
\put(107,15){\color{white}\circle*{5}\color{ink}\circle{5}}
\put(130,15){\circle*{4.8}}
\put(153,15){\color{white}\circle*{5}\color{ink}\circle{5}}
\put(176,15){\circle*{4.8}}
\put(199,15){\color{white}\circle*{5}\color{ink}\circle{5}}
\put(222,15){\circle*{4.8}}
\put(245,15){\color{white}\circle*{5}\color{ink}\circle{5}}
\put(268,15){\circle*{4.8}}
\put(130,38){\circle*{4.8}}
\put(222,38){\circle*{4.8}}
\put(268,38){\circle*{4.8}}
\put(292,27){\color{white}\circle*{5}\color{ink}\circle{5}}
\put(292,3){\color{white}\circle*{5}\color{ink}\circle{5}}
\put(10,72){\makebox(0,0){$\Gamma_{11}$}}
\put(38,62){\makebox(0,0){\footnotesize $0$}}
\put(84,62){\makebox(0,0){\footnotesize $1$}}
\put(130,62){\makebox(0,0){\footnotesize $3$}}
\put(176,62){\makebox(0,0){\footnotesize $4$}}
\put(222,62){\makebox(0,0){\footnotesize $6$}}
\put(268,62){\makebox(0,0){\footnotesize $8$}}
\put(130,105){\makebox(0,0){\footnotesize $2$}}
\put(222,105){\makebox(0,0){\footnotesize $5$}}
\put(268,105){\makebox(0,0){\footnotesize $7$}}
\put(314,105){\makebox(0,0){\footnotesize $9$}}
\put(314,62){\makebox(0,0){\footnotesize $10$}}
\put(10,15){\makebox(0,0){$\Gamma_{9}$}}
\put(38,5){\makebox(0,0){\footnotesize $0$}}
\put(84,5){\makebox(0,0){\footnotesize $1$}}
\put(130,5){\makebox(0,0){\footnotesize $3$}}
\put(176,5){\makebox(0,0){\footnotesize $4$}}
\put(222,5){\makebox(0,0){\footnotesize $6$}}
\put(268,5){\makebox(0,0){\footnotesize $8$}}
\put(130,48){\makebox(0,0){\footnotesize $2$}}
\put(222,48){\makebox(0,0){\footnotesize $5$}}
\put(268,48){\makebox(0,0){\footnotesize $7$}}
\end{picture}
\end{center}
\end{lemma}

\begin{proof}
We give the enumeration, including the tests for shared neighbors.
The accompanying \suppfile{cubic_graphs.py} verifies it in exact
arithmetic. Write $j$ for the parity of a vertex $v$. The weight
equation in the normalization of Proposition~\ref{prop:cubicweights} is
\begin{equation}\label{eq:cubicneighbors}
          \sum_{u\sim v}g_u=a^j g_v .
\end{equation}
A nonempty sum $r$ of weights of parity $j$ is a positive element of
$\ZZ[a]$ satisfying
\begin{equation}\label{eq:cubicdominance}
       t^j r(t)^2\le a^j r^2\qquad(t=b,c).
\end{equation}
Indeed, for an individual vertex $a^j g_v^2$ is the Frobenius--Perron
dimension of $vv^*$, so it dominates its conjugates. The triangle
inequality then gives the assertion for sums.

\paragraph{A finite list of small weights.}
For either value of $Y$, the diagonal bounds in
\eqref{eq:cubicgram} and the formulas \eqref{eq:cubicxy} give
$|g_v(b)|<3$ and $|g_v(c)|<5$. To list all possible individual
weights $g_v\le50$, interpolate the polynomial $i+kT+lT^2$
with values $g_v(t)$ at $t=a,b,c$. For example,
\[
 |i|\le \frac{50bc}{(a-b)(a-c)}
        +\frac{3ac}{(a-b)(b-c)}
        +\frac{5ab}{(a-c)(b-c)}<19 .
\]
Replacing the three products in the numerators by the corresponding
sums, then by one, gives $|k|<24$ and $|l|<8$.
For each parity retain the triples in this box satisfying the
stated bounds and \eqref{eq:cubicdominance}.

\paragraph{Extending a layer.}
Start with the path of weights $1,1,a-1,a-2$. Maintain the two
matrices in \eqref{eq:cubicgram}, using all vertices constructed
so far. On adding a vertex $v$, subtract $u_vu_v^t$ from the
matrix of its parity and require positive definiteness.
The graph is simple and every degree is at most four.
Process the vertices of the last layer in order. At a vertex $p$,
subtract the weights of the preceding neighbors from the right
side of \eqref{eq:cubicneighbors}. From the vertices of the next
layer already created by earlier parents, choose any subset as
further neighbors and subtract their weights too. This accounts
for every possible identification. The residual $V$ must be a sum
of new weights within the remaining degree bound. If it is zero,
no new vertex is added.

For $V>0$, test $V$ itself as a single weight, and also enumerate
splittings in nondecreasing order. In a splitting with at least two
terms, the first is at most $V/2$. At every such step the calculation
checks $V\le100$, so the list above suffices. Subtract the chosen
term and repeat. We test \eqref{eq:cubicdominance} on every nonzero
residual and also on $a^j g_v-g_p$ for each new vertex $v$ of parity
$j$ attached to $p$, since the latter is the sum over all its other
neighbors. These tests apply whether or not a later parent uses $v$.
Thus every possible graph occurs in the recursion, up to permutation
of newly created vertices.

The entries below count calls to construct layer $d$, before
identifying isomorphic partial graphs. The last column counts
completions over all depths, where the new layer is empty.
\[
\begin{array}{c|rrrrrrrrrr|r}
 Y\backslash d&4&5&6&7&8&9&10&11&12&13&\text{complete}\\ \hline
 0&1&2&2&1&1&1&1&2&3&2&2\\
 1&1&1&1&3&2&0&0&0&0&0&0
\end{array}
\]
The recursion exhausts both cases. Reading the two final incidence
matrices gives the asserted neighbor sets.
\end{proof}

\begin{lemma}\label{lem:treepivot}
Let $m$ be a simple object between two distinct components of a
complex multifusion category. If the rooted graph of $m$ is a tree
with simple edges, the fusion category $\mathcal D$ generated in the
first diagonal corner by $A=mm^*$ admits a pivotal structure.
\end{lemma}
\begin{proof}
Work in the pivotal cover of the multifusion category
\cite[\S4.1]{Sh}. An object is a pair $(V,\phi)$ with
$\phi:V\overset{\sim}{\longrightarrow}V^{**}$, and morphisms
intertwine these isomorphisms. Tensor products use the monoidal
structure of the double dual. The cover is pivotal and the
forgetful functor is faithful and strong monoidal.

The double dual fixes the isomorphism class of each simple object,
since in a semisimple rigid category the left and right duals of a
simple are isomorphic. In particular, we can choose a lift $\widetilde m$
of $m$. Moreover, whenever the underlying object of a pair is a
multiplicity-free sum of simples, the pair splits as a sum of lifts
of those simples. Indeed, the map to the double dual is block diagonal
with respect to this decomposition.

Start with the canonical lift of the root, the corresponding summand
of the tensor unit. From each lifted even vertex tensor on the right
by $\widetilde m$, and from each lifted odd vertex by
$\widetilde m^*$. The preceding splitting applies at each step,
because the edges are simple. The summand over the preceding vertex
is its already chosen lift. To see this, let $U$ be the lifted parent
and $V$ the lifted child, with $V$ a summand of $U B$ for
$B=\widetilde m$ or $\widetilde m^*$. By adjunction, the projection
$UB\to V$ gives a nonzero morphism $U\to VB^*$. Here the two duals
are identified by the pivot of the cover, so $B^*$ gives the reverse
step. After splitting $VB^*$ the morphism is an isomorphism onto
the summand over the parent, since its underlying map is a nonzero
map between simples. Every other neighbor is a new vertex with a
unique parent. This constructs one consistent lift of each vertex.

Consequently every power of $\widetilde A=\widetilde m\widetilde m^*$
splits into the chosen even lifts, and each of them occurs in some
power. The full additive subcategory on these lifts is closed under
retracts, since their endomorphism rings are scalar and there are
no morphisms between distinct lifts. Tensor products of two such
lifts are retracts of powers of $\widetilde A$, as are their duals
because $\widetilde A$ is self-dual. Thus this subcategory is
pivotal. Forgetting the lifts is fully faithful on it, by the same
description of morphisms, and gives a tensor equivalence onto
$\mathcal D$. Transporting the pivot proves the claim.
\end{proof}

\begin{proposition}\label{prop:cubictreesout}
Neither tree in Lemma~\ref{lem:cubictrees} can be the rooted graph
of a connected index.
\end{proposition}
\begin{proof}
The \supplink{certificate.json}{certificate} lists the odd neighborhoods
and the eigenvectors used below. The independent checker
\suppfile{check_certificate.py} reconstructs the Gram matrices
from these neighborhoods. For the incidence matrices specified in
Lemma~\ref{lem:cubictrees}, the characteristic polynomials of $L=PP^t$ are
\[
\begin{aligned}
 \Gamma_{11}:\quad &T^4(T-1)(T-2)(T-3)(T-4) F(T),\\
 \Gamma_9:\quad &T^3(T-1)(T-3)(T-4) F(T).
\end{aligned}
\]
These identities follow by direct multiplication, or by checking
the distinct nonzero eigenvalues and using the rank bounds $7,6$
from the distinct columns of $P$.
For $\Gamma_{11}$ the vector
$(0,0,0,0,0,0,0,-1,1,-1,1)^t$ has eigenvalue two and vanishes
at the root. This contradicts Lemma~\ref{cyclo}, since every
simple eigenvalue has an eigenvector with root coordinate one.

For $\Gamma_9$, Lemma~\ref{lem:treepivot} gives a pivotal structure
on $\mathcal D$. Its dimension character $\chi$ is nonzero on each
simple object. Indeed, the two maps defining the trace of the
identity of a simple project onto and include the unique unit
summand, up to nonzero scalars. Thus the vector of its values has
no zero coordinate and is an eigenvector of $L$ of eigenvalue
$\chi(A)$. It cannot lie in $\ker L=\ker P^t$, since the last column
of $P$ is supported at vertex $8$ alone. For the three rational
nonzero eigenvalues the normalized eigenvectors are
\[
\begin{array}{c|rrrrrrrrr}
 &0&1&2&3&4&5&6&7&8\\ \hline
 1&1&0&-1&0&1&0&-1&-1&1\\
 3&1&2&1&0&-3&-2&-1&1&3\\
 4&1&3&2&3&1&0&-1&-1&-2
\end{array}
\]
and each has a zero coordinate. Hence $\chi$ is a Galois conjugate
of the Frobenius--Perron character, by simplicity of the roots
of $F$ as eigenvalues.

Put $s=a^2-4a+3$. The normalized Perron vector on the even vertices is
\[
 \bigl(1,a-1,a-2,s,s+a-1,2a-3,(a-1)^2,s+1,(a-1)^2-1\bigr)^t .
\]
Its squared norm is $f=70-125a+50a^2$, with
$N_{K/\QQ}(f)=5^3\cdot13^2$. The global dimension
$\dim(\mathcal D)=\sum_V\chi(V)\chi(V^*)$, summed over the simples,
is therefore a conjugate of $f$. On the other hand, the first row
of the table gives a character by Lemma~\ref{cyclo}, of formal
codegree six. By \cite[Corollary~2.14]{O3}, six divides the global
dimension. The norm of $\dim(\mathcal D)/6$ would then be an
integer, whereas it equals $5^3\cdot13^2/6^3$.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
Every connected index in $(4,q_{14}]$ is the largest conjugate of
a cyclotomic integer with positive conjugates, by the Gram matrix
construction and Lemma~\ref{cyclo}. Proposition~\ref{prop:list}
therefore applies. We excluded $q_7,q_8$ by the cofactor argument
and $q_9$ in Section~\ref{sec:17}. Proposition~\ref{prop:norm-primes}
excludes $q_{10},q_{11},q_{13},q_{14}$. Finally
Lemmas~\ref{lem:cubicpacket} and~\ref{lem:cubictrees} and
Propositions~\ref{prop:cubicweights} and~\ref{prop:cubictreesout}
exclude $\alpha$. The five remaining numbers occur by the subfactor
constructions cited in the introduction. Together with the Jones
restriction through four this proves the theorem.
\end{proof}

\subsection{How far does the argument extend?}\label{sec:fibprime}
The proof for $q_{10},q_{11},q_{13}$ and $q_{14}$ has two distinct
requirements. The comparison of multiplication operators must control
the spectrum away from $[0,4]$. The reduction at a prime must separate
the Perron orbit from the other possible orbits.

\para{The graph estimates}
Already at $q=q_{15}$, the estimate used when $d=1$ reverses.
With the notation of Section~\ref{sec:local},
\[
 0.021<\lambda-g(p_3+p_1)-2r<0.022.
\]
Thus the inequality for $u+v$ no longer forces a bare arm.
At $q_{16}$ one also has $2r+2p_1<\lambda$, so the same argument
no longer rules out a vertex of degree four on a cycle. These
comparisons follow by substituting $4.827090<q_{15}<4.827092$
and $4.847758<q_{16}<4.847760$.
Even if cyclotomicity were known, Proposition~\ref{prop:list}
would have to be extended or replaced by information at the
chosen residues.

\para{Norm primes}
For general $q=q_n$, let $K=\QQ(q)$, let $F_d$ denote the Fibonacci
numbers with $F_1=F_2=1$, and put $u=(1+\sqrt5)/2$ and
$v=(1-\sqrt5)/2$. For $n\ge3$ one has
\[
 N_{K/\QQ}(q_n)=\prod_{\operatorname{ord}(\zeta)=n}(u-v\zeta)
             =\prod_{d\mid n} F_d^{\mu(n/d)} .
\]
Indeed, the two factors for $\zeta,\zeta^{-1}$ multiply to
$3+\zeta+\zeta^{-1}$. The second equality follows by M\"obius
inversion from $u^d-v^d=\sqrt5 F_d$.

For $n>12$, Carmichael's theorem \cite{Car} gives a prime $\ell$
dividing $F_n$ and no earlier Fibonacci number. In particular
$\ell\ne2,5$, and $u/v$ has order $n$ after reduction at $\ell$.
Frobenius fixes this ratio or inverts it, so $\ell\equiv\pm1\pmod n$.
Thus $\ell$ splits completely in $K$, and the conjugates of $q$
reduce to distinct residues, one of them zero.

For the valuation argument it suffices that $v_\ell(F_n)$ be odd.
Indeed, choose a prime of $K$ above $\ell$ where $q$ vanishes.
Its normalized valuation $\nu$ satisfies
$\nu(q)=v_\ell(N_{K/\QQ}(q))=v_\ell(F_n)$. For every odd vertex
$b$, put $x_b=\fp(bm^*)\in\mathcal O_K$. Then
$x_b^2=q\fp(bb^*)$ implies $2\nu(x_b)\ge\nu(q)+1$ by parity.
Consequently $f=\sum_b x_b^2/q$ has positive valuation, and
the $d$-number property applies as before. For example,
$N(q_{19})=4181=37\cdot113$, and either prime gives this conclusion.

Such an odd valuation is guaranteed for $n>12$ prime, twice a prime
or a power of two. The norm is then $F_n$ in the odd case and
$L_{n/2}$ in the even cases, where $L_j=u^j+v^j$ is the Lucas number.
These are nonsquares by \cite{BMS}. Every prime divisor of the
indicated number is primitive for $F_n$. Indeed, the first index of
divisibility divides $n$ by $\gcd(F_i,F_j)=F_{\gcd(i,j)}$. In the
even cases each proper divisor of $n$ divides $n/2$ or is two, and
$F_{n/2}$ and $L_{n/2}$ are coprime since both are odd and
$L_j^2-5F_j^2=4(-1)^j$.

\begin{proposition}\label{prop:next}
Let $15\le n\le23$. If $q_n$ is a connected index, its two Gram
matrices have a common eigenvalue $z$ of one of the following kinds.
\begin{enumerate}
\item $4<z<q_n$ is noncyclotomic and has multiplicity at least two
on each side.
\item $q_{14}<z<q_n$ is cyclotomic, is the largest of its conjugates,
and is different from every $q_m$.
\end{enumerate}
If either diagonal Grothendieck ring is commutative, the second
alternative must occur.
\end{proposition}
\begin{proof}
By Lemma~\ref{cyclo} the spectra agree away from zero, and a
noncyclotomic eigenvalue cannot be simple on either side.
If such an eigenvalue exists, its largest conjugate is also
noncyclotomic and must exceed four by Kronecker's theorem.
If a diagonal ring is commutative, its eigenvalues are character
values, hence cyclotomic by \cite[Theorem~8.51]{ENO}.

Suppose now that all eigenvalues are cyclotomic and the second
alternative fails. All eigenvalues with a conjugate above four
must belong to the orbits of the numbers in \eqref{eq:order}
or to those of $q_{15},\ldots,q_n$. Indeed every conjugate is an
eigenvalue, so Proposition~\ref{prop:list} applies whenever the largest
one is at most $q_{14}$. Write $P_m$ for the minimal polynomial
of $q_m$ and take $K=\QQ(q_n)$.

For $n\ne18$, the following data give the contradiction in
Proposition~\ref{prop:norm-primes}.
\[
\begin{array}{r|r|rr|rr}
 n&\ell&s&t&r&k\\ \hline
 15&61&14&22&31&2\\
 16&47&6&7&23&3\\
 17&1597&325&600&94&3\\
 19&37&11&7&9&2\\
 20&41&21&18&21&4\\
 21&421&50&148&422&3\\
 22&199&79&91&50&9\\
 23&28657&325&12127&28656&5
\end{array}
\]
In each row $\ell$ divides $P_n(0)$ exactly once. Thus
\eqref{eq:link} gives positive valuation of $f$ at a prime
dividing $q_n$, as in the norm argument above. The $d$-number
property gives negative valuation of every conjugate of $1/f$
at that prime. The residue $s$ is a simple root of $P_n$, and
$t$ is not a root. Neither occurs for any of the smaller orbits
on our list. The order and power tests are as before, with
$r\ell$ coprime to the conductor of $K$ (use $11$ at $n=22$).
The cosine terms therefore cancel, leaving just one conjugate of
$1/f$ integral at the prime, a contradiction.

For reproducibility, put $S_0=1$, $S_1=T-3$ and
$S_{j+1}=(T-3)S_j-S_{j-1}$. For $m=2j$ or $2j+1$ respectively,
\[
 \prod_{\substack{d\mid m\\d\ge3}}P_d(T)
   =\begin{cases}
      S_{j-1}(T)&(m=2j),\\
      S_j(T)+S_{j-1}(T)&(m=2j+1).
     \end{cases}
\]
This follows by substituting $T=3+2\cos\theta$ and using
$S_j(T)=\sin((j+1)\theta)/\sin\theta$. The identities determine
the polynomials recursively. The script \suppfile{check_scope.py}
checks the table and the comparisons that follow.

\para{Colliding residues at $n=18$}
Even a prime norm need not supply a pair of residues separated
from all smaller arithmetic candidates. For $q_{18}$ the norm is $19$.
Modulo $19$ the roots for $q_{18},q_{10},q_9$ are, respectively,
\[
 \{0,13,15\},\qquad \{8,18\},\qquad \{6,10,12\}.
\]
The residue zero is fixed by all power maps on inverse pairs.
The residues $13,15$ both come from reduced roots of unity of
order $20$ in the expression $2+\xi+\xi^{-1}$.
Their whole orbit is $\{8,10,13,15\}$, already accounted for by
the three polynomials. Thus cyclotomicity alone does not give
the required separation by a single comparison.

We use two comparisons. Substituting $6,16,13,10$ in the
polynomials of our list gives, in order, a root of $P_9$, no
root, a root of $P_{18}$, and a root of $P_9$, with no other
vanishings. Every other contribution over these residues is
therefore of the form $2+\xi+\xi^{-1}$. The reduced orders
over the first pair and the second pair are $5$ and $20$,
respectively. The original orders divide $20\cdot19^j$ for some
$j$, so the cosine weights are rational since $K$ has conductor
nine. The second power carries $6$ to $16$, and the ninth power
carries $13$ to $10$. Comparing $6$ and $16$ first shows that
the $q_9$ weight over $6$ is integral, taking absent weights to
be zero. This holds for every conjugate of that weight at the
same prime, since multiplying the residue idempotents by
$y_\sigma$ gives \eqref{eq:sum} with $\sigma(w_z)$ in place of
$w_z$. In particular the $q_9$ weight over $10$ is integral.
Comparing $13$ and $10$ now contradicts the negative valuation of
the $q_{18}$ weight over $13$.
\end{proof}

\subsection{Braided ambient categories}
For an inclusion $Y\hookrightarrow X$ in a braided category $\C$,
the algebra of dimension $|X|/|Y|$ lives in the category of
$Y$-bimodules. A braiding on $\C$ need not descend to this category.
In fact, restricting the ambient category to be modular leaves the
full set of connected indices unchanged.

\begin{proposition}\label{prop:ambient}
Every element of $\mathcal I$ is the index of a unital inclusion of
connected Frobenius algebras in a modular category with commutative
separable denominator.
\end{proposition}
\begin{proof}
Let $H\colon\mathcal B\to\D$ be a tensor functor between fusion
categories with right adjoint $J$. For a connected Frobenius algebra
$A$ in $\D$, the lax monoidal algebra $J(A)$ is the internal end
of the simple regular module $A$ for the action of $\mathcal B$
on $\D_A$ via $H$. Indeed
\[
 \Hom_{\mathcal B}(V,J(A))\simeq\Hom_\D(H(V),A)
 \simeq\Hom_{\D_A}(H(V)\otimes A,A).
\]
Composition on the right corresponds under adjunction to the
lax product followed by $J(m_A)$. Thus $J(A)$ is connected
Frobenius by Section~\ref{root}, taking the component of $A$ if
necessary. The same argument applies to the unit. Right adjoints
preserve monomorphisms, so $J(\one)\hookrightarrow J(A)$ is a
unital inclusion.

Choose $A$ of dimension the prescribed index. First take $H$ to
be $U\colon\mathcal Z(\D)\to\D$. Its right adjoint $I$ satisfies
\[
 UI(V)\simeq\bigoplus_{S\in\Irr(\D)} S\otimes V\otimes S^*,
 \qquad |I(V)|=|\D|\,|V|,
\]
and $I(\one)$ is commutative
\cite[Lemmas~8.12.1--8.12.2 and Proposition~9.2.2]{EGNO}.
This gives the desired quotient in a braided category $\mathcal B=\mathcal Z(\D)$.

To obtain a modular ambient category without choosing a pivot on $\D$,
use the braided forgetful functor $\widetilde{\mathcal B}\to\mathcal B$
from the sphericalization of \cite[Proposition~5.14 and its preceding
construction]{ENO}. Indeed, the braiding intertwines the chosen maps
to the double dual by naturality and the compatibility of the
double-dual tensor functor with the braiding. The right adjoint sends each simple to the sum of its two lifts, hence doubles
both dimensions. It preserves commutative algebras, since the lax
product of the right adjoint of a braided tensor functor is braided
by adjunction. Finally the braiding embeds $\widetilde{\mathcal B}$
fully faithfully in its modular Drinfeld center
\cite[Corollary~8.20.14]{EGNO}. The denominator is separable, since
the bimodule category of a connected Frobenius algebra in a fusion
category is semisimple by Corollary~\ref{cor:fusion} and
\cite[Theorem~2.18]{ENO}, so multiplication splits there.
\end{proof}

\section{Accumulation points through six}\label{accum}
Let $\mathcal P$ consist of the totally positive cyclotomic integers
$\alpha$ which are largest among their conjugates. This arithmetic set
contains $\mathcal I$ by Lemma~\ref{cyclo}. The bound below is uniform in both rank and conductor.

For the passage from bounded sums of roots of unity to a Laurent polynomial on a torus,
compare the general method of Bajpai, Das, Kedlaya and Mello \cite{BDKM}. We give the
equidistribution argument here. The additional restriction comes from imposing the same
one-sided bounds on every conjugate of the polynomial.

\begin{theorem}\label{house}
All accumulation points of $\mathcal P\cap(4,6]$ lie in
$\{5,3+2\sqrt2,6\}$. For every $4<B<3+2\sqrt2$, all but finitely many elements of
$\mathcal P\cap(4,B]$ have the form $3+2\cos(2\pi/n)$, $n\ge7$.
\end{theorem}
\begin{proof}
Let $\alpha_j$ be any sequence of distinct elements of
$\mathcal P\cap(4,B]$, where $4<B\le6$. We describe a subsequence. By
Loxton's bound \cite[Theorem 9.1.2]{CMS} a cyclotomic integer of bounded
house is a sum of a bounded number of roots of unity. Indeed, its mean
squared modulus is bounded by the square of its house. Passing to a
subsequence, write each $\alpha_j$ as a sum of $M$ roots of unity and
denote their tuple by $w_j$.

\smallskip\noindent
\textit{Step 1. A fixed polynomial on a torus.}
By a diagonal subsequence, for every $u\in\mathbb Z^M$ the monomial
$w_j^u$ is eventually constant or its order tends to infinity. The
eventually constant characters form a saturated subgroup, since if some
power is constant then the orders are bounded. Extend a basis of this
subgroup to a unimodular basis of $\mathbb Z^M$. In the new coordinates
$w_j$ becomes $(\xi,v_j)$ after discarding finitely many terms, where
$\xi$ is fixed and $v_j$ is a torsion point of a torus $\mathbb T^s$.
For every $u\in\mathbb Z^s\setminus\{0\}$ the order of $v_j^u$ tends
to infinity. Inverting the monomial change of coordinates gives
\[
              \alpha_j=P(v_j),\qquad
 P\in\mathbb Z[\zeta_D][z_1^{\pm1},\ldots,z_s^{\pm1}],
\]
where $D$ is a common order for the fixed roots. The polynomial is
nonconstant since the $\alpha_j$ are distinct.

For each embedding $\sigma$ of $\mathbb Q(\zeta_D)$ we claim
\begin{equation}\label{range}
                  P^\sigma(\mathbb T^s)\subseteq[0,B].
\end{equation}
Write $\sigma(\zeta_D)=\zeta_D^a$ and let $L_j$ be a common multiple of
$D$ and the order of $v_j$. As $\ell$ runs over the units modulo $L_j$
congruent to $a\bmod D$, the points $v_j^\ell$ become equidistributed.
Indeed, expand the congruence indicator in additive characters modulo $D$.
For a nontrivial character $u$, each resulting average over all units,
up to a fixed scalar, is
\[
 \frac1{\varphi(L_j)}
 \sum_{\ell\in(\mathbb Z/L_j)^\times}
       (\zeta_D^b v_j^u)^\ell
       =\frac{\mu_{\rm ar}(t_j)}{\varphi(t_j)},\qquad
       t_j=\operatorname{ord}(\zeta_D^b v_j^u)\longrightarrow\infty .
\]
Here the numerator on the right is the M\"obius function, by the sum
of primitive roots. The congruence cuts out a fraction $1/\varphi(D)$
of the units. The character criterion for equidistribution proves the
claim, since $P^\sigma(v_j^\ell)$ is a conjugate of $\alpha_j$.

\noindent\textit{Step 2. A short interval forces one frequency.}
Restrict $P$ to $z\mapsto(z^{m_1},\ldots,z^{m_s})$ for an integral
vector separating all exponents in the support, their negatives and
zero. Real-valuedness gives the expression
\[
                c_0+\sum_{j=1}^d(c_jz^j+\overline{c_j}z^{-j}),
                \qquad c_d\ne0 .
\]
No two terms have been merged. Complex conjugation commutes with every
$\sigma$ here. For each embedding separately rotate $z$ so that the
top coefficient becomes $t=|\sigma c_d|$, and write $b_j$ for the
rotated coefficients and $a=\sigma c_0$. Averaging on $z^d=1$ and
$z^d=-1$ in \eqref{range} gives
\[
                         2t\le a\le B-2t .
\]
In particular $c_d\overline{c_d}$ is a totally positive algebraic integer
of house at most $(B/4)^2<(3+\sqrt5)/2$. The same Kronecker argument as in
Lemma~\ref{lem:gram} makes its largest conjugate $2+2\cos(2\pi/m)$. The only possibilities are $1$ and $2$, so $t$ is constant across embeddings, equal to $1$ or $\sqrt2$.

For $0<j<d$ the absolute value of a Fourier coefficient of a nonnegative
function on a finite circle is bounded by its mean. Write $G$ for the
rotated polynomial. On $z^d=1$ apply this to $B-G$ and on $z^d=-1$
to $G$. Taking the coefficient against $z^{-j}$ gives respectively
\[
 |b_j+\overline{b_{d-j}}|\le B-a-2t,\qquad
 |b_j-\overline{b_{d-j}}|\le a-2t .
\]
Consequently $|\sigma c_j|\le(B-4t)/2\le1$. A nonzero $c_j$ would
force all its conjugates to have modulus one, hence $B=6$, $t=1$
and equality in both Fourier bounds.

We rule out equality. On either grid $z^{-j}$ must be constant on
the support of the corresponding nonnegative function by equality in
the triangle inequality. Off its support the angular derivative $G'$
vanishes, since $G$ attains a global extremum there. The unweighted
average of $G'$ on each grid is zero, since the top harmonic is real
at the grid points and all lower frequencies average to zero. The
average of $z^{-j}G'$ therefore also vanishes, even when the support
is empty. The two grids give
\[
       j b_j-(d-j)\overline{b_{d-j}}=0,\qquad
       j b_j+(d-j)\overline{b_{d-j}}=0 ,
\]
a contradiction. Thus all lower nonconstant frequencies vanish.

\smallskip\noindent
\textit{Step 3. The limiting values.}
All conjugates of $c_0$ lie in $[2,4]$. Either one is an endpoint,
or the norm of $c_0-3$ forces $c_0=3$. The case $c_0=2$ cannot
give $\alpha_j>4$. If $t=\sqrt2$ then $c_0=3$.
Since no frequencies merged, the original polynomial has the form
\[
          P(z)=c_0+c z^u+\bar c z^{-u},\qquad u\ne0,\quad |c|=t.
\]
Its maximum $c_0+2t$ is approached by conjugates of $\alpha_j$ by
Step 1 with the identity embedding. Since each $\alpha_j$ is the largest
of its conjugates, the subsequence tends to this maximum. If $B<3+2\sqrt2$
only $c_0=3$, $t=1$ is possible. Then $c$ is a root of unity by
Kronecker's theorem, so the largest conjugate is $3+2\cos(2\pi/n)$
where $n$ is the order of $c v_j^u$. These orders tend to infinity.
Applying the argument to any sequence of exceptions proves the assertion.
\end{proof}

This proves Theorem~\ref{mainlim}. For finite-depth irreducible subfactors
only $3+2\sqrt2$ and $6$ remain possible limits in this range. Indeed,
the list below five is finite above four \cite[Theorem 4.1]{JMS},
and the proof shows that a sequence of distinct indices converging to five must eventually
consist of $q_n<5$. Section~\ref{graphs} realizes all three limits when
connectedness is dropped.

\section{Indices in a Morita class}\label{sec:morita}
To study products we first fix the ambient category. Changing the
denominator replaces this category by a Morita partner. Keeping track
of all such partners leads to a useful description by simple bimodules.
For a complex fusion category $\C$ put
$|\C|=\sum_{X\in\Irr(\C)}|X|^2$. Define
\begin{equation}\label{eq:mor-sets}
 \mathsf A(\C)=\{|A|: A\text{ connected Frobenius in }\C\},
 \qquad
 \M(\C)=\bigcup_{\C'\sim_{\rm Mor}\C}\mathsf A(\C').
\end{equation}
Here $\C'\sim_{\rm Mor}\C$ means that $\C'$ is tensor equivalent to
the category of $\C$-module endofunctors of an indecomposable finite
semisimple left $\C$-module category, with reverse composition
\cite[Def.~7.12.17]{EGNO}. In a
fixed category, an index of a unital inclusion of connected Frobenius
algebras belongs to $\M(\C)$ by the reduction in
Section~\ref{root}. We distinguish this assertion from membership in
$\mathsf A(\C)$. The union of the latter sets over all $\C$ is $\mathcal I$.
For any full fusion subcategory $\E\subseteq\C$ one has
$\mathsf A(\E)\subseteq\mathsf A(\C)$, since the inclusion preserves
Frobenius--Perron dimensions and connectedness.
\para{Changing the base algebra}
Write $\C[B]={}_B\C_B$ for the fusion category of $B$-bimodules with
relative tensor product, for $B$ a connected Frobenius algebra. Right
$B$-modules are semisimple and the regular module is simple by
Corollary~\ref{cor:fusion}. If $B\hookrightarrow A$ is a unital
inclusion of such algebras, $A$ viewed as a $B$-bimodule is a connected
Frobenius algebra in $\C[B]$, of dimension $|A|/|B|$.
Indeed, in the linking category of the module categories for $B$ and $A$,
the $B$--$A$ bimodule $m=A$ is simple since the right regular $A$-module
is simple. Its internal end $mm^*$ is $A$ with its $B$-actions. The
multiplication is induced by multiplication in $A$, since extension
of scalars is left adjoint to restriction. This gives the claim by
Proposition~\ref{prop:eg} and Section~\ref{root}.

\para{Restriction to a fusion subcategory}
If $\E\subseteq\C$ is a fusion subcategory, the sum
of the simple summands of $A$ belonging to $\E$, with full multiplicities,
is a unital subalgebra with a nondegenerate restricted Frobenius form.
Indeed, it is closed under products
and the perfect pairing is orthogonal across this decomposition, since
$\E$ is closed under duals.
\subsection{Simple bimodules and module functors}
Every number in $\M(\C)$ has the form
\begin{equation}\label{eq:mor-M}
             q(M)=\frac{|M|^2}{|A|\,|B|},
\end{equation}
where $A,B$ are connected Frobenius algebras in $\C$ and $M$ is a
simple $A$--$B$ bimodule. Indeed, module categories over a Morita
dual are obtained by taking module functors from the corresponding
indecomposable $\C$-module category to another one
\cite[Thms.~7.10.1 and~7.12.16, Prop.~7.11.1]{EGNO}.
Choosing a simple generator in each gives $A,B$ as internal ends.
In this model the internal end of $M$ is $M\otimes_B N$ in
$\C[A]$, where $N$ represents the right adjoint of
$-\otimes_A M\colon\C_A\to\C_B$. Here $\C_A$ denotes right
$A$-modules. In fact, for any $Z\in\C$ we have
\begin{equation}\label{eq:mor-dual}
 \Hom_{\C}(Z,N)\simeq\Hom_{\C_A}(Z\otimes A,N)
 \simeq\Hom_{\C_B}(Z\otimes M,B)
 \simeq\Hom_{\C}(Z\otimes M,\one),
\end{equation}
where the last step uses $B\simeq B^*$ as right $B$-modules via the
Frobenius form. Hence $N$ has underlying object $M^*$.
Applying Proposition~\ref{prop:eg} twice gives \eqref{eq:mor-M}.
Conversely, every such internal end is connected Frobenius.
This description also shows that $\M(\E)\subseteq\M(\C)$
for every full fusion subcategory $\E\subseteq\C$, since the bimodule
remains simple and all three dimensions in~\eqref{eq:mor-M} are
preserved.

If $H$ is the functor represented by $M$, put $q(H)=q(M)$. To see
this number on the multiplicity matrix $W$ of $H$, write $x$ and $y$
for the vectors of underlying dimensions of the simple modules in
the source and target, respectively. By Proposition~\ref{prop:eg} and adjunction,
\[
 Wy=\frac{|M|}{|A|}\,x,\qquad
 W^{\mathsf T}x=\frac{|M|}{|B|}\,y,\qquad
 \rho(WW^{\mathsf T})=q(H).
\]
Both vectors are strictly positive. Interchanging left
and right in~\eqref{eq:mor-M} gives
$\M(\C^{\rev})=\M(\C)$. External products of simple bimodules give
$\M(\C)\M(\D)\subseteq\M(\C\boxtimes\D)$, where products of sets
are taken elementwise.

\para{Dimension weights}
For a fusion category $\mathcal B$ acting on a finite semisimple category
$\mathcal L$ we write $[u,u]_{\mathcal B}$ for the internal end of $u$.
It represents $X\mapsto\Hom_{\mathcal L}(Xu,u)$ and has multiplication
induced by composition. For $u$ simple, this is a connected Frobenius
algebra by the linking construction in Section~\ref{root}. Restricting
the action to a fusion subcategory gives a unital inclusion of internal
ends, since it takes the full sum of the corresponding isotypic components
and restricts composition.

\begin{lemma}\label{lem:mass}
Let $d_i>0$ be weights on the simples $i$ of an indecomposable
$\mathcal B$-module category, satisfying
$\sum_j[Xi:j]d_j=|X|d_i$. For each simple $u$ one has
\begin{equation}\label{eq:modulemass}
 |[u,u]_{\mathcal B}|=\frac{|\mathcal B|\,d_u^2}{\sum_i d_i^2}.
\end{equation}
\end{lemma}
\begin{proof}
With inputs in rows write $N_X=([Xi:j])_{i,j}$ and put
$R=\sum_{X\in\Irr(\mathcal B)}|X|N_X$.
Rigidity gives $R^{\mathsf T}=R$ and $R^2=|\mathcal B|R$ by the
regular element identity. Indecomposability implies that every
entry is positive, since a path of simple actions gives a tensor
product connecting its endpoints. As $Rd=|\mathcal B|d$, Perron's
theorem gives $R=|\mathcal B|dd^{\mathsf T}/(d^{\mathsf T}d)$.
Its $u,u$ entry is the dimension in question.
\end{proof}
\begin{lemma}[Induction from a fusion subcategory]\label{lem:scale}
Let $\mathcal T\subseteq\mathcal L$ be a fusion subcategory.
Let $\mathcal U$ be an indecomposable $\mathcal L$-module category,
$\mathcal U_0$ a component of its restriction to $\mathcal T$, and
$H\colon\mathcal U_0\to\mathcal V$ a simple $\mathcal T$-module functor
to an indecomposable module category. For any simple $u\in\mathcal U_0$,
\[
 q(H)\frac{|[u,u]_{\mathcal L}|}{|[u,u]_{\mathcal T}|}
 \ \in\ \M(\mathcal L).
\]
\end{lemma}
\begin{proof}
Put $J=[u,u]_{\mathcal T}$, $Q=[u,u]_{\mathcal L}$, and choose a
simple $v\in\mathcal V$ with $B=[v,v]_{\mathcal T}$. Represent $H$ by
a simple $J$--$B$ bimodule $N$ in $\mathcal T$. The complement $Q'$ of
$J$ in $Q$ has no summand in $\mathcal T$. By rigidity this remains
true after tensoring on either side by objects of $\mathcal T$. Thus
$Q'$ is a $J$-subbimodule and $Q'\otimes_J N$ has no summand in
$\mathcal T$. Adjunction gives
\[
 \End_{Q\text{-}B}(Q\otimes_J N)
 \simeq\Hom_{J\text{-}B}(N,N\oplus (Q'\otimes_J N))
 \simeq\kk .
\]
Hence the induced bimodule is simple. Its underlying dimension is
$|Q|\,|N|/|J|$ by Proposition~\ref{prop:eg}. Substitution
in~\eqref{eq:mor-M} proves the assertion.
\end{proof}
\para{Unitary realizations}
Call a category Galois conjugate to a unitary category if transport
of scalars by some automorphism of $\kk$ makes it unitarizable.
Transport preserves all fusion multiplicities, hence all
Frobenius--Perron dimensions. Moreover, it transports the module and
bimodule categories along with the algebra. By
\cite[Cor.~5.13]{CFHPS}, all Morita duals of a unitary category are
unitarizable. Thus the same automorphism works for every Morita dual
of a given category and every full fusion subcategory of such a dual.
By \cite[\S6.2, pp.~17--18]{BP}, $\mathsf A(\C)\subseteq\mathcal S$
whenever $\C$ is Galois conjugate to a unitary category.
Also $|\C|\in\mathcal S$ in this case. Indeed, in the module category
$\C$ over $\C\boxtimes\C^{\rm rev}$, acting on the left and right,
the internal end of the unit is
$\bigoplus_{X\in\Irr(\C)}X\boxtimes X^*$.
Here $\C^{\rm rev}$ has reversed tensor product.
Finally, $\mathcal S$ is closed under products by taking external
products of connected algebras in unitary categories.
\subsection{Finite group gradings}
We use the sets in~\eqref{eq:mor-sets}. For a finite group $G$,
a $G$-grading of $\C$ is a decomposition
$\C=\bigoplus_{g\in G}\C_g$ with $\C_g\C_h\subseteq\C_{gh}$
and $\C_g^*=\C_{g^{-1}}$. Write $\D=\C_e$ for its neutral component.

\begin{proposition}\label{prop:mor-grading}
If $A=\bigoplus_g A_g$ is a connected Frobenius algebra in $\C$,
its support $H=\{g:A_g\ne0\}$ is a subgroup of $G$. Moreover,
\begin{equation}\label{eq:mor-order}
    |A|=|H|\,|A_e|,\qquad
    \M(\C)\subseteq\bigcup_{n=1}^{|G|^2} n\M(\D).
\end{equation}
In particular $\mathsf A(\D)\subseteq\mathcal S$ implies
$\mathsf A(\C)\subseteq\mathcal S$, and the analogous implication
holds for $\M$.
\end{proposition}

\begin{proof}
Put $P=A_e$. As above $P$ is connected Frobenius. The category
$\C[P]$ is graded by the degrees of the underlying objects, since the
balancing algebra has degree $e$. The algebra $A'$ obtained by changing
base from $\one$ to $P$ has neutral component the tensor unit $P$.
Write $m$ for the simple regular right $A'$-module.
For simple objects $X,Y$ of the same degree in $\C[P]$ we have
\begin{equation}\label{eq:mor-grading-simple}
 \Hom(Xm,Ym)\simeq\Hom(Y^*X,A')\simeq\Hom(Y^*X,\one).
\end{equation}
Thus $Xm$ is simple. A summand $X$ of $A'$ satisfies $Xm\simeq m$
by adjunction, and conversely. This forces $|X|=1$ by taking dimensions
of the underlying objects in $\C[P]$.
Formula~\eqref{eq:mor-grading-simple}
shows uniqueness in each degree and adjunction gives multiplicity one.
The stabilizer of $m$ among invertible objects is a group and maps
isomorphically to $H$ under the degree map. The multiplication maps
between its summands in $A'$ are isomorphisms, since they correspond
to compositions of isomorphisms acting on $m$. Now $|A'|=|H|$,
which proves the first formula.

\para{The Morita assertion}
Take a simple $A$--$B$ bimodule $M$ as in~\eqref{eq:mor-M}.
Put $P=A_e$, $R=B_e$, and let $H,K$ be the respective supports.
Use the graded linking category with diagonal corners $\C[P]$ and
$\C[R]$ and off-diagonal corner $ {}_P\C_R$. By the first part,
$A$ and $B$ in these corners are sums of invertibles $U_h,V_k$
indexed by $h\in H$, $k\in K$, respectively.
Regard $M$ as a $P$--$R$ bimodule. The action maps
$U_h\otimes_P M\to M$ and $M\otimes_R V_k\to M$ are isomorphisms
by the inverse group elements and the module axioms. The simple
summands of $M$ therefore form a single orbit under
\begin{equation}\label{eq:mor-action}
 (h,k)\cdot x=U_h\otimes_P x\otimes_R V_{k^{-1}} .
\end{equation}
Indeed, the sum of all isotypic components in one orbit is an
$A$--$B$ subbimodule. The common multiplicity is an integer $t\ge1$.
All summands have equal underlying dimension by
Proposition~\ref{prop:eg} since $|U_h|=|P|$ and $|V_k|=|R|$ in $\C$.

For a representative $x$ of degree $g$ let $L$ be its stabilizer.
The relation $hgk^{-1}=g$ for $(h,k)\in L$ makes both projections
of $L$ injective. The orbit has size $|H||K|/|L|$, giving
\begin{equation}\label{eq:mor-orbit}
 \frac{|M|^2}{|A|\,|B|}
 = t^2[H:\operatorname{pr}_H L][K:\operatorname{pr}_K L]\,
       \frac{|x|^2}{|P|\,|R|}.
\end{equation}
The last factor is the dimension of $x\otimes_R x^*$ in $\C[P]$.
This internal end is connected Frobenius, and its degree is $e$, so
it belongs to $\D[P]$. Thus the factor lies in $\M(\D)$.
To bound the integer multiplier, induce $x$ to
$I(x)=A\otimes_P x\otimes_R B$. By adjunction $[I(x):M]=t$ and
$\dim_{\kk}\End_{A\text{-}B}I(x)=|L|$, since restriction of $I(x)$
is the sum over $H\times K$ of the translates of $x$. Therefore
$t^2\le |L|$ and the multiplier is at most $|H||K|/|L|\le|G|^2$.
Every positive integer belongs to $\mathcal S$, as witnessed by the
graded group algebra of a cyclic group. This proves the last assertions.
\end{proof}

\section{Indices in a Deligne product}\label{sec:arbitrary}
\subsection{The dimension of a connected algebra}
We call the two restrictions of an algebra to the individual factors
its \emph{pure parts}. In general, changing the base by one pure part
can change the other. The order of the two steps below is important.

For connected \'etale (commutative separable) algebras in products of
braided fusion categories a related dimension formula occurs in
\cite[Lem.~3.5 and Thm.~3.6]{DNO}. We give a numerical factorization
for general connected Frobenius algebras. We take the two changes of base successively.

\begin{proposition}\label{prop:mor-product}
Let $A$ be a connected Frobenius algebra in $\C\boxtimes\D$.
There are connected Frobenius algebras $B\in\C$, $D\in\D$, and
fusion subcategories $\E\subseteq\C[B]$, $\mathcal F\subseteq\D[D]$
whose based rings are anti-isomorphic, such that
\begin{equation}\label{eq:mor-product}
                 |A|=|B|\,|D|\,|\E| .
\end{equation}
\end{proposition}
\begin{proof}
First take $B\boxtimes\one$ to be the part of $A$ supported on
$\C\boxtimes\Vect$. Changing base gives an algebra $A_1$ in
$\C[B]\boxtimes\D$, of dimension $|A|/|B|$. The part of $A_1$ supported
on the first factor is just the unit. Indeed, every morphism of
$B$-bimodules $T\boxtimes\one\to A$ factors through
$B\boxtimes\one$ by the choice of $B$.

Now take $\one_{\C[B]}\boxtimes D$ to be the part of $A_1$ supported
on the second factor and change base again. We get a connected
Frobenius algebra $A_2$ in $\C[B]\boxtimes\D[D]$ of dimension
$|A|/(|B|\,|D|)$. Its part on the second factor is the unit by the
same argument. Its part on the first factor is still the unit, since
restriction along the unit of $D$ gives an injection
\begin{equation}\label{eq:mor-inj}
 \Hom_{\C[B]\boxtimes\D[D]}(T\boxtimes D,A_2)
 \longrightarrow
 \Hom_{\C[B]\boxtimes\D}(T\boxtimes\one,A_1).
\end{equation}
Indeed, right $D$-linearity determines a map from the free right
module by its restriction. The two successive steps avoid any
commutativity assumption on the original subalgebras.

Let $m$ be the simple regular right $A_2$-module. Use $Xm$ and $Ym$
for the actions of $X\in\C[B]$ and $Y\in\D[D]$, respectively.
Both functors to the category of right $A_2$-modules are fully faithful.
For instance $\Hom(Xm,X'm)$ identifies by rigidity and free module
adjunction with $\Hom((X'^*X)\boxtimes\one,A_2)$, hence with
$\Hom(X,X')$ by triviality of the first part. In particular simple objects
go to simples. Match $X$ and $Y$ if $Xm\simeq Ym$. For simples,
\begin{equation}\label{eq:mor-matching}
 [A_2:X\boxtimes Y^*]=\dim_{\kk}\Hom(Xm,Ym).
\end{equation}
This is zero or one and both projections of the matching are injective.
The matched simples span fusion subcategories. Indeed, the units match,
duals match by rigidity and commutation of the two actions, and if
$X_i$ matches $Y_i$ for $i=1,2$ then
$(X_1X_2)m\simeq (Y_2Y_1)m$. Decomposing both sides into simples
gives closure under constituents and reversal of the fusion rules.
Denote the subcategories spanned by the matched simples by $\E$ and
$\mathcal F$, respectively. The matching preserves Frobenius--Perron
dimensions.
Summing~\eqref{eq:mor-matching} gives $|A_2|=|\E|$, as claimed.
\end{proof}
\begin{corollary}\label{cor:mor-product}
If each $\C_i$ is Galois conjugate to a unitary category, then
\begin{equation}\label{eq:mor-good}
 \mathsf A(\C_1\boxtimes\cdots\boxtimes\C_n)\subseteq\mathcal S.
\end{equation}
The automorphisms for the different factors may be chosen independently.
The same conclusion holds for every fusion subcategory of this product.
\end{corollary}
\begin{proof}
In Proposition~\ref{prop:mor-product} take $\C=\C_1$ and
$\D=\C_2\boxtimes\cdots\boxtimes\C_n$. Both $|B|$ and $|\E|$ are
unitarily realizable using the first automorphism. Induction on $n$
gives $|D|\in\mathcal S$. Apply~\eqref{eq:mor-product}.
\end{proof}
This proves a statement about dimensions of connected algebras.
For arbitrary inclusions in the product, one must also control
its Morita duals.
\subsection{Bimodules and module functors}\label{sec:folding}
The matching of based rings lifts to a tensor equivalence after
reversing one product. This lets us interpret the multiplicities of
a bimodule as the entries of a module functor matrix.

Here $\mathcal T^{\rm rev}$ denotes reversal of the tensor product,
whereas $\mathcal U^{\rm op}$ reverses morphisms. All functors below
are $\kk$-linear. A left dual $ X^*$ has evaluation
$ X^*\otimes X\to\one$. We suppress the canonical associativity and
unit constraints in formulas for actions.

\begin{lemma}\label{lem:action}
Let $\mathcal T,\mathcal T'$ be complex fusion categories and $K$ a
connected Frobenius algebra in $\mathcal T\boxtimes\mathcal T'$.
Suppose the summands of $K$ supported on either factor alone consist
just of the unit and the simple constituents in each projection of
its support generate the corresponding factor.
Then $K$ determines a tensor equivalence
$\theta:\mathcal T^{\rm rev}\longrightarrow\mathcal T'$.
For finite semisimple left module categories $\mathcal U$ over
$\mathcal T$ and $\mathcal V$ over $\mathcal T'$, equip
$\mathcal U^{\rm op}$ and $\mathcal V$ with right $\mathcal T$-actions
\begin{equation}\label{eq:action-actions}
 u^{\rm op}\triangleleft X=(X^*\triangleright u)^{\rm op},
 \qquad
 v\triangleleft X=\theta(X)\triangleright v .
\end{equation}
There is an equivalence of categories
\begin{equation}\label{eq:action}
 {}_K(\mathcal U\boxtimes\mathcal V)
 \simeq \operatorname{Fun}_{\mathcal T}(\mathcal U^{\rm op},\mathcal V).
\end{equation}
For a left $K$-module $Z$, the matrix of the corresponding module
functor $H_Z$ has entries
\begin{equation}\label{eq:action-matrix}
 [H_Z(u^{\rm op}):v]=[Z:u\boxtimes v],
 \qquad u\in\Irr(\mathcal U),\quad v\in\Irr(\mathcal V).
\end{equation}
In particular a simple $Z$ is supported on just one pair of
indecomposable module components.
\end{lemma}

\begin{proof}
Put $\mathcal W=(\mathcal T\boxtimes\mathcal T')_K$ and let $k$ be
the regular right $K$-module. By Corollary~\ref{cor:fusion}, $\mathcal W$
is semisimple. The matching argument of
Proposition~\ref{prop:mor-product}, applied directly to $K$,
shows that $X\mapsto Xk$ and $Y\mapsto Yk$ are fully faithful and
their images coincide. Indeed the matched simples span fusion
subcategories containing both projections of the support, hence the
whole factors. Every object of $\mathcal W$ is a summand of a free
module, and each $(X\boxtimes Y)k$ is in that common image by
commutation of the two actions. Thus $\mathcal W$ is the regular left
$\mathcal T$-module category via $X\mapsto Xk$.

The $\mathcal T'$-action defines a tensor functor
$\mathcal T'\to\End_{\mathcal T}(\mathcal W)$, with tensor product
given by usual composition of endofunctors. Under the preceding
identification every $\mathcal T$-module endofunctor is right
multiplication by its value at the unit, and transformations are
determined freely by their value there. Thus
$\End_{\mathcal T}(\mathcal W)\simeq\mathcal T^{\rm rev}$ as tensor
categories. The action functor is an equivalence because evaluation
at $k$ is $Y\mapsto Yk$. Take a monoidal quasi-inverse $\theta$.
This identifies $\mathcal W$ with the regular $\mathcal T$-bimodule
category, including the commuting action constraints.

Evaluation at $k$ identifies
$\operatorname{Fun}_{\mathcal T\boxtimes\mathcal T'}
(\mathcal W,\mathcal U\boxtimes\mathcal V)$
with left $K$-modules in the target. Indeed the image of
$K\otimes k\to k$ gives the left action. Conversely a left module
$Z$ gives the functor $N\mapsto N\otimes_K Z$, the coequalizer of
the two action maps. The module constraints descend since tensoring
is exact. For any module functor $P$, the action $N\otimes K\to N$
induces $N\otimes_K P(k)\to P(N)$, an isomorphism on free modules
and therefore on their summands. Also $k\otimes_K Z\simeq Z$.

In the regular bimodule description such a functor is $X\mapsto XZ$
with natural isomorphisms $\alpha_X:XZ\to ZX$ satisfying
\begin{equation}\label{eq:action-coherence}
 \alpha_{\one}=\id_Z,\qquad
 \alpha_{XY}=(\alpha_X\triangleleft Y)
                 \circ(X\triangleright\alpha_Y).
\end{equation}
Indeed, left linearity determines the functor and right linearity at
the unit gives $\alpha_X$. Conversely its right constraint at $P,X$
is $P\triangleright\alpha_X$, with the module axiom given precisely
by~\eqref{eq:action-coherence}.

Finally, the ordinary equivalence
$\mathcal U\boxtimes\mathcal V\simeq
\operatorname{Fun}(\mathcal U^{\rm op},\mathcal V)$
sends $a\boxtimes b$ to $u^{\rm op}\mapsto\Hom_{\mathcal U}(u,a)\otimes b$,
where the vector space acts by copies of $b$. This is an equivalence
by decomposition into simples. Under it $XZ$ gives
$H_Z(-\triangleleft X)$ by
$\Hom(u,Xa)\simeq\Hom(X^* u,a)$, and $ZX$ gives
$H_Z(-)\triangleleft X$. By the canonical duality constraint
$ (XY)^*\simeq Y^*\,X^*$,~\eqref{eq:action-coherence} is the
right module functor axiom for the actions~\eqref{eq:action-actions}.
Morphisms respecting the $\alpha_X$ correspond to module natural
transformations. This proves~\eqref{eq:action} and
\eqref{eq:action-matrix}. Decomposing source and target by module
components decomposes every module functor as a direct sum over
pairs of components, proving the last assertion.
\end{proof}

\para{Two commuting algebra actions}
Let $\mathcal U$ be a $\C_0$--$\C_1$ bimodule category and $\mathcal V$
a $\D_0$--$\D_1$ bimodule category. Suppose $A\in\C_0\boxtimes\D_0$
and $B\in\C_1\boxtimes\D_1$ are connected Frobenius algebras with
trivial pure parts. Let $\E,\E'$ be the fusion subcategories generated
by the projections of the support of $A$ and $\mathcal F,\mathcal F'$
those for $B$. Set
\begin{equation}\label{eq:action-pair}
 \mathcal T=\E\boxtimes\mathcal F^{\rm rev},\qquad
 \mathcal T'=\E'\boxtimes(\mathcal F')^{\rm rev},\qquad
 K=A\boxtimes B^{\rm rev}.
\end{equation}
Here $B^{\rm rev}$ is $B$ with the same multiplication viewed in the
tensor-reversed category. Regrouping the factors puts $K$ in
$\mathcal T\boxtimes\mathcal T'$ and gives it the hypotheses of
Lemma~\ref{lem:action}. The action of $X\boxtimes Y$ on $\mathcal U$
is $u\mapsto XuY$, and similarly for $\mathcal V$. A left $K$-action
is exactly a commuting left $A$-action and right $B$-action, by
restriction to the two units and composition of the actions. Thus
\eqref{eq:action} applies directly to $A$--$B$ bimodules.

\subsection{The product formula}
Write $\widehat{\C}=\C\boxtimes\C^{\rev}$.
\begin{theorem}\label{thm:mixed}
For any two complex fusion categories one has
\begin{equation}\label{eq:productM}
  \boxed{\quad \M(\C\boxtimes\D)\ \subseteq\
       \M(\widehat{\C})\,\M(\widehat{\D}).\quad}
\end{equation}
More precisely, every index on the left has the factorization~\eqref{eq:folded} below.
\end{theorem}

\begin{proof}
Start with connected Frobenius algebras $A_0,A_1$ in $\C\boxtimes\D$
and a simple $A_0$--$A_1$ bimodule $M$. Its index is
$q(M)=|M|^2/(|A_0|\,|A_1|)$ by~\eqref{eq:mor-M}.

\para{The two changes of base}
Apply Proposition~\ref{prop:mor-product} separately to the two
algebras. For $i=0,1$ write $B_i,D_i$ for the two successive choices,
$P_i=B_i\boxtimes D_i$, and $\C_i=\C[B_i]$, $\D_i=\D[D_i]$.
Both changes together amount to passing to $P_i$-bimodules.
Indeed the second inclusion is a map $B_i\boxtimes D_i\to A_i$
of $B_i$-bimodules. Its multiplicativity over $B_i$ gives ordinary
multiplicativity by precomposing with the balancing quotient, and
its unit restricts to the first inclusion. Giving the second pair of
actions in the first bimodule category is exactly giving commuting
actions of the two tensor factors of $P_i$ on each side.

Write $A,B$ for the resulting algebras in
$\C_0\boxtimes\D_0,\C_1\boxtimes\D_1$, respectively.
The object $M$ becomes a simple $A$--$B$ bimodule $Z$ in
\begin{equation}\label{eq:linkUV}
   \mathcal U\boxtimes\mathcal V,\qquad
   \mathcal U={}_{B_0}\C_{B_1},\qquad \mathcal V={}_{D_0}\D_{D_1}.
\end{equation}
Indeed, the original action maps factor through the two balanced
products. Conversely precomposition with these quotients recovers
the actions, including their restriction to $P_0,P_1$ by unitality.
The same morphisms commute with the actions in the two descriptions.

Use $\E,\E',\mathcal F,\mathcal F',\mathcal T,\mathcal T'$ from
\eqref{eq:action-pair}. Put $e=|\E|=|\E'|=|A|$ and
$f=|\mathcal F|=|\mathcal F'|=|B|$. Thus
$|A_0|=|P_0|e$ and $|A_1|=|P_1|f$.
For simples $u,v$ in the two categories of~\eqref{eq:linkUV} put
\begin{equation}\label{eq:linkweights}
    x_u=\frac{|u|_{\C}}{\sqrt{|B_0|\,|B_1|}},\qquad
    y_v=\frac{|v|_{\D}}{\sqrt{|D_0|\,|D_1|}},\qquad
    W_{uv}=[Z:u\boxtimes v].
\end{equation}
The subscripts on dimensions indicate the underlying objects.
By Proposition~\ref{prop:eg} these weights multiply by the corresponding
dimensions under both actions.

\para{The factor from the functor}
By Lemma~\ref{lem:action}, $W$ is the matrix of a simple module
functor $H$ between one pair of components
$\mathcal U_0^{\rm op},\mathcal V_0$ for the right $\mathcal T$-actions.
Restrict $W,x,y$ to these components and put
$r=x^{\mathsf T}x$, $s=y^{\mathsf T}y$. Then
\begin{equation}\label{eq:intert}
 Wy=\lambda x,\qquad W^{\mathsf T}x=\mu y,\qquad
 \lambda r=x^{\mathsf T}Wy=\mu s
\end{equation}
for positive scalars $\lambda,\mu$. Indeed, $W$ intertwines the action
matrices and $W^{\mathsf T}$ does so in reverse by rigidity. The
positive eigenline of the regular element is unique on each component.
The weights still work after taking duals and transporting across
the tensor equivalence, since these operations preserve dimensions.

Viewing right $\mathcal T$-modules as left $\mathcal T^{\rev}$-modules,
we can apply the matrix description of~\eqref{eq:mor-M}. This gives
\begin{equation}\label{eq:factorone}
 \lambda\mu=\rho(WW^{\mathsf T})=q(H)\in\M(\mathcal T)
 \subseteq \M(\C_0\boxtimes\C_1^{\rev})=\M(\widehat{\C}).
\end{equation}
The last equality uses the
external product of Morita equivalences, reversing the second one.

\para{The two remaining factors}
The entire category $\mathcal U$ is indecomposable under $\C_0$
alone. In fact for simple $u,u'$ the object $u'\otimes_{B_1}u^*$
acting on $u$ contains $u'$, by the unit summand of $u^*u$.
The internal end of $u$ for this action has dimension $x_u^2$ by
\eqref{eq:mor-M}. Thus~\eqref{eq:modulemass} gives
$\sum_{u\in\Irr(\mathcal U)}x_u^2=|\C_0|$. Likewise the full sum
of $y_v^2$ is $|\D_1|=|\D_0|$, using the right $\D_1$-action and \cite[Cor.~7.16.7]{EGNO}.

Fix $u\in\Irr(\mathcal U_0)$. Restrict the action on $\mathcal U$
from $\C_0\boxtimes\mathcal F^{\rev}$ to $\mathcal T$.
For the larger category the action is indecomposable, and for
the smaller one the component of $u$ is $\mathcal U_0$. Applying
\eqref{eq:modulemass} twice gives the index of a unital inclusion
\begin{equation}\label{eq:factortwo}
 \frac{|[u,u]_{\C_0\boxtimes\mathcal F^{\rev}}|}
      {|[u,u]_{\mathcal T}|}
  =\frac{f x_u^2}{ef x_u^2/r}=\frac r e
  \in\M(\C_0\boxtimes\mathcal F^{\rev})\subseteq\M(\widehat{\C}).
\end{equation}
On the other side use $v\in\Irr(\mathcal V_0)$ and restrict from
$\E'\boxtimes\D_1^{\rev}$ to $\mathcal T'$. This gives
\begin{equation}\label{eq:factorthree}
 \frac{|[v,v]_{\E'\boxtimes\D_1^{\rev}}|}
      {|[v,v]_{\mathcal T'}|}
   =\frac{e y_v^2}{ef y_v^2/s}=\frac s f
   \in\M(\E'\boxtimes\D_1^{\rev})\subseteq\M(\widehat{\D}).
\end{equation}
By~\eqref{eq:linkweights}, $|M|=\sqrt{|P_0|\,|P_1|}\,x^{\mathsf T}Wy$.
Combining~\eqref{eq:intert}--\eqref{eq:factorthree} now yields
\begin{equation}\label{eq:folded}
 \boxed{\displaystyle q(M)=\frac{(x^{\mathsf T}Wy)^2}{ef}
        =\rho(WW^{\mathsf T})\,\frac r e\,\frac s f.}
\end{equation}
It remains to combine the first two factors. Regard $H$ as a
functor of left $\mathcal T^{\rev}$-modules. The action on
$\mathcal U_0^{\rm op}$ is the restriction of the action of
$(\C_0\boxtimes\mathcal F^{\rev})^{\rev}$ on $\mathcal U^{\rm op}$
defined by the same duality rule as in~\eqref{eq:action-actions}.
The weights $x_u$ and their sums of squares are unchanged.
Consequently the ratio in~\eqref{eq:factortwo} is still $r/e$ for the
opposite module category. Lemma~\ref{lem:scale} now gives
\begin{equation}\label{eq:combined}
 \rho(WW^{\mathsf T})\,\frac r e
 \in \M\big((\C_0\boxtimes\mathcal F^{\rev})^{\rev}\big)
 \subseteq \M(\widehat{\C}).
\end{equation}
Together with~\eqref{eq:factorthree} this proves~\eqref{eq:productM}.
\end{proof}
\para{Why the mixed case arises}
Take a pointed category $\Vect_G$ of finite-dimensional $G$-graded
spaces with trivial associator and a second copy with reversed product.
The algebra of the subgroup $\{(g,g^{-1}):g\in G\}$ has dimension $|G|$
and intersects each individual factor in the unit. It is precisely
the last factor of~\eqref{eq:mor-product} that accounts for this
dimension. As a check on~\eqref{eq:folded}, for this algebra on the
left and the unit on the right, take its regular module. The two
components have weights one on $|G|$ simples, $e=|G|$, $f=1$, and
$W$ is a permutation matrix. The three factors are $1,1,|G|$.
For the regular bimodule with the diagonal algebra on both sides
they are instead $1,1,1$.
\subsection{An asymmetric bound}\label{sec:mor-strong}
One can replace the last factor in~\eqref{eq:productM} by a factor
from $\M(\D)$ at the cost of one additional factor from $\M(\widehat{\C})$.

\begin{corollary}\label{cor:mor-strong}
For all complex fusion categories $\C$ and $\D$ one has
\begin{equation}\label{eq:mor-strong}
 \M(\C\boxtimes\D)\subseteq \M(\widehat{\C})^2\,\M(\D),
\end{equation}
where the square denotes a product of two possibly different
elements. Consequently, if $\M(\widehat{\C})\subseteq\mathcal S$
and $\M(\D)\subseteq\mathcal S$, then $\M(\C\boxtimes\D)\subseteq\mathcal S$.
\end{corollary}
\begin{proof}
Keep the notation of Theorem~\ref{thm:mixed}. It suffices to refine
\eqref{eq:factorthree}. Fix $v\in\Irr(\mathcal V_0)$ and put
$J=[v,v]_{\mathcal T'}$. Its dimension is $efy_v^2/s$ by
\eqref{eq:modulemass}. Apply Proposition~\ref{prop:mor-product} to $J$
in $\E'\boxtimes(\mathcal F')^{\rev}$. As in the first base change
argument of Theorem~\ref{thm:mixed}, this gives an algebra inclusion
$P\boxtimes R^{\rev}\hookrightarrow J$ and a fusion subcategory
$\mathcal Z\subseteq\E'[P]$ with
\begin{equation}\label{eq:mor-fineJ}
          |J|=|P|\,|R|\,|\mathcal Z|.
\end{equation}
Here $P$ lies in $\E'$ and $R$ in $\mathcal F'$. Restricting the
canonical action of $J$ equips $v$ with commuting left $P$ and right
$R$ actions.
Consider the category $\mathcal L=\mathcal V_R$ of right $R$-modules
in $\mathcal V$. It is a semisimple indecomposable left
$\D_0$-module category by Morita transport of $(\D_1)_R$ along
$\mathcal V$. In detail, the inverse bimodule category
$\mathcal V'={}_{D_1}\D_{D_0}$ satisfies
$\operatorname{Fun}_{\D_1}(\mathcal V',\D_1)\simeq\mathcal V$
by composition in the linking category. Giving such a functor a
right $R$-action is equivalent to taking values in $(\D_1)_R$.
Thus $\mathcal L\simeq\operatorname{Fun}_{\D_1}(\mathcal V',(\D_1)_R)$
with its action by precomposition, and the assertion follows from
\cite[Thm.~7.12.16]{EGNO}.

Write $L:\mathcal V\to\mathcal L$ for the free module functor and
$U$ for the forgetful functor. Extend $y$ additively to all objects
of $\mathcal V$ and give a simple $w\in\mathcal L$ weight $d_w=y(Uw)$.
These are positive dimension weights for the $\D_0$-action. By
adjunction, $[Uw:a]=[La:w]$ for all simples $a,w$. Therefore
\begin{equation}\label{eq:mor-massV}
  \sum_w d_w^2=\sum_a y_a\sum_w[La:w]d_w
     =\sum_a y_a\,y(aR)=|R|\,|\D_0|.
\end{equation}
The chosen $v$ remains simple in $\mathcal L$ because its underlying
object was simple in $\mathcal V$. Its internal end in $\D_0$
has dimension $y_v^2/|R|$ by Lemma~\ref{lem:mass}. The left
$P$-action gives a unital algebra map from $P$ to this internal
end. The map is injective since its kernel is a right ideal of the
simple regular $P$-module. Hence
\begin{equation}\label{eq:mor-vfactor}
           \frac{y_v^2}{|P|\,|R|}\in\M(\D_0)=\M(\D).
\end{equation}

On the other hand $|\E'[P]|=e$ by Morita invariance of the category
dimension \cite[Cor.~7.16.7]{EGNO}. The inclusion $\mathcal Z\subseteq\E'[P]$ yields a unital
inclusion of the corresponding diagonal algebras by restricting
the internal end of the unit for left and right multiplication.
Applying Lemma~\ref{lem:action} to $A$ alone gives
$\E'\simeq\E^{\rev}$. Thus
\begin{equation}\label{eq:mor-zfactor}
 \frac{e}{|\mathcal Z|}
 \in\M\bigl(\widehat{\E'[P]}\bigr)
 =\M(\widehat{\E'})=\M(\widehat{\E})
 \subseteq \M(\widehat{\C}).
\end{equation}
By~\eqref{eq:mor-fineJ} we have
$s/f=(y_v^2/(|P|\,|R|))\,(e/|\mathcal Z|)$.
Substitute this into~\eqref{eq:folded} and apply
\eqref{eq:combined}, \eqref{eq:mor-vfactor} and~\eqref{eq:mor-zfactor}.
\end{proof}

\begin{corollary}\label{cor:smallproduct}
If $q\in\M(\C\boxtimes\D)$, $1<q<3+\sqrt5$ and $q\ne4$, then
\[
 q\in\big(\M(\widehat{\C})\cup\M(\D)\big)
 \cap\big(\M(\C)\cup\M(\widehat{\D})\big).
\]
Thus a value in this range absent from both original Morita classes
must occur in both doubled categories up to Morita equivalence.
\end{corollary}
\begin{proof}
The two smallest connected indices above one are $2$ and
$(3+\sqrt5)/2$. Hence $q$ cannot be a product of two connected
indices greater than one. Apply Corollary~\ref{cor:mor-strong}
in both orders.
\end{proof}

\section{Subfactor realizations and minimal counterexamples}\label{sec:closure}
We use the single condition
\begin{equation}\label{eq:condition}
        \M(\widehat{\C})\subseteq\mathcal S,\qquad
        \widehat{\C}=\C\boxtimes\C^{\rev}.
\end{equation}
By monotonicity it entails $\M(\C)\subseteq\mathcal S$.
It is equivalent to requiring $\M(\C^{\boxtimes a}\boxtimes
(\C^{\rev})^{\boxtimes b})\subseteq\mathcal S$ for all nonnegative
integers $a,b$. Indeed, apply Corollary~\ref{cor:mor-strong}
one factor at a time, starting with $\Vect$, and use
$\widehat{\C^{\rev}}\simeq\widehat{\C}$. The converse takes $a=b=1$.

\begin{theorem}\label{thm:closure}
Condition~\eqref{eq:condition} holds for weakly integral categories
and for categories Galois conjugate to unitary ones. It is preserved by
Deligne products, tensor reversal, fusion subcategories, categorical
Morita equivalence, dominant tensor images, extensions and
equivariantizations by finite groups, Drinfeld centers and transport
of scalars.
\end{theorem}
\begin{proof}
A category is integral when all simple dimensions are integers, and
weakly integral when its category dimension is an integer. In the
integral case~\eqref{eq:mor-M} is both rational and an algebraic
integer, hence a positive integer. In the weakly integral case the
grading of \cite[Prop.~3.5.7]{EGNO} has integral neutral component.
Apply Proposition~\ref{prop:mor-grading}. Both arguments work for
$\widehat{\C}$ since its dimension is $|\C|^2$. If an automorphism
makes $\C$ unitary, it also works for $\widehat{\C}$ and all its
Morita duals by \cite[Cor.~5.13]{CFHPS}. Apply \cite[\S6.2]{BP}.

Subcategories, reversal and Morita equivalence follow from the
corresponding facts for $\M$ and the external product of module
categories. Transport of scalars preserves the based rings and
all the algebra and bimodule relations. For the product of two
categories satisfying~\eqref{eq:condition}, form its product with its
reverse. Add the four factors successively using
Corollary~\ref{cor:mor-strong}.

Let $F:\C\to\D$ be a dominant tensor functor, so that each simple of
$\D$ is a summand of some $F(X)$. Then $\D$ is indecomposable under
the left $\C$-action via $F$, since the unit generates. Restricting
module endofunctors of $\D$ from $\D$ to $\C$ is fully faithful.
Indeed, a transformation is compatible with every $F(X)$, hence with
every direct summand by naturality of the two $\D$-module constraints.
With reverse composition the source is $\D$ and the target is Morita
equivalent to $\C$. Thus this case follows from the preceding two
operations.

For a faithful $G$-grading with neutral component $\D$, the category
$\widehat{\C}$ is graded by $G\times G^{\rm op}$ with neutral component
$\widehat{\D}$. Use Proposition~\ref{prop:mor-grading}. For a tensor
action of $G$ the equivariantization is Morita equivalent to the
crossed product, which is faithfully graded with the given neutral
component \cite[Def.~4.15.5 and Ex.~7.12.25]{EGNO}. Finally the
Drinfeld center is Morita equivalent to $\widehat{\C}$ by
\cite[Prop.~7.13.8]{EGNO}, using the braiding to identify the reversed
center. Both the product and Morita operations have already been proved.
\end{proof}
\subsection{A minimal counterexample}
\begin{proposition}\label{prop:minimal}
If $\mathcal I\ne\mathcal S$, choose a connected Frobenius algebra $A$
with $|A|\notin\mathcal S$ minimizing first $|\C|$, then $|A|$.
The following conditions hold.
\begin{enumerate}
\item $A$ has no proper nontrivial unital subalgebra admitting a Frobenius form, and
each nonunit simple constituent of $A$ generates $\C$.
\item No category Morita equivalent to $\C$ has a nontrivial faithful
finite group grading.
\item For every tensor functor $F:\C\to\D$ with $|\D|<|\C|$, the
multiplicity of $\one$ in $F(A)$ is at least two.
\item Either $\C$ is indecomposable as a Deligne product of nontrivial
categories, or $\C\simeq\E\boxtimes\E^{\rev}$ and $|A|=|\E|$ for a
fusion category $\E$ with no proper nontrivial fusion subcategory.
In the latter case every Morita partner $\mathcal L$ of $\E$ has
no proper nontrivial fusion subcategory and admits no tensor functor to
a fusion category of strictly smaller Frobenius--Perron dimension.
\end{enumerate}
\end{proposition}
\begin{proof}
Such a minimum exists. Below a fixed bound on $|\C|$ there are only
finitely many based rings, since the rank and all fusion multiplicities
are bounded by $|\C|$. The dimensions are determined by the ring.
Also $|A|\le|\C|$ by Lemma~\ref{lem:mass} for the regular right
$A$-module in $\C_A$. Hence there are only finitely many dimensions
of $A$ for each such ring.

Given $\one\subsetneq B\subsetneq A$ as in the first assertion,
both $|B|$ and $|A|/|B|$ are dimensions of connected Frobenius
algebras in categories of the same dimension as $\C$, by change
of base and \cite[Cor.~7.16.7]{EGNO}. Both are strictly smaller than
$|A|$, contradicting multiplicative closure of $\mathcal S$. For any
nonunit constituent restrict $A$ to the subcategory it generates.
The restriction inherits a Frobenius form, so it equals $A$.
Minimality now forces the subcategory to be $\C$.

A nontrivial faithful grading of any Morita partner would reduce
the index to a positive integer times an index in a Morita partner
of the strictly smaller neutral component by
Proposition~\ref{prop:mor-grading}. This also contradicts minimality.
For the third assertion $F(A)$ is Frobenius with the same
Frobenius--Perron dimension, so it cannot be connected.

Finally if $\C=\E\boxtimes\mathcal F$ with nontrivial factors, the
two pure parts of $A$ are trivial by the first assertion. In
Proposition~\ref{prop:mor-product} both changes of base are
therefore trivial. Both projections generate their whole factors,
so Lemma~\ref{lem:action} gives $\mathcal F\simeq\E^{\rev}$ and
$|A|=|\E|$. Any proper nontrivial fusion subcategory of $\E$ would
give a proper nontrivial restricted algebra, a contradiction.

Now let $\mathcal L$ be any Morita partner of $\E$. The diagonal algebra in
$\mathcal L\boxtimes\mathcal L^{\rev}$ has dimension $|\E|$ in an
ambient category of dimension $|\C|$. It is therefore another minimal
example. Restriction to a proper nontrivial fusion subcategory and its
reverse contradicts the first assertion. For any tensor functor $F$ on
$\mathcal L$, the image of the diagonal algebra under $F\boxtimes\id$
is connected, since the second tensor factor singles out the unit.
The third assertion gives the remaining claim.
\end{proof}

This reduction leaves two distinct problems. One is whether the global
Frobenius--Perron dimension of every fusion category belongs to
$\mathcal S$. The other already arises for an algebra $\one\oplus a$
with $a$ simple and self-dual. By Proposition~\ref{two}, this is the form of the internal end
for any putative counterexample of index in $(q_{14},5)$.

\section{Connected indices for a rank-six fusion ring}\label{sec:schop}

Schopieray's modular category $\C(\mathfrak{so}_5,3/2)_{\rm ad}$ has a
based ring $R$ that admits no pseudo-unitary categorification
\cite[Example~1 and Theorem~1]{Sch}. Thus a Galois conjugate of a unitary category cannot have ring $R$. Instead we determine all
indecomposable semisimple module categories directly from the ring.

\begin{theorem}\label{thm:schop}
Let $\C$ be a complex fusion category with based ring $R$.
Every indecomposable finite semisimple $\C$-module category is equivalent
to the regular one. The connected Frobenius--Perron indices in $\C$ are
exactly
\[
   1,\quad [3]_{18}^2,\quad [5]_{18}^2,\quad [7]_{18}^2,
   \qquad [j]_n=\frac{\sin(j\pi/n)}{\sin(\pi/n)}.
\]
All four occur for finite-depth irreducible subfactors.
\end{theorem}

\begin{proof}
Write $X_0=\one,X_1,\ldots,X_5$ in the order of
\cite[Example~1, (1)--(2)]{Sch}. All simples are self-dual, so
$N_{ijk}=[X_iX_j:X_k]$ is symmetric. For convenience, the nonzero
entries with positive indices, up to permutation, are
\[
\begin{array}{c|l}
 N_{ijk}&ijk\\ \hline
 1 &112,113,124,133,134,144,145,155,223,225,\\
   &233,234,244,245,333,334,335,345,355,445\\
 2 &344,444 .
\end{array}
\]
For later use, every $X_i$ with $i>0$ generates $\C$.
Indeed, $X_i^2$ contains $X_3$, and $X_3^2$ contains every simple.

We first establish sphericity and rule out one particular internal
endomorphism algebra. The character table will then force a simple
module object with trivial internal endomorphism algebra.

\para{Sphericity}
We give a direct argument for this ring (cf.~\cite[Theorem~1.1]{P6}).
In the sphericalization choose a lift of each $X_i$, taking the unit
over $X_0$. Both lifts of every simple are self-dual. Indeed,
duality preserves their spherical dimensions, while the two lifts
over the same simple have opposite nonzero dimensions. In the
Grothendieck ring impose the relation that the other lift of the unit
is $-1$, as in \cite[\S5.1]{O3}. The resulting structure constants
$c_{ijk}$ are symmetric and satisfy
\[
 c_{0ij}=\delta_{ij},\qquad |c_{ijk}|\le N_{ijk},\qquad
 c_{ijk}\equiv N_{ijk}\pmod 2.
\]
Changing a lift changes the sign once per occurrence of its index.
For $c_{ij}=(c_{ijk})_{k=0}^5$, associativity gives
\begin{equation}\label{eq:rankassoc}
  c_{ij}\cdot c_{kl}=c_{ik}\cdot c_{jl}=c_{il}\cdot c_{jk}.
\end{equation}

For distinct positive $i,j$ with $\{i,j\}\ne\{3,4\}$ the product
$X_iX_j$ is multiplicity free. Thus
$c_{ii}\cdot c_{jj}=\|c_{ij}\|^2=\sum_k N_{iik}N_{jjk}$.
Where both factors in the unsigned summand are nonzero, $c_{iik}$ and $c_{jjk}$
must therefore have full magnitude and the same sign. For $k=1,2,3,5$
the sets of indices $i$ with $N_{iik}>0$ are respectively
\[
  \{3,4,5\},\quad \{1,3,4\},\quad \{1,2,3,4,5\},\quad \{2,3,4\}.
\]
Each remains connected when the edge $\{3,4\}$ is removed from the
complete graph on it. We can therefore choose these four lifts so that
$c_{iik}=N_{iik}$ for all $i$ and $k\ne4$, and then choose lift $4$
so that $c_{124}=1$. The seven remaining coefficients follow in order down the left
column and then down the right column
from \eqref{eq:rankassoc}. Here $ij|kl$ denotes $c_{ij}\cdot c_{kl}$.
\[
\begin{array}{c|c|c@{\qquad}c|c|c}
\text{left}&\text{right}&\text{equation}&
\text{left}&\text{right}&\text{equation}\\ \hline
11|23 & 12|13 & 2=1+c_{134} &12|25 & 15|22 & c_{245}=1\\
11|24 & 12|14 & c_{234}=1   &11|45 & 14|15 & 1+c_{345}=2\\
11|25 & 12|15 & 1=c_{145}   &12|44 & 14|24 & 1+c_{444}=3\\
11|34 & 13|14 & 1+c_{334}=2 & & &
\end{array}
\]
Thus all $c_{ijk}=N_{ijk}$. Products of chosen lifts involve only
chosen lifts, so the forgetful functor restricts to an equivalence
from their fusion subcategory to $\C$. This gives a spherical structure.

\para{A forbidden internal endomorphism algebra}
Put $a=2\cos(\pi/9)$, so $a^3=3a+1$. The characters of $R$ form two
Galois orbits, represented by
\begin{equation}\label{eq:rankchars}
\begin{split}
 d_{\rm FP}&=(1,1+a,1+a,a^2+a-1,a^2+a,1+a),\\
 \chi&=(1,-a,a^2-2,1,-1,2+a-a^2).
\end{split}
\end{equation}
Indeed both rows respect multiplication and their six conjugates are
distinct. If the spherical dimension character were in the first orbit,
transport of scalars by a suitable automorphism of $\kk$ would give a
pseudo-unitary categorification, contradicting \cite[Theorem~1]{Sch}.
Consequently $d(X_4)=-1$.
Moreover, the spherical dimension and Frobenius--Perron dimension
of the category are respectively
\begin{equation}\label{eq:two-global}
 g=\dim(\C)=\chi\chi^{\mathsf T}=9,\qquad
 h=|\C|=d_{\rm FP}d_{\rm FP}^{\mathsf T}=9(1+a)^2=9[3]_{18}^2.
\end{equation}
Here we used $a^3=3a+1$ and the fact that $9$ is rational.
Let $M$ be a simple object in an indecomposable finite semisimple module
category $\Mod$. In the linking category $A_M=MM^*$ is connected
Frobenius. Multiplication contracts the middle pair $M^*M$ by evaluation
and comultiplication inserts it by the opposite coevaluation. Their
composite on $A_M$ is a nonzero scalar multiple of the identity since
the corresponding unit occurs once in $M^*M$. Thus $A_M$ is special.

We claim that $A_M\not\simeq\one\oplus V$ for $V=X_4$. Otherwise the
multiplication component $V^2\to V$ must be nonzero. Indeed, if it
vanished, associativity on $V^3$ would give
$f\otimes\id_V=\id_V\otimes f$ for the perfect product pairing
$f:V^2\to\one$. Prepending its copairing to $V^2$ and applying this
identity to the last three factors makes the identity of $V^2$ factor
through $\one$, contradicting $|V|>1$. Hence any algebra automorphism
restricts to a nonzero scalar $t$ on $V$ satisfying $t^2=t$. In particular
the Nakayama automorphism is trivial \cite[Proposition~18]{FS}.
This makes $A_M$ symmetric, contradicting Lemma~\ref{lem:sym} since
$d(A_M)=1+d(V)=0$.

\para{The module character}
Let $P_i$ be the action matrices of the $X_i$ on the simples of $\Mod$.
They are commuting symmetric matrices. The positive character occurs
once since $\sum_iP_i$ is strictly positive by indecomposability.
The traces are rational, so the multiplicities are constant on each
Galois orbit. Summing over the two orbits gives
\[
       (\Tr P_i)_i=(3,3,3,3,6,3)+k(3,0,0,3,-3,0)
\]
for an integer $0\le k\le2$, where the upper bound follows from
$\Tr P_4\ge0$. Set
\[
      B=I+P_4,\qquad E=(I+P_3-P_4)/3 .
\]
The character rows show that $B$ is positive semidefinite of rank
three and $E$ is the orthogonal projection onto $\ker B$. Moreover,
$B^2$ is strictly positive since $X_4^2$ contains every simple.
If $k=2$ then $B$ has diagonal entries one. The unit vectors in a
Gram realization of $B$ have nonnegative integral inner products, so
any two are equal or orthogonal. Positivity of $B^2$ forces them all
equal, contradicting the rank.

At each vertex $M$ put $m_i=(P_i)_{MM}=[A_M:X_i]$ and
$r=m_1+m_2+m_5$. Every character takes a nonnegative value on $A_M$.
Indeed, by rigidity its fusion matrix is the Gram matrix of the
multiplicity vectors of the $X_iM$. For every conjugate $b$ of $a$,
we therefore have
\begin{equation}\label{eq:rankpos}
              1+r(1+b)+m_3(b^2+b-1)+m_4(b^2+b)\ge0 .
\end{equation}
The smaller two roots of $t^3-3t-1$ lie in $(-1.54,-1.53)$ and
$(-0.35,-0.34)$.

If $k=0$ then $P_1=P_2=P_5=P$ and $P_4=I+P_3$. The three diagonal
entries of $P$ sum to three. If all were one then $\Tr P^2=9$
would force all three off-diagonal pairs to be ones, contradicting
$\rho(P)=1+a$. Hence some vertex has $r=0$. Substituting
$m_3=m_4-1$ and $-0.35<b<-0.34$ in \eqref{eq:rankpos} forces $m_4=1$.
This gives the forbidden algebra $\one\oplus X_4$.

\para{The six-vertex case}
It remains to treat $k=1$. There are $h\ge3$ vertices with $m_4=0$
since $\Tr P_4=3$. At each, $E_{MM}=(1+m_3)/3<1$ since $B_{MM}=1$.
Thus $m_3=0$ or $1$. Applying \eqref{eq:rankpos} at the two smaller
roots gives $r\le1$, with $r=1$ if $m_3=1$. If $m_3=0$ and $r=1$,
a conjugate of $\chi$ taking value $-a$ on the sole nontrivial
summand would be negative on $A_M$. Thus either $A_M=\one$ at some
vertex, as required, or $m_3=r=1$ at all $h$ vertices.

Suppose the latter holds. Realize $B$ as the Gram matrix of the
columns of $B^{1/2}$. The $h$ unit vectors in this realization are
identical. To see this, the orthogonal projection onto the Perron
line is
\[
 Q=\frac{\sum_i |X_i|P_i}{\sum_i |X_i|^2}
   =\frac{\sum_i |X_i|P_i}{9(1+a)^2}.
\]
Indeed multiplication by each $P_j$ scales the numerator by $|X_j|$.
At each of the $h$ vertices, $|A_M|=(1+a)^2$, so the squared length
of the projection of the corresponding unit vector is
\[
 (B^{1/2} Q B^{1/2})_{MM}=(1+a+a^2)Q_{MM}=(1+a+a^2)/9>1/2.
\]
No two such vectors are orthogonal. Their equality implies that
$\ker B$ contains the sum-zero subspace on these $h$ coordinates.
Comparing the diagonals of the orthogonal projections now gives
$2/3=E_{MM}\ge1-1/h$, whence $h=3$.

The other three Gram vectors have squared norm two by the trace of $B$.
The fusion rule for $X_4^2$ gives, at every vertex,
\[
             (B^2)_{MM}=2+r+2m_3+4m_4 .
\]
At a unit vector this is five. Its three inner products with the unit
vectors, including itself, are one. Thus exactly two of the longer
vectors have inner product one with it and the third, say $Z$, is
orthogonal to it. Each of the first two has inner product at most one
with $Z$, since an inner product of two would force equality with $Z$.
It follows that $(B^2)_{ZZ}\le 2^2+1+1=6$. The displayed identity
forces $m_3=r=0$ at $Z$, giving the forbidden algebra once more.

We conclude that some $A_M=\one$. The module functor $U\mapsto UM$
is fully faithful by internal adjunction and essentially surjective by
indecomposability. For a connected inclusion, extension of scalars
therefore identifies with right tensoring by a simple of $\C$, so the
index is the square of its Frobenius--Perron dimension. Conversely
the unit inclusions in $X_iX_i^*$ realize these squares. The first
character row gives the stated sine values, also realized in unitary
$\mathrm{SU}(2)_{16}$.
\end{proof}

\section{Braidings and indices in tensor powers}\label{sec:center}
Keep the ring $R$ and its labeling from Section~\ref{sec:schop}.
The two-sided regular module category brings the Drinfeld center into
the computation of indices in a product. We first determine the
braidings directly from the ring.

\begin{theorem}\label{thm:braid}
Every complex categorification $\C$ of $R$ admits exactly two
braidings. They are nondegenerate, reverse to one another, and
inequivalent under complex-linear tensor autoequivalences. Each
nonunit simple admits exactly two half-braidings. Every tensor
autoequivalence of $\C$ is monoidally isomorphic to the identity.
\end{theorem}

The main point is to find two distinct simple objects of the center
lying over a single $X_i$ with $i\in\{1,2,5\}$. We first determine
the columns of the forgetful matrix that meet the unit. We then use
a quadratic identity for the remaining columns to force a repeated
column of length one.

\subsection{The forgetful matrix and its Galois action}
Let $N_i$ denote multiplication by $X_i$ and $e_i$ the corresponding
basis column. Use the spherical structure of Theorem~\ref{thm:schop}
and the induced structure on $\Zc$. The center is modular by
\cite[Cor.~8.20.14]{EGNO}. Let $F:\Zc\to\C$ be the forgetful functor
and let $b_U$ be the column with entries $[F(U):X_i]$ for
$U\in\Irr(\Zc)$. The induction formula
\cite[Prop.~9.2.2]{EGNO}, adjunction, self-duality of the $X_i$ and
commutativity of $R$ give
\begin{equation}\label{eq:action-gram}
 \sum_U b_U b_U^{\rm t}=G=\sum_{i=0}^5N_i^2=
 \begin{pmatrix}
 6&3&3&6&3&3\\
 3&15&6&12&15&6\\
 3&6&15&12&15&6\\
 6&12&12&24&21&12\\
 3&15&15&21&33&15\\
 3&6&6&12&15&15
 \end{pmatrix}.
\end{equation}
In particular $G$ is positive definite, since $N_0=I$ and all $N_i$ are symmetric.
For a character row $\psi$ of $R$, put $f_\psi=\psi\psi^{\mathsf T}$.
Since $\psi N_i=\psi(X_i)\psi$, we have $\psi G\psi^{\mathsf T}=f_\psi^2$.
Applying this to the spherical character $\delta$ and using that
$F$ preserves spherical dimensions gives $\dim(\Zc)=g^2$.

\para{The normalized modular matrix}
Write $s_{UV}$ for the spherical trace of the double braiding on
$UV$ divided by $g$. Here $0$ denotes the central unit when used
as an index of $s$.
By \cite[Prop.~8.14.2, Cor.~8.14.5 and proof of Thm.~8.14.7]{EGNO},
the ratios $s_{VU}/s_{V0}$, as functions of $U$, give all distinct
characters of the center and $\sum_U s_{VU}s_{V,U^*}=1$.
Let $A_\psi$ correspond to $\psi F$. Since $b_{U^*}=b_U$,
\begin{equation}\label{norm}
 s_{A_\psi,U}=s_{A_\psi,0}\psi b_U,\qquad
 1=s_{A_\psi,0}^2 f_\psi^2,\qquad
 s_{A_\psi,0}=\epsilon_\psi/f_\psi,\quad\epsilon_\psi=\pm1 .
\end{equation}
All entries are algebraic since the character values are algebraic
and orthogonality determines the squares of the normalizing factors.
Let $\sigma(a)=a^2-a-2$, a generator of
$\operatorname{Gal}(\QQ(a)/\QQ)$.
Extend $\sigma$ to $\overline{\QQ}$. Applying it to the character
ratios permutes rows by some $\pi$. The orthogonality identity shows
that $s_{\pi U,0}^2=\sigma(s_{U0})^2$. By symmetry,
$s_{V,\pi U}=\eta_U\sigma(s_{VU})$ with a sign depending only on $U$.
Substitute $V=A_\psi$ and cancel the rational sign in \eqref{norm}.
Define the linear operator $P$ by its action on the six independent
rows, as in the second identity below.
\begin{equation}\label{signed}
 \frac{\psi}{f_\psi}b_{\pi U}=
 \eta_U\frac{\sigma\psi}{f_{\sigma\psi}}b_U,\qquad
 \frac{\psi}{f_\psi}P=\frac{\sigma\psi}{f_{\sigma\psi}} .
\end{equation}
Comparing coefficients of $1,a,a^2$ for the two rows
in~\eqref{eq:rankchars} gives
\begin{equation}\label{P}
 P=\begin{pmatrix}
 1&0&0&0&0&0\\1&0&1&-1&0&0\\1&0&0&-1&0&1\\
 1&1&1&-1&-1&1\\1&1&1&-2&0&1\\1&1&0&-1&0&0
 \end{pmatrix},\qquad P^3=I_6,\quad PGP^{\rm t}=G .
\end{equation}
\para{Multiplicity}
Equation \eqref{signed} gives $Pb_U=\eta_U b_{\pi U}$. Pass to
nonzero columns modulo a common sign, retaining the nonnegative
representative. The permutation of simple labels preserves counts
along each such orbit. The orbit has size one or three by \eqref{P}.
A fixed representative satisfies $Pb=b$, since $Pb=-b$ contradicts
$P^3=I_6$. There is no need to assume $\pi^3=1$ on simple labels.
For example, the orbit starting at $e_1$ is
\begin{equation}
 e_1,\qquad e_3+e_4+e_5,\qquad -(e_1+e_3+e_4+e_5).
\end{equation}
In particular, no translate of a forgetful column can have entries
of opposite signs.

\begin{lemma}\label{lem:overunit}
The columns meeting coordinate zero are precisely the six columns
$[X_j^2]$, each once. Here $[V]$ denotes the vector of multiplicities of $V$.
\end{lemma}
\begin{proof}
For an orbit $O$ let $G_O=\sum_{b\in O}bb^{\mathsf T}$.
The column $e_0$ of the central unit forces the orbit
\[
 O_0=\{e_0,\ \mathbf 1_6,\ \mathbf 1_6+e_3+e_4\},
 \qquad \mathbf 1_6=(1,1,1,1,1,1)^{\mathsf T}.
\]
Subtracting one copy of $G_{O_0}$ gives
\begin{equation}\label{res}
 R_0=G-G_{O_0}=\begin{pmatrix}
 3&1&1&3&0&1\\1&13&4&9&12&4\\1&4&13&9&12&4\\
 3&9&9&19&16&9\\0&12&12&16&28&12\\1&4&4&9&12&13
 \end{pmatrix}.
\end{equation}
Since $\sum b_0^2=3$ in the remainder there are three further columns
with $b_0=1$, and all three have $b_4=0$. Their images under $P$
are still in the remainder and have $b_0=1$, so their signs
are positive and $(Pb)_4=0$. Hence $2b_3=1+b_1+b_2+b_5$ for each. Thus $b_3\ge1$. The sum of
their $b_3$ entries is three, so each has $b_3=1$. The first row
now forces the columns $e_0+e_i+e_3$ once each for $i=1,2,5$.
Together with $O_0$ these are precisely $[X_j^2]$, $0\le j\le5$.
In particular $e_0$ occurs only once.
\end{proof}

\subsection{A repeated column of length one}
\begin{lemma}\label{lem:repeated}
For some $i\in\{1,2,5\}$ at least two distinct simple objects of
$\Zc$ have forgetful column $e_i$.
\end{lemma}
\begin{proof}
Subtract the six squares over the unit. Omit coordinate zero and use
the order $(1,2,5,3,4)$. A column is written $(x,u,v)$ with
$x=(b_1,b_2,b_5)$, $u=b_3$, $v=b_4$. Let $\rho(x_1,x_2,x_3)=(x_2,x_3,x_1)$
and $\vv=(1,1,1)$. The Gram matrix and action are
\begin{equation}\label{H}
 H=\begin{pmatrix}12&4&4&8&12\\4&12&4&8&12\\4&4&12&8&12\\
 8&8&8&16&16\\12&12&12&16&28\end{pmatrix},
 \quad
 P(x,u,v)=\left(\rho x-u\vv,\ \sum_i x_i-u-v,\ \sum_i x_i-2u\right).
\end{equation}
Use the signed representatives $c,Pc,P^2c$ on a length-three orbit,
each having only one sign. All quantities summed below are quadratic,
hence independent of the global sign of each representative.
Both $D=x\cdot x-x\cdot\rho x=\tfrac12\|x-\rho x\|^2$ and $k=v-u$
are invariant under $P$ on signed representatives. For each orbit $O$, summing once over its distinct columns $c=(x,u,v)$, put
\begin{equation}\label{LA}
 L=\tfrac12\sum_{c\in O} u^2,\qquad A=\sum_{c\in O} ux-L\vv,\qquad
 \Delta=\tfrac13\sum_{c\in O}(D-k^2).
\end{equation}
Summing over orbits with their multiplicities in \eqref{H} gives
\begin{equation}\label{tot}
 \sum L=8,\qquad \sum A=0,\qquad \sum\Delta=(24-12)/3=4 .
\end{equation}
If every $u$ on an orbit vanishes, then $v=\sum x_i$, so
$D\le k^2$ and $A=0$. This includes every fixed orbit, since $x=\rho x-u\vv$ forces $u=0$. If $D=0$,
then $\Delta\le0$ and again $A=0$. Indeed each $x$ is constant and
summing $\|\rho x-u\vv\|^2-\|x\|^2=-2u\sum_i x_i+3u^2$ proves the claim.
\para{Bounding the orbit contributions}
In all other cases, the three values of $u$ sum to zero by \eqref{H}.
Cyclic shift and a common sign put them in the order $(b,d,-b-d)$
with $b\ge0$, $d\ge1$. Here $d$ is an integer parameter.
Write $w$ for the middle $x$-vector. Then the three $x$-vectors are
\begin{equation}
 \rho^{-1}w+b\vv,\quad w,\quad \rho w-d\vv,\qquad 0\le w_i\le d .
\end{equation}
The inequalities follow from the signs in the last two columns. Thus
\begin{equation}\label{LA2}
 \begin{aligned}
 L&=b^2+bd+d^2,\quad k=b-d+\sum_iw_i,\quad\Delta=D(w)-k^2,\\
 A&=(b\rho^{-1}+dI-(b+d)\rho)w,\quad
 |A_i|\le d(b+d)\le L,\quad \|A\|^2=2LD(w).
 \end{aligned}
\end{equation}
For the last identity expand the square using
$w\cdot\rho w=w\cdot\rho^{-1}w$. All other orbits must cancel $A$,
so $\|A\|^2\le3(8-L)^2$. As $D(w)\ge1$, this excludes $L\ge7$.
The only remaining positive values of $b^2+bd+d^2$ are $1,3,4$.
\para{Positive contributions with $d=1$}
For $d=1$ the vector $w$ is binary and nonconstant, so $D(w)=1$.
Positive $\Delta$ forces $k=0$, hence $b=0$ and $\sum w_i=1$.
Up to cyclic permutation $w=(1,0,0)$ and
\begin{equation}\label{sing}
 L=1,\qquad \Delta=1,\qquad A=(1,0,-1).
\end{equation}
The first column has $u=v=0$, $x=\rho^{-1}w$ and is therefore a
singleton $e_i$, $i\in\{1,2,5\}$. Without repetition there are at
most three such orbits. Their three possible $A$-vectors sum to zero.
\para{Positive contributions with $d=2$}
Here $b=0$, $L=4$. Since the first $x$-vector is nonzero and
nonnegative, its last coordinate $v=k$ is nonnegative. The last
column has $u=-2$, so $k\le2$. Thus $2\le\sum w_i\le4$.
Using $0\le w_i\le2$, the possibilities with $\Delta>0$ are listed
below up to cyclic permutation. At sum four the patterns $(2,2,0)$
and $(2,1,1)$ have $D\le4=k^2$.
Let $N$ denote the norm from $\QQ(a)$ to $\QQ$. The middle column
in the original order is $z=(0,w_1,w_2,2,\sum_i w_i,w_3)^{\mathsf T}$.
Since $\delta$ is a conjugate of $\chi$, the two norms
$N(\delta z)$ and $N(\chi z)$ coincide. Cyclic changes of $w$ preserve
the norm, as is clear from~\eqref{eq:rankchars}.
\begin{center}
\begin{tabular}{cccrr}
\toprule
$w$&$k$&$\Delta$&$A$&$N(\chi z)$\\
\midrule
$(2,0,0)$&0&4&$(4,0,-4)$&$-8$\\
$(1,1,0)$&0&1&$(0,2,-2)$&$1$\\
$(2,1,0)$&1&2&$(2,2,-4)$&$17$\\
$(2,0,1)$&1&2&$(4,-2,-2)$&$-1$\\
\bottomrule
\end{tabular}
\end{center}
For instance, the first and third rows give $-2a$ and
$(a-3)(a+1)$, respectively. The norm follows by evaluating
$T^3-3T-1$ at the rational roots of these linear factors.
By \cite[Proposition~8.14.6]{EGNO} applied to the modular center,
$81/(\delta z)^2$ is an algebraic integer. Hence only $3$ may
divide $|N(\chi z)|$. The first and third rows are impossible.

\para{Conclusion}
Suppose none of $e_1,e_2,e_5$ repeats. If the last row occurs, it
contributes $A_i=4$ at some coordinate. The remaining orbits have
total $L=4$, so each must have $A_i=-L$. Neither surviving row
with $L=4$ has such an entry. At most one orbit of type~\eqref{sing}
has $A_i=-1$, so $\sum\Delta\le 2+1=3$.

If the last row is absent, two copies of the second row exhaust
$\sum L=8$ and give only $\sum\Delta=2$. A single copy requires
all three orbits of type~\eqref{sing} to reach four. Their $A$-vectors
sum to zero and the remaining $L\le1$ cannot cancel a coordinate of
magnitude two. With neither row we again have $\sum\Delta\le3$.
All cases contradict~\eqref{tot}.
\end{proof}
\subsection{The two braidings}
\begin{proof}[Proof of Theorem~\ref{thm:braid}]
By Lemma~\ref{lem:repeated} we can choose nonisomorphic simples
$p,q$ of $\Zc$ with $F(p)\simeq F(q)\simeq X_i$, $i\in\{1,2,5\}$.
Then $[F(pq^*)]=[\one+X_j+X_3]$, where $j$ follows $i$ in $(1,2,5)$.
The central unit is absent since $\Hom(q,p)=0$. Some simple summand
must account for the underlying unit. By Lemma~\ref{lem:overunit} any such nonunit
summand has underlying length at least three, already the full length.
Thus $pq^*$ is simple. This also covers the possibility $q\simeq p^*$.
In a braided category with braiding $c$, put $M_{X,Y}=c_{Y,X}c_{X,Y}$.
For a fusion subcategory $\E$ let $\E'$ consist of objects $Y$ with
$M_{X,Y}=\id$ for all $X\in\E$. The hexagons and duality make it a
fusion subcategory. Here all centralizers are taken inside $\Zc$.
\para{The scalar step}
Schur's lemma gives $M_{p,Y}=\lambda\id$ for $Y=q^*$ and
$\lambda\ne0$. Thus $pp^*$ centralizes $Y$ by
\cite[Def.~8.22.3 and Prop.~8.22.5, (iii)$\Rightarrow$(ii)]{EGNO}.
For completeness, expanding both hexagons gives
\begin{equation}
\begin{aligned}
 M_{pp^*,Y}&=(\id_p\otimes c_{Y,p^*})(M_{p,Y}\otimes\id_{p^*})
                 (\id_p\otimes c_{p^*,Y})\\
 &=\lambda(\id_p\otimes M_{p^*,Y}).
\end{aligned}
\end{equation}
Naturality at $\operatorname{coev}_p:\one\to pp^*$ says
$(\id_p\otimes(\lambda M_{p^*,Y}-\id))
(\operatorname{coev}_p\otimes\id_Y)=0$. The map
$T\mapsto(\id_p\otimes T)(\operatorname{coev}_p\otimes\id_Y)$
is injective by the triangle identity. This proves cancellation of
the scalar without assuming $\lambda=1$.

\para{Equivalences and distinctness}
Write $\mathcal B=\langle pp^*\rangle$ and $\D=\langle qq^*\rangle$ for
the fusion subcategories generated by these objects. Then
$\D\subseteq\mathcal B'$. Each restriction of $F$ is dominant, meaning that
every simple of $\C$ occurs in an image, since $X_i^2$ generates.
Put $h=\fp(\C)$ as in~\eqref{eq:two-global}.
By \cite[Prop.~6.3.4, Thms.~7.16.6 and~8.21.5]{EGNO},
\begin{equation}\label{chain}
 h^2\le\fp(\mathcal B)\fp(\D)\le\fp(\mathcal B)\fp(\mathcal B')=\fp(\Zc)=h^2 .
\end{equation}
Thus both restrictions are equivalences and $\D=\mathcal B'$. If $\mathcal B=\D$,
full faithfulness would give $pp^*\simeq qq^*$ and a three-dimensional
endomorphism space. But rigidity and the braiding give
\begin{equation}\label{hom}
 \dim_{\kk}\Hom(pp^*,qq^*)=\dim_{\kk}\End(pq^*)=1 .
\end{equation}
Indeed both dimensions count the unit in the same four factors up to
permutation. Hence $\mathcal B\ne\D$. Simplicity of the factors and equality
of dimensions force $\mathcal B\cap\mathcal B'=\Vect$. By \cite[Cor.~8.20.10]{EGNO}
the braiding of $\mathcal B$ is nondegenerate and transports to $\C$.
\para{Uniqueness}
Write $c$ for the resulting braiding on $\C$ and $\C^{\rm mir}$ for
the same tensor category with braiding $c^{\rm mir}_{X,Y}=c_{Y,X}^{-1}$.
By \cite[Proposition~8.20.12]{EGNO} we have
\[
 \C\boxtimes\C^{\rm mir}\simeq\Zc,\qquad
 F(X_i\boxtimes X_j)\simeq X_iX_j.
\]
In particular the full multiset of forgetful columns consists of the
$36$ products $[X_iX_j]$ with ordered indices. For $i,j>0$ the product
is reducible. Indeed, $\dim_{\kk}\End(X_iX_j)$ is the multiplicity
pairing of $X_i^2$ and $X_j^2$, both of which contain $\one$ and
$X_3$. Hence each nonunit simple has exactly two lifts, one from
each factor. An isomorphism between lifts on a fixed simple must be
scalar, so these are exactly two half-braidings as natural families.
The unit has just one lift, by Lemma~\ref{lem:overunit}.

Any braiding defines a tensor section of $F$. Its value at $X_1$
belongs to one of the factors. As $X_1$ generates, the whole section
lands in that factor. Full faithfulness of the restriction of $F$
then makes the identity of every underlying object an intertwiner
of the section and the canonical lift in that factor. This proves that the given braiding
is either $c$ or $c^{\rm mir}$.

\para{Inequivalence}
A tensor autoequivalence must preserve the
braiding or interchange it with its mirror. Its permutation of the
simples fixes $X_0,X_3,X_4$ by dimension and commutes with the
cycle $(1,2,5)$ by the square rules. Its cube therefore fixes all
simple classes. If it interchanged the braidings, so would its cube.
Identify the image of $X_1$ under the cube with $X_1$.
Complex linearity preserves the scalar on each simple summand of
$X_1^2$. Since this square is multiplicity free and its summands are
fixed, the tensor constraint cannot permute those scalars. The
braided functor identity would thus equate each eigenvalue of
$c_{X_1,X_1}$ to its inverse.
Thus $X_1$ would centralize itself, contradicting nondegeneracy since
it generates $\C$.

It follows that every tensor autoequivalence $F$ is braided.
Under the factorization $Z(\C)\simeq\C\boxtimes\C^{\rm mir}$,
the braided autoequivalence $\id\boxtimes F$ fixes the first factor
pointwise. By \cite[Theorem~4.3]{DN} its class belongs to the image
of the Picard group of $\C$. This group is trivial since the only
indecomposable module category is regular. Restriction to the second
factor gives $F\simeq\id$ as tensor functors.
\end{proof}

\subsection{Indices and module categories of Deligne powers}
\begin{corollary}\label{cor:rankpowers}
Let $\C$ be a complex categorification of $R$. For $n\ge1$, put
$\D_n=\C^{\boxtimes n}$, $h=|\C|$ and
$T=\{|X|^2:X\in\Irr(\C)\}$.
Every Morita dual of $\D_n$ is tensor equivalent to $\D_n$, and
\[
 \M(\D_n)=\mathsf A(\D_n)=T\,(T\cup\{h\})^{n-1}.
\]
There are exactly $n!$ equivalence classes of indecomposable finite
semisimple $\D_n$-module categories.
\end{corollary}
\begin{proof}
The assertion for $n=1$ follows from Theorem~\ref{thm:schop}.
Suppose it holds for $\D=\D_n$, and let $\mathcal W$ be an
indecomposable $\C\boxtimes\D$-module category. We describe first
its restriction to $\D$ and then all the ways of recovering the
$\C$-action.

\para{Restriction}
Choose a component of the restriction to $\C$. It is regular,
so we can choose a simple $m$ corresponding to its unit. Put
$A=[m,m]_{\C\boxtimes\D}$ and $P=[m,m]_{\D}$. The first
pure part of $A$ is the unit. In Proposition~\ref{prop:mor-product}
only the second change of base is needed. It gives an algebra $K$
with both pure parts trivial in $\C\boxtimes\D'$, where
$\D'=\D[P]\simeq\D$ by induction.

More explicitly, put $\mathcal L=\D_P$. Morita transport sends
$\mathcal W$ to $\mathcal W'=\operatorname{Fun}_{\D}(\mathcal L,\mathcal W)$,
retaining the commuting $\C$-action. This is the category of right
$K$-modules. Indeed, evaluation at $P$ identifies it with the category
of left $P$-objects in $\mathcal W$, hence with left $P$, right $A$
bimodules, exactly the right modules after change of base. Transport
preserves the dual tensor category and sends $\mathcal L$ to the
regular $\D'$-module by \cite[Theorem~7.12.16]{EGNO}.

Every fusion subcategory of $\D'$ is a product of coordinate
factors. If a simple has a nonunit entry in a given coordinate, its
square contains the simple with $X_3$ there and units elsewhere.
This generates that whole factor. Consequently, the matching for
$K$ is trivial or pairs $\C$ with precisely one coordinate of
$\D'$, by Lemma~\ref{lem:action} and simplicity of $\C$.

If the matching is trivial, $\mathcal W'$ is regular and
$\mathcal W\simeq\C\boxtimes\mathcal L$. Its dual is equivalent to
$\C\boxtimes\D$. Otherwise $\mathcal W'$ is the product of the
two-sided regular $\C$-module on the matched pair and the regular
module on the remaining factors, by the proof of Lemma~\ref{lem:action}.
Indeed, $K$ is supported on the matched pair, so passage to right
$K$-modules leaves the other factors regular. A tensor equivalence on the matched coordinate only relabels its
action. The dual on this pair is $\Zc$ up to tensor reversal
\cite[Proposition~7.13.8]{EGNO}, hence equivalent to $\C\boxtimes\C$
by Theorem~\ref{thm:braid}. Again the dual is equivalent to
$\C\boxtimes\D$. In this second case the restriction of $\mathcal W'$
to $\D'$ is regular, so $\mathcal W$ restricts to $\mathcal L$.
These two cases are distinguished by their restrictions to $\D$,
which have six components and one component, respectively.

\para{Extensions of the action}
For fixed $\mathcal L$, an extension to a $\C\boxtimes\D$-action
on $\mathcal L$ amounts to a tensor functor
$\C\to\End_{\D}(\mathcal L)$, with ordinary composition in the target.
By induction and tensor reversal the target is equivalent to $\D$.
The image of $X_1$ must be a simple supported on a single coordinate,
since $|X_1|$ is irrational and is the smallest dimension of a nonunit
simple in $\D$. Its image generates that factor. The functor to this
factor is an equivalence by equality of dimensions
\cite[Proposition~6.3.4]{EGNO}. Each coordinate gives exactly one
choice up to monoidal isomorphism, by Theorem~\ref{thm:braid}.
Two choices cannot be identified by a module autoequivalence of
$\mathcal L$, since the only invertible simple in its endofunctor
category is the unit. There are $n$ extensions and one external
product for each $\mathcal L$, giving $(n+1)n!$ classes.

\para{Indices}
In an external product, internal ends multiply. In an extension,
dimension weights for $\C\boxtimes\D$ are also weights for the
indecomposable $\D$-action. Formula~\eqref{eq:modulemass} gives
\[
 |[w,w]_{\C\boxtimes\D}|=h\,|[w,w]_{\D}|
\]
for each simple $w$. Every indecomposable $\D$-module admits both
constructions. Hence $\mathsf A(\D_{n+1})=(T\cup\{h\})\mathsf A(\D_n)$.
Since all Morita duals are equivalent to $\D_{n+1}$, this proves the
claim for both sets.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{intro:closure}]
Theorem~\ref{thm:schop} gives $T\subseteq\mathcal S$.
By~\eqref{eq:two-global}, $h=9[3]_{18}^2$ also belongs to $\mathcal S$.
Using the braiding to reverse the tensor product and taking $n=2$ in
Corollary~\ref{cor:rankpowers} gives
\[
 \M(\widehat{\C})=\mathsf A(\widehat{\C})=T^2\cup hT\subseteq\mathcal S.
\]
Theorem~\ref{thm:closure} now applies to all three families.
\end{proof}

\subsection{Two counts for Deligne powers}
We count equivalence classes of indecomposable finite semisimple
module categories over the fixed category $\D_n$, with its factors
labelled. The rank of such a module category is the number of
isomorphism classes of its simple objects.

\begin{proposition}\label{prop:ranks}
The possible ranks are $6^k$ for $1\le k\le n$. The number of
classes of rank $6^k$ is the unsigned Stirling number of the first
kind $c(n,k)$. For every such module category $\mathcal L$ of rank $6^k$,
\begin{equation}\label{eq:layer}
 \{\,|[m,m]_{\D_n}|:m\in\Irr(\mathcal L)\,\}=h^{n-k}T^k .
\end{equation}
\end{proposition}
\begin{proof}
For $n=1$ the only class is the regular module, of rank six, with
internal ends $mm^*$. In the induction of Corollary~\ref{cor:rankpowers}
each class at level $n$ gives one external product and $n$ extensions
of the action. The external product multiplies the rank by six,
whereas the extensions preserve it. Thus the numbers $a(n,k)$ of
classes satisfy
\[
 a(1,1)=1,\qquad a(n+1,k)=a(n,k-1)+n\,a(n,k),
\]
with zero entries outside $1\le k\le n$. Equivalently,
$\sum_k a(n,k)x^k=x(x+1)\cdots(x+n-1)$, so $a(n,k)=c(n,k)$.
The external product multiplies the set of dimensions by $T$, while
each extension multiplies it by $h$. This proves~\eqref{eq:layer}
by the same induction.
\end{proof}

\begin{proposition}\label{prop:count}
The sets in~\eqref{eq:layer} for different ranks are disjoint.
The number of distinct connected indices in $\D_n$ is
\begin{equation}\label{eq:count}
 \boxed{\#\M(\D_n)=\#\mathsf A(\D_n)=n+\frac{n(n+1)(n+2)}{2}.}
\end{equation}
\end{proposition}
\begin{proof}
By Corollary~\ref{cor:rankpowers} and Proposition~\ref{prop:ranks},
\begin{equation}\label{eq:union}
 \M(\D_n)=\mathsf A(\D_n)=\bigcup_{k=1}^n h^{n-k}T^k .
\end{equation}
Unit inclusions realize every value in $\mathsf A(\D_n)$, while
$\M(\D_n)$ contains every connected index. As in~\eqref{eq:rankchars},
put $a=2\cos(\pi/9)$, with minimal polynomial $z^3-3z-1$.
The three nonunit elements of $T$ are
\begin{equation}\label{eq:units}
 U=(1+a)^2,\qquad V=(a^2+a-1)^2,\qquad W=(a^2+a)^2.
\end{equation}
Since $a(a^2+a-1)=(1+a)^2$, we have $VW=U^3$.
Moreover $U,V>1$, whereas the embedding sending $a$ to the root in
$(-1,0)$ gives $0<U'<1<V'$. Thus $U,V$ are multiplicatively
independent. A nontrivial relation would have exponents of opposite
signs in the first embedding, which is impossible in the second.

Replacing $U^3$ by $VW$ shortens a product. Since $1\in T$, every
element of $T^k$ therefore has a representative $U^iV^jW^\ell$
with $i,j,\ell\ge0$, $i\le2$ and $i+j+\ell\le k$. It is unique
since the exponents $(i+3\ell,j-\ell)$ of $U,V$ recover $i$ modulo
three, then $\ell$ and $j$. Removing the triples with $i\ge3$ gives
\begin{equation}\label{eq:normal}
 \#T^k=\binom{k+3}{3}-\binom{k}{3}=1+\frac{3k(k+1)}2 .
\end{equation}
The norms of $a,1+a$ in $\QQ(a)$ are $1,-1$. Since $W=a^2U$ and
$V=U^3/W$, all three numbers in~\eqref{eq:units} have norm one.
As $h=9U$, each element of $h^{n-k}T^k$ has norm $9^{3(n-k)}$.
Thus the union~\eqref{eq:union} is disjoint. Summing~\eqref{eq:normal} over
$1\le k\le n$ proves~\eqref{eq:count}.
\end{proof}

In particular, the dimension of a connected Frobenius algebra in
$\D_n$ determines the rank of its category of right modules. For
$n=3$ the six module categories give $33$ distinct indices.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
Rank & Module classes & Dimensions in each class & Distinct values\\
\midrule
$6$   & $2$ & $h^2T$ & $4$\\
$36$  & $3$ & $hT^2$ & $10$\\
$216$ & $1$ & $T^3$ & $19$\\
\bottomrule
\end{tabular}
\end{center}

\begin{corollary}\label{cor:algcount}
Up to algebra isomorphism, forgetting the normalization of the
Frobenius form, there are $(n+5)!/5!$ connected Frobenius algebras
in $\D_n$.
\end{corollary}
\begin{proof}
Such algebras correspond to pairs $(\mathcal L,m)$ as in
Proposition~\ref{prop:ranks}, up to module equivalence carrying
the distinguished simple to the distinguished simple. Indeed an
algebra gives its category of right modules with the regular
module, and the inverse construction takes the internal end
\cite[Theorem~7.10.1]{EGNO}. Every module autoequivalence is
isomorphic to the identity, since the dual category is equivalent
to $\D_n$ and the unit is its only invertible simple. Thus the
number is $\sum_k c(n,k)6^k=6\cdot7\cdots(n+5)$.
\end{proof}

\section{Symmetric special Frobenius algebras}\label{sec:sym}
We now drop connectedness. Symmetry and specialness keep the
regular character proportional to the counit even when the regular
module is reducible.

\subsection{The pivotal theorem}
We use the convention on specialness of Section~\ref{sec:symmetry}. In particular the
special scalar $\beta_A$ is defined by $m_A\Delta_A=\beta_A\id_A$.

\begin{theorem}[Pivotal fusion categories]\label{thm:pivotal}
Let $i\colon Y\hookrightarrow X$ be a unital inclusion of symmetric special
Frobenius algebras in a pivotal fusion category with $\eps_Xi=\eps_Y$.
No connectedness is required. Then $q_d=d(X)/d(Y)=\beta_X/\beta_Y$ is a
totally positive cyclotomic integer, and for every right $Y$-module $M$,
\[
                     d(M\otimes_Y X)=q_d\,d(M).
\]
\end{theorem}
\begin{proof}
By \eqref{eq:reg}, $\chi_Xi=\beta_X\eps_Y=(\beta_X/\beta_Y)\chi_Y$.
Evaluation at the unit gives the quotient by Lemma~\ref{lem:sym}.
Proposition~\ref{prop:character} gives the induction identity, and
Lemma~\ref{lem:gram} gives total positivity and algebraic integrality. Cyclotomicity
follows from \cite[Corollary 8.53]{ENO} applied to $d$.
\end{proof}
In fact $\eps_Ym_Y=(\eps_Xm_X)(i\otimes i)$, so symmetry of $X$ implies
symmetry of $Y$ by naturality of pivotal rotation. Thus it suffices to
assume that both algebras are special, that $X$ is symmetric and that
the inclusion preserves counits. The last condition is automatic for a
Frobenius subalgebra.

\begin{corollary}[Pseudo-unitary fusion categories]\label{cor:pseudo}
In a pseudo-unitary fusion category with the canonical spherical structure,
under the hypotheses of Theorem~\ref{thm:pivotal}, the quotient $q_{\rm FP}=q_d$
is a totally positive algebraic integer, equals $\rho(FF^{\mathsf T})$ and
satisfies \eqref{eq:jones}.
\end{corollary}
\begin{proof}
By \cite[Proposition 8.23]{ENO}, $d=\fp$. Apply Theorem~\ref{thm:pivotal}
and Lemma~\ref{lem:gram}.
\end{proof}
With this pivot, Lemma~\ref{lem:sym} applies to every connected Frobenius
algebra. The extension is strict. For $n>1$ the matrix algebra
$M_n(\kk)$ with its usual trace is symmetric special, whereas
$\dim_{\kk}\Hom(\one,M_n(\kk))=n^2$.
Outside the pseudo-unitary setting, Example~\ref{ex:product} shows why
Theorem~\ref{thm:pivotal} concerns the categorical quotient.

\subsection{Unitary Frobenius algebras and subfactors}\label{sec:qsystem}
In a unitary tensor category use the canonical spherical structure, with
intrinsic dimension $d$. Following \cite[Definitions 2.15 and 4.25]{GP}
and \cite[Lemma 2.9 and Definition 2.10]{JP}, a \emph{unitary Frobenius
algebra} or \emph{Q-system} is a special Frobenius algebra with
$\Delta_A=m_A^\dagger$, $\eps_A=\eta_A^\dagger$ and
\begin{equation}\label{eq:std}
                  \eps_A m_A\Delta_A\eta_A=d(A)\id_{\one}.
\end{equation}
In the presence of the adjoint relations, \eqref{eq:std} says that
$R_A=\Delta_A\eta_A$ is a standard solution of the conjugate equations.
By \cite[Lemma 2.9, (2)--(3)]{JP}, the two maps $A\to A^*$ defining
symmetry then coincide. Example~\ref{ex:complex} below shows why the
scalar equation alone does not enforce symmetry.

\begin{corollary}[Unitary tensor categories]\label{cor:unitary}
Let $i\colon Y\hookrightarrow X$ be a unital inclusion of Q-systems with
$\eps_X i=\eps_Y$. Neither algebra need be connected. Then
\[
 d(M\otimes_Y X)=q\,d(M),\qquad q=\frac{d(X)}{d(Y)}
                    =\frac{\beta_X}{\beta_Y}
\]
for every right $Y$-module $M$, and $q$ satisfies \eqref{eq:jones}.
In a unitary fusion category $q=q_{\rm FP}$ is a totally positive cyclotomic
integer and every conjugate is at most $q$.
\end{corollary}
\begin{proof}
In finite rank apply Corollary~\ref{cor:pseudo}. In arbitrary rank one
can close the regular action with $R_A$ and $R_A^\dagger$ to obtain
\[
 \chi_A=R_A^\dagger(m_A\otimes\id_A)(\id_A\otimes R_A)
       =\eps_A m_A\Delta_A=\beta_A\eps_A .
\]
Apply Proposition~\ref{prop:character} and Lemma~\ref{lem:gram}. Both module
categories are semisimple since specialness makes each module a summand of a
free one, hence projective.
\end{proof}

\para{Normalization}
The argument uses $\eps_Xi=\eps_Y$ and does not require that the Frobenius
transpose $i^*$ coincide with $i^\dagger$. Counitality gives
$\eps_X\eta_X=\eps_Y\eta_Y$. With the common normalization $\eps_A\eta_A=1$ one has
$\beta_A=d(A)$. Imposing $m_A m_A^\dagger=\id_A$ on both algebras while
preserving counits would force $q=1$ and hence an isomorphism.

\para{Finite-depth subfactors}
For a finite-index, finite-depth inclusion $N\subseteq M$ of $\mathrm{II}_1$
factors, the Jones index is the square of the norm of its finite principal graph
\cite[\S1.3.6, pp.~182--183]{Popa}. It is the Perron eigenvalue of the integral
Gram matrix of the principal graph's biadjacency matrix. This proves total
positivity and algebraic integrality without irreducibility. For an intermediate
\emph{factor} $P$, both smaller inclusions have finite depth by
\cite[Theorem 2.6]{Bisch}. Consequently $[M:N]/[P:N]=[M:P]$ has the same
properties. This is the dimension quotient for $ {}_NL^2(P)_N\subseteq{}_NL^2(M)_N$.
Indeed, on the finite even category generated by $ {}_NL^2(M)_N$
the right von Neumann dimension is additive, multiplicative and
positive on nonzero objects. It therefore agrees with the intrinsic
dimension, in particular on both canonical algebras.

\para{An intermediate algebra with center}
For a $\mathrm{II}_1$ factor $R$, tensor the inclusion
$\kk\subset\kk^2\subset M_3(\kk)$, given by $(a,b)\mapsto\operatorname{diag}(a,b,b)$,
with $R$, using the normalized matrix trace.
The outer inclusion $R\subset R\overline\otimes M_3$ has finite depth. The
intermediate algebra is $R\oplus R$, with trace weights $(1/3,2/3)$. As
$R$--$R$ bimodules the two upper algebras are nine and two copies of the unit.
Their dimension quotient is $9/2$. The intermediate algebra has
nontrivial center, and its Frobenius structure for the restricted
trace fails specialness.

\subsection{Separating the two dimensions}\label{sec:two}
The next two examples start with the unit inclusion
$\one\hookrightarrow X$ of a connected algebra. We normalize the Frobenius form by
$\eps_X\eta_X=1$, so the unit inclusion is a Frobenius subalgebra.

\begin{example}[Vanishing dimension]\label{ex:sign}
Equip $\mathrm{Vec}_{C_2}$ with the pivotal structure given by the sign
character. For the nontrivial simple object $g$ one has $d(g)=-1$.
For the graded group algebra $A=\one\oplus g$, the counit
extracts the coefficient of the identity and
\[
       \Delta(h)=\sum_{k\in C_2}k\otimes k^{-1}h,\qquad h\in C_2 .
\]
Here $m\Delta=2\id_A$ and $\eps\eta=1$, whereas $d(A)=0$.
Thus $A$ is special and fails symmetry for this pivot by \eqref{eq:reg}.
It is symmetric for the positive pivot.

For $\one\hookrightarrow A$ the two quotients are $q_{\rm FP}=2$ and $q_d=0$. Both simple
graded objects induce the regular module, the unique simple right $A$-module.
We obtain
\[
        FF^{\mathsf T}=\begin{pmatrix}1&1\\1&1\end{pmatrix},
        \qquad u_{\rm FP}=\binom{1}{1},\qquad u_d=\binom{1}{-1}.
\]
To see vanishing in the denominator for a proper connected inclusion,
work in $\mathrm{Vec}_{C_2}\boxtimes\mathrm{Vec}_{C_2}$ with the sign pivot
in each factor. Put $Y=A\boxtimes\one$ and $X=A\boxtimes A$.
The inclusion $\id_A\boxtimes\eta_A$ has transpose
$\id_A\boxtimes\eps_A$ in either direction. Both algebras are connected,
and $d(Y)=d(X)=0$, as predicted by \eqref{eq:norm}. The categorical
quotient is undefined.
\end{example}

\begin{example}[A positive quotient below one]\label{ex:yl}
Let $V$ be the nontrivial simple object of the Yang--Lee category, so
$V^*\cong V$ and $V\otimes V\cong\one\oplus V$. Take $X=V\otimes V^*$
with matrix multiplication and the pivotal trace divided by $d(V)$ as
counit. This is a connected Frobenius algebra. As in \cite[\S2]{Robin},
\[
  d(V)=\frac{1-\sqrt5}{2},\qquad
  q_d=d(X)=\frac{3-\sqrt5}{2},\qquad q_{\rm FP}=|X|=\frac{3+\sqrt5}{2}.
\]
The induction matrix makes the two conjugates visible. The regular
$X$-module is simple by Corollary~\ref{cor:fusion}. The free module on $V$
contains the regular module once by adjunction. Its endomorphism space has
dimension $\dim_{\kk}\Hom_{\C}(V,V\otimes X)=[V\otimes X:V]=2$. Hence the second summand
is simple and distinct
from the regular module. All simples occur in free modules, so
\[
       F=\begin{pmatrix}1&0\\1&1\end{pmatrix},\qquad
       FF^{\mathsf T}=\begin{pmatrix}1&1\\1&2\end{pmatrix}.
\]
The eigenvalues solve $t^2-3t+1=0$. Here $q_d=4\cos^2(2\pi/5)<1$ and
$q_{\rm FP}=4\cos^2(\pi/5)$. Only the latter satisfies \eqref{eq:jones}.
\end{example}

\begin{corollary}\label{dense}
Even for connected Frobenius algebras, the positive categorical quotients
are dense in the positive real axis.
\end{corollary}
\begin{proof}
Take the external product of $k$ copies of the preceding $X$ and the
function algebra of the cyclic group of order $l$ in its representation
category, with the translation action and averaging functional.
It is connected, and the unit inclusion gives $q_d=l\tau^k$ and
$q=l\tau^{-k}$ for $\tau=(3-\sqrt5)/2$. The mesh $\tau^k$ tends to zero.
For example $11\tau=4.20162\ldots$ has a larger conjugate and so cannot
be a finite-depth subfactor index.
\end{proof}

\begin{example}[A symmetric special inclusion with nonintegral FP quotient]\label{ex:product}
Let $U$ be the nontrivial simple of the Fibonacci category and $V$ as above.
In the Deligne product of the two categories, put $W=U\boxtimes V$ and
$\varphi=(1+\sqrt5)/2$. Then $d(W)=-1$ and $|W|=\varphi^2$,
as in \cite[Exercise 9.4.6]{EGNO}. The connected matrix algebra $B=W\otimes W^*$
with normalized pivotal trace is symmetric special by Lemma~\ref{lem:sym}.
Since $d(B)=1$, equation \eqref{eq:reg} gives $\beta_B=1$.

Use componentwise Frobenius structures for the inclusion
\[
  Y=\one\oplus\one\ \xrightarrow{\ \id_{\one}\oplus\eta_B\ }\ X=\one\oplus B .
\]
Both algebras are symmetric special with scalar one. The transpose is
$\id_{\one}\oplus\eps_B$ in either direction. Yet
\[
             q_d=1,\qquad q_{\rm FP}=\frac{1+\varphi^4}{2}
                 =\frac{9+3\sqrt5}{4}.
\]
The latter has norm $9/4$ over $\mathbb Q$ and is not an algebraic integer.
\end{example}

\section{The index set without connectedness}\label{graphs}
Let $\mathcal J$ be the set of quotients $q$ in Corollary~\ref{cor:pseudo}
as the pseudo-unitary category and the inclusion vary. In particular the
inclusion preserves the Frobenius counits. We now determine $\mathcal J$.

\begin{theorem}\label{realization}
The set $\mathcal J$ consists exactly of the cyclotomic numbers
$\rho(FF^{\mathsf T})$ for nonzero finite rectangular matrices $F$ over
$\mathbb Z_{\ge0}$. Equivalently, these are the cyclotomic squared norms
of finite bipartite multigraphs with at least one edge. Every value is
realized by a Frobenius subalgebra of standard Q-systems in a unitary
fusion category.
\end{theorem}
\begin{proof}
Corollary~\ref{cor:pseudo} gives $q=\rho(FF^{\mathsf T})$ for the induction
matrix. The dimensions in the quotient belong to cyclotomic fields by
\cite[Corollary 8.53]{ENO}. For the converse we first show how to realize
the Perron vector, then how to realize its eigenvalue by an inclusion.

\smallskip\noindent
\textit{Simultaneous realization of dimensions.}
Given finitely many positive real elements $a_i$ of one cyclotomic
field, choose a multiple $N\ge3$ of its conductor. Then all $a_i$
belong to $\mathbb Q(2\cos(\pi/N))$. In the unitary category
$\mathrm{SU}(2)_{N-2}$ the fundamental simple has this dimension
\cite[\S6.1]{BP}. Express the $a_i$ as rational polynomials in that
dimension and clear a common denominator. This gives virtual objects
of dimensions proportional to $a_i$. Let $T$ be the sum of all simples.
For any two simples $U,V$, a simple summand $S$ of $V\otimes U^*$
satisfies $[S\otimes U:V]>0$ by rigidity. Thus the fusion matrix of
$T$ is strictly positive. Its left Perron vector is the dimension
functional, which takes a positive value on each of the virtual objects.
By the Perron--Frobenius theorem multiplication by a sufficiently large
common power of $T$ therefore makes all their coefficients positive. We obtain objects
$V_i$ with $|V_i|=s a_i$ for a common $s>0$. Each $V_i$ contains every simple.

\noindent\textit{Matrix algebras.}
Given $F$, restrict its graph to a component attaining the norm
and keep the notation $F$ for the resulting matrix. Every vertex has
a neighbor. The Perron eigenvalue $q=\rho(FF^{\mathsf T})$ is simple since $FF^{\mathsf T}$
is irreducible. A positive eigenvector belongs to $\mathbb Q(q)$ after
one coordinate has been normalized to one, by solving the linear
equations over that field. Apply the preceding
construction and rescale the vector to $a_i=|V_i|$. Put
\[
  W_j=\bigoplus_i V_i^{\oplus F_{ij}},\qquad b=F^{\mathsf T}a,\qquad
  D_Y=\sum_i a_i^2,\qquad D_X=\sum_j b_j^2=qD_Y .
\]
Then $b_j=|W_j|$. Write $\underline{\End}(V)=VV^*$.
Use the block diagonal inclusion, repeating each action on its copies,
\[
  Y=\bigoplus_i\underline{\End}(V_i)
       \ \lhook\joinrel\longrightarrow\
  X=\bigoplus_j\underline{\End}(W_j).
\]
On a block $\underline{\End}(V)$ of dimension $t^2$, use the counit
$(t/D)\tr_V$ with $D$ the sum of the squared dimensions on that side.
Here $\tr_V:VV^*\to\one$ denotes the pivotal evaluation. The usual
matrix copairing is rescaled by $D/t$, so the special scalar is $D$ on
each block. The value of the counit on the unit of the direct sum is
$\sum t^2/D=1$, summed over its blocks. The restriction of the upper
form has coefficients
\[
                  \frac{(Fb)_i}{D_X}=\frac{q a_i}{D_X}
                                    =\frac{a_i}{D_Y}.
\]
The pairings are symmetric and restrict nondegenerately. Thus the
Frobenius transpose retracts the inclusion, and transposing twice
recovers it. To put these structures in dagger form, transport each
block by $\sqrt{t/D}\,\id$. Multiplication is then multiplied by
$\sqrt{D/t}$ and the unit by $\sqrt{t/D}$, making the coproduct and
counit their adjoints. The transported inclusion is isometric. Its
$F_{ij}$ corner maps have orthogonal images and each is an isometry
scaled by $\sqrt{b_jD_Y/(a_iD_X)}$. Thus the composite with its
adjoint on the source block $i$ is multiplication by
$D_Y(Fb)_i/(a_iD_X)=1$. The norm squared of
$\Delta\eta$ is $\eps m\Delta\eta=D$ on each side, exactly the
dimension of the corresponding algebra. Thus the two Q-systems are standard.
\end{proof}

\begin{example}[The first index above four in $\mathcal J$]\label{seven}
In $\mathrm{SU}(2)_5$ use $V_1=U_0$, $V_2=U_2$, $V_3=U_4$, where $U_j$
has dimension $\sin((j+1)\pi/7)/\sin(\pi/7)$. Take
\[
 F=\begin{pmatrix}
 1&1&0&0&0&0\\0&1&1&1&0&0\\0&0&0&1&1&1
 \end{pmatrix},\qquad
 FF^{\mathsf T}=\begin{pmatrix}2&1&0\\1&3&1\\0&1&3\end{pmatrix}.
\]
The dimension vector is a Perron vector, giving index
$q_7=3+2\cos(2\pi/7)=4.2469796\ldots$.
This is the least element of $\mathcal J$ above four by
Proposition~\ref{prop:list}. Theorem~\ref{main} excludes it from
$\mathcal I$.
\end{example}

Here $F$ records the multiplicities in the block inclusion. It need
not be the entire induction matrix of the two module categories.
Both algebras in the example have several matrix blocks, a feature
that is unavailable for an intermediate factor.

\begin{proposition}\label{accpoints}
Every $q_n=3+2\cos(2\pi/n)$, $n\ge7$, occurs in $\mathcal J$.
Among these numbers only $q_{12}=3+\sqrt3$ is the index of a
finite-depth irreducible subfactor.
The accumulation points of $\mathcal J\cap(4,6]$ are precisely
$5$, $3+2\sqrt2$ and $6$.
\end{proposition}
\begin{proof}
For $n=2l+1$ use the tridiagonal $l$-by-$l$ matrix with diagonal
$(2,3,\ldots,3)$ and both adjacent diagonals equal to one. Factor it
as $FF^{\mathsf T}$ by taking the columns $e_i+e_{i+1}$ for $1\le i<l$,
one column $e_i$ for each $i$ and one extra $e_l$. A positive
eigenvector at $q_n$ has components
\[
                a_i=\frac{\sin((2i-1)\pi/n)}{\sin(\pi/n)}
                    =|U_{2i-2}|\quad\text{in }\mathrm{SU}(2)_{n-2}.
\]
This is the sine addition formula with boundary values $a_0=-a_1$
and $a_{l+1}=0$. For $n=2(l+1)$ take the same tridiagonal matrix
with all diagonal entries three, adding one more column $e_1$.
The eigenvector now has components $\sin(i\pi/(l+1))$.
Apply Theorem~\ref{realization}.

By \cite[Theorem 4.1 and the table in \S1]{JMS}, the finite-depth
irreducible subfactor indices in $(4,5)$ are
\[
 \frac{5+\sqrt{13}}2,\quad \eta,\quad
 \frac{5+\sqrt{17}}2,\quad 3+\sqrt3,\quad \frac{5+\sqrt{21}}2.
\]
Every conjugate of $q_n$ is strictly greater than one, since it has
the form $3+2\cos(2\pi a/n)$ with $\gcd(a,n)=1$ and $n\ge7$.
Each of the three numbers $(5+\sqrt{m})/2$ on the list has a
conjugate below one. So does $\eta$, since its irreducible cubic
$T^3-8T^2+17T-5$ changes sign between zero and one. This leaves
$3+\sqrt3=q_{12}$, and the sequence $q_n$ is strictly increasing.

The sequence $q_n$ increases to five.
Since $\mathcal J\subseteq\mathcal P$, Theorem~\ref{house} leaves
only $3+2\sqrt2$ and $6$ as other possible limits.
To obtain $3+2\sqrt2$, take the complete rooted binary
tree of height $s$ with adjacency matrix $T_s$. We have
$3I+T_s=FF^{\mathsf T}$ by using one column $e_v+e_w$ per edge and
$3-\deg v$ columns $e_v$ at each vertex. On vectors constant at
each level, using normalized level indicators, $T_s$ is the path
matrix on $s+1$ vertices with edge weights $\sqrt2$. The positive
eigenvector in this subspace gives
\[
       \rho(3I+T_s)=3+2\sqrt2\cos\left(\frac{\pi}{s+2}\right).
\]
These cyclotomic numbers belong to $\mathcal J$ by
Theorem~\ref{realization} and increase to $3+2\sqrt2$. Finally use
$4I+T$ for the path on $s$ vertices, with the analogous edge and
single-vertex columns. Its Perron root $4+2\cos(\pi/(s+1))$ tends to six.
\end{proof}

\begin{corollary}\label{cor:Jinterval}
We have $\mathcal S\subseteq\mathcal I\subsetneq\mathcal J\subseteq\mathcal P$ and
\[
 \mathcal J\cap(4,q_{14}]=\mathcal P\cap(4,q_{14}]
 =\bigl(\mathcal I\cap(4,q_{14}]\bigr)
   \cup\{\alpha,q_7,q_8,q_9,q_{10},q_{11},q_{13},q_{14}\}.
\]
\end{corollary}
\begin{proof}
The first inclusion comes from the canonical algebras of finite-depth
irreducible subfactors. The Gram matrix of a connected inclusion and
Theorem~\ref{realization} give $\mathcal I\subseteq\mathcal J$.
A cyclotomic squared graph norm belongs to $\mathcal P$, so
Proposition~\ref{prop:list} gives the upper bound on the intersection.
Theorem~\ref{main} supplies the five subfactor indices, and
Proposition~\ref{accpoints} supplies the $q_n$. For $\alpha$ take
the tree with one vertex of degree four and arms of lengths
$1,1,2,3$. Writing $T$ for its squared norm, the equation at the
central vertex gives
\[
 T=2+\frac T{T-1}+\frac{T-1}{T-2}.
\]
The tree properly contains the four-leaf star, so $T>4$.
Clearing denominators gives $F(T)=0$, hence $T=\alpha$.
Now apply Theorem~\ref{realization}. Theorem~\ref{main} gives
strictness of the inclusion $\mathcal I\subsetneq\mathcal J$.
\end{proof}

\section{Exact algebras with several components}\label{sec:block}
\subsection{Componentwise induction}
Return to a finite tensor category without a pivotal structure.
For exact $Y$, indecomposability of $\C_Y$ suffices for \eqref{eq:eg}.
For instance, in $\mathrm{Vec}_\kk$ the algebra $M_n(\kk)$ has one
simple right module although
$\dim_{\kk}\Hom(\one,M_n(\kk))=n^2$. We now treat the general exact case.

By \cite[Proposition 7.6.7]{EGNO} an exact module category decomposes into
indecomposable exact module categories. Write
\[
       \C_Y=\bigoplus_{i=1}^s\Mod_i,\qquad
       Y=\bigoplus_i Y_i,\qquad e_i\colon\one\longrightarrow Y_i
\]
for the decomposition of the regular right module and the components of its unit.
Each $Y_i$ is a right ideal. Multiplication on $Y_i\otimes Y_j$ has image in $Y_i$
and is a right module map from an object of $\Mod_j$, so it vanishes for $i\ne j$.
Thus $Y=\prod_iY_i$ as algebras, with central orthogonal units $e_i$. Every
component occurs since every module is a quotient of a free one. The right
modules supported on $Y_i$ are precisely $\Mod_i$.

For a nonzero $Y$-bimodule $Z$, let $Z_{ij}=e_iZe_j$ denote the image of the
commuting left and right idempotents. Set
\[
 b_i=|Y_i|,\qquad B_{ij}=\frac{|Z_{ij}|}{b_i},\qquad
 r_i=\sum_j B_{ij}=\frac{|e_iZ|}{b_i},\qquad T_Z=-\otimes_Y Z .
\]
Let $L_Z$ be the matrix of $T_Z$ on the Grothendieck group of $\C_Y$ in the
basis of simple objects, with columns indexed by inputs.

\begin{theorem}\label{thm:block}
For exact $Y$ the functor $T_Z$ is exact. For $M\in\Mod_i$ one has
\begin{equation}\label{eq:cost}
  |(M\otimes_Y Z)e_j|=B_{ij}|M|,\qquad |M\otimes_Y Z|=r_i|M|.
\end{equation}
All eigenvalues of $B$ are algebraic integers and $\rho(B)=\rho(L_Z)$. If the $r_i$
are equal, then their common value is $|Z|/|Y|=\rho(L_Z)$.
\end{theorem}
\begin{proof}
Every additive module functor out of an exact module category is exact
\cite[Proposition 7.6.9]{EGNO}. On $\Mod_i$, the function
$M\mapsto |(T_Z M)e_j|$ is therefore additive and transforms under $V\otimes-$
by the scalar $|V|$. Adding $|M|$ gives a strictly positive dimension function, so
uniqueness up to scale \cite[\S2.6]{EG} shows that the original
function is a multiple of $|M|$, possibly zero. Evaluation at
$Y_i$ gives \eqref{eq:cost}.

Let $D$ have rows $M\mapsto|Me_i|$. The rows have disjoint nonempty supports.
Equation \eqref{eq:cost} gives $D L_Z=B^{\mathsf T}D$. Thus $B^{\mathsf T}$ acts on a
quotient of the space on which the integral matrix $L_Z$ acts. A nonnegative
Perron eigenvector of $L_Z$ has nonzero image under $D$, proving equality of
the spectral radii. For constant row sums $r$, one has $\rho(B)=r$ and
$|Z|=\sum_i b_i r_i=r|Y|$.
\end{proof}

\begin{remark}
The numbers $r_i$ are the dimension ratios on the individual components
of $\C_Y$. The global quotient is their weighted mean,
\[
           \frac{|Z|}{|Y|}=\sum_i\frac{b_i}{|Y|}\,r_i .
\]
Even for a diagonal matrix $B$ with integral entries, this mean can fail to be
an algebraic integer. Example~\ref{ex:vec} gives the smallest such case for
a proper inclusion of products of copies of $\kk$.
\end{remark}

\subsection{A criterion for Frobenius inclusions}\label{sec:variance}
Write $q=|X|/|Y|$. The object $X\otimes_Y X$ detects whether the dimension
ratios agree on all components.

\begin{theorem}\label{thm:variance}
Suppose $Y\subseteq X$ is a Frobenius subalgebra in a finite tensor category
and $Y$ is exact. Use Theorem~\ref{thm:block} with $Z=X$, and set $w_i=b_i/|Y|$.
Then
\begin{equation}\label{eq:var}
 q=\sum_i w_i r_i\le\rho(L_X),\qquad
 \frac{|X\otimes_Y X|}{|Y|}-q^2=\sum_i w_i(r_i-q)^2 .
\end{equation}
The following conditions are equivalent.
\begin{enumerate}\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\item The quotients $|e_i X|/|Y_i|$ are independent of $i$.
\item $|Y|\,|X\otimes_Y X|=|X|^2$.
\item $q=\rho(L_X)$.
\end{enumerate}
Whenever they hold, $q$ is an algebraic integer in $\mathbb Q(|X|)$.
\end{theorem}
\begin{proof}
The Frobenius form pairs $X_{ij}$ perfectly with $X_{ji}$. To see this,
write $\iota$ for the inclusion and put $E=\iota^*$. The two transpose
identities give, in multiplication notation,
\[
 \eps_X(\iota(y)x)=\eps_Y(yE(x)),\qquad
 \eps_X(x\iota(y))=\eps_Y(E(x)y).
\]
These express equalities of morphisms on $Y\otimes X$ and $X\otimes Y$.
For $y=e_i$, centrality in $Y$ makes the two expressions equal. Thus the outer
idempotent can be moved across the pairing. Orthogonality of the inner
idempotents and then of the outer ones kills all pairings except the stated
ones. Nondegeneracy gives $|X_{ij}|=|X_{ji}|$.

It follows that $b_i B_{ij}=b_j B_{ji}$. In the inner product with weights $w_i$,
$B$ is self-adjoint and $q$ is its Rayleigh quotient at the constant vector.
Hence $q\le\rho(B)=\rho(L_X)$, with equality exactly when $B\mathbf1=q\mathbf1$.
By \eqref{eq:cost} and the same symmetry,
\[
 |X\otimes_Y X|=\sum_i |Xe_i|r_i=\sum_i b_i r_i^2 .
\]
This proves \eqref{eq:var} and the equivalences. Integrality follows from
Theorem~\ref{thm:block}. The field assertion holds for every inclusion
by Section~\ref{sec:exact}.
\end{proof}

\begin{remark}
Equality in the spectral bound of \eqref{eq:var} suffices for algebraic
integrality. The converse fails. Give $\kk^4$ the sum functional and $\kk^2$
its restriction along $(a,b)\mapsto(a,b,b,b)$. Then $r_1=1$, $r_2=3$ and $q=2$.
\end{remark}

When $\C$ is a fusion category and $X$ is exact, any of the equivalent conditions
also gives total positivity and \eqref{eq:jones}. Indeed \eqref{eq:cost}
then gives the hypothesis of Lemma~\ref{lem:gram} for $\delta=\fp$.
\para{The matrix criterion for standard inclusions}
For $A=\bigoplus_i M_{a_i}(\kk)$ use the normalized regular trace
$\eps_A(x)=\sum_i a_i\Tr(x_i)/\sum_i a_i^2$. By the matrix-unit formula
in \S\ref{sec:matrices}, $m_A\Delta_A=(\sum_i a_i^2)\id_A$, giving a Q-system
for the induced inner product.
Consider a unital $*$-inclusion $Y\subseteq X$ with block sizes $a_i,b_j$,
respectively. Let $F_{ij}$ count the copies of the $i$th simple $Y$-module
in the $j$th simple $X$-module. Then $F^{\mathsf T}a=b$. Comparing the
coefficients of the block traces gives
\[
 \eps_X|_Y=\eps_Y\quad\Longleftrightarrow\quad
 Fb=q a,\qquad q=\frac{\sum_j b_j^2}{\sum_i a_i^2}.
\]
When the normalized regular traces agree on $Y$, the quotient $q$ is
a rational eigenvalue of $FF^{\mathsf T}$, hence an integer.
For $\kk^m\subseteq\kk^n$, trace compatibility is equivalent to equal
repetition of all coordinates.

\subsection{Which hypotheses are needed in vector spaces?}\label{sec:matrices}
In this section both dimension functions are ordinary dimension. The
examples distinguish symmetry, specialness and the scalar identity
\eqref{eq:std}. With a faithful positive functional $\eps$ we may also use
the Hilbert space inner product $\langle a,b\rangle=\eps(a^\dagger b)$.

\begin{example}[Symmetry without specialness]\label{ex:vec}
Give $X=\kk^3$ and $Y=\kk^2$ their pointwise products and put
\[
 i(a,b)=(a,a,b),\qquad \eps_X(u,v,w)=\frac{u+v+w}{3},\qquad
 \eps_Y(a,b)=\frac{2a+b}{3}.
\]
Both pairings are symmetric and nondegenerate. The transpose in either
direction is $i^*(u,v,w)=((u+v)/2,w)$ and $i^*i=\id$. The algebras are
separable, yet the quotient is $3/2$. The matrix $B$ of
Theorem~\ref{thm:block} is $\operatorname{diag}(2,1)$ and the variance
in \eqref{eq:var} is $1/4$.

This inclusion is isometric for the indicated Hilbert structures.
For weights $a_j>0$ on $\kk^k$, the coproduct sends the coordinate
idempotent $p_j$ to $a_j^{-1}p_j\otimes p_j$. Thus \eqref{eq:std} holds,
while specialness requires constant weights. Here $X$ alone is special.
Weights $(1/4,1/4,1/2)$ on $X$ instead make only $Y$ special. Uniform
weights of sum one on each algebra give two Q-systems, but then $i$ fails
to preserve counits.
\end{example}

\para{A common matrix inclusion}
Let $Y=\kk^2\subset X=M_3(\kk)$ by $i(a,b)=\operatorname{diag}(a,b,b)$.
Put $D=\operatorname{diag}(1/2,b_2,b_3)$ with $b_2+b_3=1/2$ and $b_2 b_3\ne0$.
Take $\eps_X(x)=\Tr(Dx)$ and $\eps_Y(a,b)=(a+b)/2$. Direct multiplication
shows that both Frobenius transposes are
\[
           E(x)=(x_{11},\,2b_2x_{22}+2b_3x_{33}),\qquad Ei=\id_Y.
\]
For the diagonal entries $d_k$ of $D$, inversion of the product pairing gives
\[
 \Delta_X(E_{ij})=\sum_k d_k^{-1}E_{ik}\otimes E_{kj},
 \quad m_X\Delta_X=\Tr(D^{-1})\id_X,\quad m_Y\Delta_Y=2\id_Y .
\]
These identities are algebraic and hold for complex weights. In both examples
below, the quotient $9/2$ fails algebraic integrality.

\begin{example}[Special dagger algebras without standardness]\label{ex:dag}
For $b_2=b_3=1/4$, the inclusion is isometric and the displayed coproduct
is the Hilbert adjoint of multiplication, as is seen on the orthogonal
matrix units. Both algebras are special but $\beta_X=10\ne9=d(X)$, so
\eqref{eq:std} fails for $X$.
\end{example}

\begin{example}[Specialness and the dimension identity without symmetry]\label{ex:complex}
Put
\[
              b_2=\frac14+\frac{\mathrm i}{4\sqrt7},\qquad
              b_3=\frac14-\frac{\mathrm i}{4\sqrt7}.
\]
Then $b_2 b_3=1/14$, so $\Tr(D^{-1})=2+(b_2+b_3)/(b_2b_3)=9$.
Both algebras are special and satisfy \eqref{eq:std}, since both counits take
the value one on the unit. Yet $\eps_X(E_{12}E_{21})=1/2$ and
$\eps_X(E_{21}E_{12})=b_2$. Thus $X$ fails symmetry. The complex weights
do not define a positive functional, so this example lies outside
Corollary~\ref{cor:unitary}.
\end{example}

\para{Three failures of divisibility}
The table compares Example~\ref{ex:vec} with the connected
examples in Sections~\ref{sec:infinite} and~\ref{sec:bad}.
\begin{center}\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}llll@{}}
\toprule
Hypothesis omitted & Dimension & Quotient & Example\\ \midrule
Connectedness & Frobenius--Perron & $3/2$ & \ref{ex:vec}\\
Finite rank & Intrinsic & $16/3$ & \ref{ex:tl}\\
Semisimplicity & Frobenius--Perron & $12/8$ & \ref{ex:small}\\
\bottomrule
\end{tabular}
\end{center}

\section{Algebraic integrality alone}\label{bare}
The variance formula explains why an arbitrary inclusion can fail
divisibility. We now determine all quotients when the only arithmetic
condition under consideration is integrality. Drop connectedness
and specialness, but keep a Frobenius subalgebra in
the sense of \cite{GP}. Thus $i$ is a unital algebra monomorphism with
$i^*i=\id$ and $i^{**}=i$ for the Frobenius transposes. Let
$\mathbb Q^{\rm cyc}_{\mathbb R}$ be the union of the real subfields
of cyclotomic fields, with its chosen embedding into $\mathbb R$.

\begin{theorem}\label{unrestricted}
The possible Frobenius--Perron quotients, as the complex fusion category
varies, are exactly the elements of $\mathbb Q^{\rm cyc}_{\mathbb R}$
at least one. If both algebras must be separable, the answer is exactly
the totally positive elements of that set. Both realizations can be
made in unitary fusion categories. To impose algebraic integrality,
intersect these descriptions with the ring of algebraic integers.
\end{theorem}
\begin{proof}
Monotonicity gives the lower bound and \cite[Corollary 8.53]{ENO}
gives cyclotomicity. For a separable algebra $A$, apply
Lemma~\ref{lem:gram} to $\one\hookrightarrow A$ with $\delta=\fp$.
Induction tensors with $A$, so $|A|$ is a nonzero eigenvalue of a
positive semidefinite integral matrix and is totally positive
\cite[Lemma 2.2]{Robin}. The quotient of two such dimensions is therefore totally positive.
The identity inclusion realizes one.

For arbitrary $q>1$ in the field, realize $1,q-1$ simultaneously as
dimensions up to scale as in Section~\ref{graphs}. This gives objects
$U,V$ with $|V|=(q-1)|U|$ and with $U=\one\oplus W$.
For an object $Z$ in this unitary category define
\[
                A(Z)=\one\oplus Z\oplus Z^*\oplus\one_s .
\]
The first summand is the unit. Among the last three summands the only
nonzero products are the two evaluations of $Z$ against $Z^*$ into the
last copy $\one_s$. Associativity holds since all triple products in
these summands vanish. Projection onto $\one_s$ gives a perfect
pairing. For $A(W)\subseteq A(W\oplus V)$, orthogonality on both sides
of the pairing makes the transpose the evident projection and its
transpose the inclusion. Its quotient is $(|U|+|V|)/|U|=q$.

For the separable assertion let $q>1$ be totally positive in a real
cyclotomic field $K$ of degree $s$. Choose an integer $k\ge8s$ larger
than every conjugate of $q$. We seek $x_i\in K$ positive in the chosen
embedding with
\begin{equation}\label{sphere}
                   \sum_{i=1}^k x_i=1,\qquad
                   \sum_{i=1}^k x_i^2=1/q.
\end{equation}
First obtain a $K$-point without signs prescribed. The totally positive
element $(1/q-1/k)/2$ is a sum of at most $4s$ squares in $K$.
Indeed $K$ is dense in $K\otimes_{\mathbb Q}\mathbb R\simeq\mathbb R^s$
under all embeddings. Choose $y_j$ close to the coordinate vectors.
Their squares are a basis, and the element has strictly positive rational
coordinates in this basis by continuity. Apply the four-square theorem
to each rational coefficient.

Write the resulting squares as $u_j^2$. Starting with every entry $1/k$,
replace disjoint pairs by $1/k+u_j,1/k-u_j$. This gives a $K$-point
of \eqref{sphere}. The real sphere in the prescribed hyperplane has a
strictly positive open patch, since along the segment from the uniform
vector to $e_1$ the squared norm increases from $1/k$ to one. Projection
from the known point makes $K$-points dense. Explicitly, for a direction
$w$ with $\sum w_i=0$ the second intersection from a point $x$ is
$x-2\langle x,w\rangle w/\langle w,w\rangle$. Approximate the direction
toward a different point of the patch by directions over $K$.

Realize the resulting positive $x_i$ simultaneously by $|V_i|=s' x_i$
as in Section~\ref{graphs}. Take the block diagonal inclusion
\[
    \bigoplus_i\underline{\End}(V_i)
       \ \lhook\joinrel\longrightarrow\
    \underline{\End}\!\left(\bigoplus_i V_i\right).
\]
The unscaled matrix traces restrict correctly and the transpose is
block projection. Each matrix algebra is separable, since its special
scalar for this trace is $|V_i|>0$, and so is their direct sum. The
quotient is $(\sum_i x_i)^2/\sum_i x_i^2=q$. The individual block
scalars need not agree.
\end{proof}

For example $1+m(3-2\sqrt2)^k$, with $m,k$ positive integers, gives
a dense set in $[1,\infty)$ of totally positive algebraic integers
with a larger conjugate. None is the squared norm of a finite graph.
Even $3-\sqrt2$ is allowed by Theorem~\ref{unrestricted}, although
it lies strictly between one and two.

\section{Infinite rank and the choice of dimension}\label{sec:infinite}
For a semisimple $\C$, the projectivity condition for exactness means that
$\C_Y$ is semisimple, since the unit is projective. Semisimplicity of $\C$
alone does not ensure this. The dual numbers in $\mathrm{Vec}_\kk$ with
counit extracting the coefficient of the nilpotent generator are Frobenius,
yet their regular module is a nonsplit self-extension of the simple module.
For separable $Y$ every
module is a summand of a free one, hence projective. Even then, a dimension
eigenvector on infinitely many simple classes need not give an algebraic integer.
If $\langle X\rangle$, the full tensor subcategory closed under summands and
generated by $X$, is fusion, then it contains $Y$ and the finite-rank results
apply there. Every positive dimension character restricts to $\fp$ on this
subcategory. See \cite[Proposition 2.1]{Robin} for the finite-depth criterion.

\begin{example}[Connected algebras of infinite depth]\label{ex:tl}
Take an irreducible Temperley--Lieb--Jones subfactor of index $16/3$
\cite{Markov,Robin}. In its semisimple unitary even category take $X$ to be
the canonical Q-system and $Y=\one$. Use the normalization in which the unit
is an isometry. Then $X$ is connected and the unit is a Frobenius subalgebra.
The intrinsic dimension ratio equals $16/3$, a rational noninteger.
The module category $\C_Y=\C$ is already semisimple.

Another positive spherical example uses the type~1
category of $U_q(\mathfrak{sl}_2)$ for $q=2$ \cite[\S5.8]{EGNO}.
Its standard pivotal dimension is positive, with $d(V_j)=[j+1]_q$.
For the two-dimensional simple $V_1$, the pivot has eigenvalues $2,1/2$.
The connected matrix algebra $X=V_1\otimes V_1^*$ with the normalized pivotal
trace and $Y=\one$ gives $d(X)/d(Y)=25/4$. Ordinary vector-space dimension
gives another positive character with ratio $4$.
\end{example}

\para{The fusion operator norm}
The definition of $\fp$ in \cite[Definition 3.3.3]{EGNO} uses finite rank.
For self-dual $Z$ let $N_Z$ be the operator of left multiplication
by $Z$ in the simple basis. When it is bounded on
$\ell^2(\operatorname{Irr}\C)$ one can ask about $r(Z)=\|N_Z\|$. This equals the supremum of
the spectral radii of the finite principal submatrices by the variational principle
and nonnegativity. It agrees here with the dimension of the tensoring endofunctor
in \cite[Definition 2.3]{Chen}, since the bricks are the simples.

\begin{example}\label{ex:norm}
Let $G=C_2*C_2*C_2$ and let $C_3$ rotate the three generating involutions.
Objects of $(\mathrm{Vec}_G)^{C_3}$ are finite-dimensional $G$-graded spaces with
a $C_3$-action transporting each homogeneous space according to this rotation.
Use the unitary version. Let $V$ have one orthonormal basis vector in each
generating degree $g_i$, permuted cyclically. It is self-dual and simple since
each graded equivariant endomorphism is scalar. In $X=V\otimes V^*$ the
matrix units $E_{ij}$ have degrees $g_i g_j$. Take $Y$ to be the diagonal
algebra. Use ordinary matrix multiplication and the normalized trace
$\Tr/3$ on $X$, with their restrictions on $Y$. Accordingly give the
matrix space the inner product
$\langle a,b\rangle=\Tr(a^\dagger b)/3$ and $Y$ the induced inner
product. Equivalently one can transport both algebra structures by
$3^{-1/2}\id$ to the usual Hilbert--Schmidt metric.
The degree-$1$ part of $X$ is $Y$, whose invariant part is the scalar
matrices. Both algebras are connected. The formulas of
\S\S\ref{sec:variance}--\ref{sec:matrices} give Q-systems with
$\beta_X=9$ and $\beta_Y=3$, and the diagonal projection is the
Frobenius transpose.
Since $Y$ is the sum of the three characters at degree $1$, $N_Y^2=3N_Y$
and $r(Y)=3$.

The moment $\langle N_V^{2k}\one,\one\rangle$, $k\ge1$, counts $C_3$-orbits
of words of length $2k$ representing $1$ in $G$. Each orbit has size three.
The moment is therefore one third of the number of returns to the root
in $2k$ steps on the $3$-regular tree.

To pass from moments to norms, the Schur test with ordinary dimensions
bounds both left and right fusion operators. The vector state at the
unit is faithful on the algebra generated by the left operators.
Indeed, an operator in this algebra annihilating the unit also
annihilates its right translates, which span a dense subspace.
Thus the spectral measure of $N_V$ at the unit has full support in its
spectrum. The same argument applies to the tree as a Cayley graph.
Taking $2k$-th roots and passing to the limit now gives $r(V)=2\sqrt2$
by Kesten's tree formula \cite[Proposition 3.2.31]{Kowalski}. Since
$V$ is self-dual, $N_X=N_V^2$. Consequently
\[
                  \frac{r(X)}{r(Y)}=\frac83,\qquad
                  \frac{d(X)}{d(Y)}=3 .
\]
\end{example}

\section{Failure of exactness at depth three}\label{sec:bad}
The next family shows that finite depth and connectedness alone
do not ensure divisibility, answering \cite[Speculation 13.22]{GP}
in the negative. The same examples allow an explicit description
of the Frobenius subalgebra poset.

\subsection{Realizing every rational quotient above one}
\begin{theorem}\label{thm:counter}
In a single symmetric finite tensor category over $\kk$, every rational number
greater than one occurs as $|X|/|Y|$ for a Frobenius inclusion of connected
commutative Frobenius algebras. Both algebras can be taken to have depth three
in the sense of \cite[Definition 3.1]{Depth}.
\end{theorem}
\begin{proof}
Let $\C$ consist of finite-dimensional complex super vector spaces with an odd
differential $\partial$ satisfying $\partial^2=0$ and a commuting even involution $t$.
Maps are even and commute with $\partial,t$. Use the Koszul rule for the
differential on tensor products and the symmetry. Equivalently,
$\C=\Rep(H_4\otimes\kk[C_2])$, with $H_4$ Sweedler's four-dimensional Hopf
algebra generated by parity $g$ and $\partial$. The commuting involution comes
from the second tensor factor. In particular
\[
 g^2=1,\qquad g\partial=-\partial g,\qquad
 \Delta(g)=g\otimes g,\qquad \Delta(\partial)=\partial\otimes1+g\otimes\partial .
\]
The ordinary dimension is $\fp$ by the forgetful fiber functor.

For $n\ge0$ let $B_n$ have even basis $1,x_1,\ldots,x_n$ and odd basis
$w,y_1,\ldots,y_n$. Give it unit $1$ and make all products of nonunit
basis elements zero except
\begin{equation}\label{eq:pair}
                 x_i y_j=y_j x_i=\delta_{ij}w .
\end{equation}
This supercommutative algebra is associative since every triple product of
nonunit basis elements vanishes. Form the super tensor product
\[
 A_n=\Lambda(z)\otimes B_n,\qquad |z|_{\mathrm{par}}=1,\qquad
 \partial z=1,\qquad \partial B_n=0 .
\]
Here $t$ fixes $z,w$ and negates all $x_i,y_i$. The odd derivation is well
defined since $\partial(z^2)=z-z=0$. As $\partial(zb)=b$ for $b\in B_n$,
we have $\ker\partial=B_n$. Its even $t$-invariant subspace is $\kk 1$, proving
connectedness.

Define $\eps_n$ to extract the coefficient of $zw$. This is an even $t$-invariant
map to the unit that kills the image of $\partial$. Its product pairing is perfect.
The only nonzero pairings, up to order, have values $\pm1$ on the pairs
\[
  1\longleftrightarrow zw,\qquad z\longleftrightarrow w,\qquad
  x_i\longleftrightarrow zy_i,\qquad zx_i\longleftrightarrow y_i .
\]
The induced map to the dual is an isomorphism in $\C$, so the inverse pairing
and the resulting Frobenius coproduct are morphisms in $\C$.

For $m\le n$, the coordinate inclusion $A_m\subseteq A_n$ is orthogonally split.
The complementary summand is spanned by $x_j,y_j,zx_j,zy_j$ with $j>m$.
It is stable under the differential, parity and $t$. The transpose is coordinate
projection in either direction of the pairing, so $i^*i=\id$ and $i^{**}=i$.
Thus
\begin{equation}\label{eq:all}
             \frac{|A_n|}{|A_m|}=\frac{4(n+1)}{4(m+1)}=\frac{n+1}{m+1}.
\end{equation}
For integers $p>q\ge1$ choose $n=2p-1$ and $m=2q-1$. Both are positive,
so the depth assertion follows from Lemma~\ref{lem:depth} below.
\end{proof}

\begin{example}\label{ex:small}
The inclusion $A_1\subset A_2$ gives $12/8=3/2$.
For each $n$ the ideal $\Lambda(z)\otimes\kk w$ is nonzero and square-zero.
Thus $A_n$ is not exact by \cite[Theorem 7.1]{CSZ}. Also $\eps_n(1)=0$
and the canonical superdimension vanishes. The example concerns $\fp$ and
does not provide a quotient of nonzero pivotal dimensions.
\end{example}

\subsection{Depth of the examples}
\begin{lemma}\label{lem:depth}
For $n\ge1$ the algebra $A=A_n$ has depth three in the sense of
\cite[Definition 3.1]{Depth}. The composition-factor depth of the
same tower is two.
\end{lemma}
\begin{proof}
Use the regular right module to form the tower
\[
  \text{level }2r:\ A^{\otimes r}\ \text{in }\C,\qquad
  \text{level }2r+1:\ A^{\otimes r}\otimes A\ \text{in }\C_A,
\]
where only the last factor carries the action. We first count new
indecomposable direct summands in each of the two sectors.

The two-term complexes $zb\mapsto b$, for basis elements $b$ of $B_n$, include
all four indecomposable projectives. Indeed a map out of such a complex is
specified by the image of $zb$ in the prescribed parity and $t$-eigenspace.
This is an exact functor, and the four choices together detect every vector.
Consequently $A$ is a projective generator. In particular every object of
$\C$ is a quotient of a finite sum of copies of $A$, so $A$ generates $\C$
even under the finite-depth convention of \cite[\S13.4]{GP}.
Its positive tensor powers are
projective by rigidity and therefore belong to $\add(A)$, the closure under
finite sums and summands. Applying the free module functor shows that no new
indecomposable summands appear after level three.

At level one the regular module has scalar endomorphisms by connectedness.
If level three had no new summand, $A\otimes A$ would be a sum of $4(n+1)$
copies of $A$ as a right module. Test this against the quotient module
$Q=\Lambda(z)$ obtained by killing $w,x_i,y_i$. Then
\[
\begin{aligned}
 \dim\Hom_{\C_A}(A,Q)&=\dim\Hom_{\C}(\one,Q)=1,\\
 \dim\Hom_{\C_A}(A\otimes A,Q)&=\dim\Hom_{\C}(A,Q)=2.
\end{aligned}
\]
Indeed $Q$ has positive $t$-sign and one dimension in each parity.
Only the images of the top vectors $z,zw$ can be freely prescribed,
one scalar in each parity. The differential then determines the
images of $1,w$. Since $2\ne4(n+1)$, a new summand occurs at level three.

Now count new simple subquotients as in \cite[Remark 3.3]{Depth}.
The two-sided ideal
\[
 J=\Lambda(z)\otimes\spn\{w,x_i,y_i:1\le i\le n\}
\]
satisfies $J^2=\Lambda(z)w$, $J^3=0$ and $A/J=Q$.
Every simple right $A$-module $S$ is killed by $J$, since $SJ=S$
would imply $S=SJ^3=0$. Choose a nonzero homogeneous $t$-eigenvector
$v\in\ker\partial_S$. The span of $v,vz$ is a submodule, and
$\partial(vz)=(-1)^{|v|_{\rm par}}v$. Thus it is all of $S$.
Conversely, each such module is simple, since a nonzero submodule
contains a nonzero cycle and hence its product with $z$.
The four types are distinguished by the parity and $t$-sign of the
cycle. All four occur at level one. The cycles in $A/J$ and $J^2$
are represented by $1,w$, and the remaining types occur in $J/J^2$
with cycles $x_i,y_i$. At level two $A$ contains all four simple
objects of $\C$ as composition factors, three of them new.
\end{proof}

\subsection{Subalgebras and divisor sums}\label{sec:poset}
\begin{proposition}\label{prop:class}
The Frobenius subalgebras of $A_n$ are precisely
\[
 E(U,W)=\Lambda(z)\otimes(\kk1\oplus\kk w\oplus U\oplus W),
\]
where $U\subseteq\spn\{x_i\}$ and $W\subseteq\spn\{y_i\}$ pair perfectly
under \eqref{eq:pair}. The order is componentwise inclusion.
\end{proposition}
\begin{proof}
Let $K$ be such a subalgebra. Its counit is the restriction of $\eps_n$ and
is nonzero. Projecting to even parity and positive $t$-sign produces a vector
$a1+bzw\in K$ with $b\ne0$. Thus $zw\in K$ and $\partial(zw)=w\in K$.
Nondegeneracy on $K$ gives a partner for $w$. Its odd positive-$t$ part is a
linear combination of $z,w$ with nonzero $z$-coefficient. Hence $z\in K$.

For $b+zc\in K$ with $b,c\in B_n$, applying $\partial$ gives $c\in K$,
whence $b\in K$. Splitting $K\cap B_n$ by parity and $t$ now gives $E(U,W)$.
The restricted pairing is perfect exactly when $U,W$ pair perfectly.
Conversely, each such space is a stable unital subalgebra. Supercommutativity
identifies the left and right orthogonal complements, so both transposes are
the same projection. Order is inclusion of images by \cite[Definition 3.16]{GP}.
\end{proof}

\begin{corollary}\label{cor:div}
For $n=1$ the Frobenius subalgebra poset of $A_n$ has two elements.
For $n=2$ it is an infinite lattice. For $n\ge3$ it is infinite and
has pairs with no meet and pairs with no join.
Thus both questions in \cite[Question 9.20]{GP} have negative answers.
\end{corollary}
\begin{proof}
For $n=1$ only the endpoints occur. For $n=2$ the proper
intermediate elements are the perfectly paired lines. Infinitely
many such pairs exist and distinct pairs are incomparable, so their
meet and join are the two endpoints. For $n\ge3$ take
$U=\langle x_1,x_2\rangle$, $W_1=\langle y_1,y_2\rangle$ and
$W_2=\langle y_1,y_2+y_3\rangle$. The two subalgebras $E(U,W_j)$ have the
distinct common lower bounds $E(\langle x_1+s x_2\rangle,\langle y_1\rangle)$
for $s\in\kk$. Their sum is the whole intersection $E(U,\langle y_1\rangle)$.
A meet would have this image, yet the restricted pairing is degenerate on $x_2$.
The map $E(U,W)\mapsto E(W^\perp,U^\perp)$ is an order-reversing
involution, since the pairing on the complementary spaces is again
perfect. It gives a pair with no join.
\end{proof}

\para{The divisor sum}
With $D,\sigma$ as in \cite[\S13.5]{GP}, Proposition~\ref{prop:class} gives
\[
 D(A_n)=\{4j:1\le j\le n+1\},\qquad
 \sigma(A_n)=2(n+1)(n+2)=\frac{|A_n|^2}{8}+\frac{|A_n|}{2}.
\]
Consequently
\[
 \lim_{n\to\infty}\frac{\sigma(A_n)}{|A_n|\log\log |A_n|}=+\infty
\]
in one finite tensor category with $\mathbb Q(|A_n|)=\mathbb Q$
and fixed direct-summand depth three. If one counts simple subquotients as in
\cite[\S13.4]{GP}, the regular-module realization gives a failure
of the bound in \cite[Speculation 13.17]{GP} already at depth two.
Here the realizing bimodule is $ {}_{\one}A_A$ in the bicategory of
algebras and bimodules, with its adjoints identified by the Frobenius
pairing. This calculation requires no independence of the realization
as proposed in \cite[Speculation 13.14]{GP}.

The $A_n$ are nonseparable, so this conclusion lies outside the
fixed-field problem of \cite[Speculation 1.1]{Robin}. For each
integer $m\ge2$, the maximum of $\sigma(X)$ over connected separable
Frobenius algebras of dimension $m$ in fusion categories is the ordinary
divisor sum $\sigma(m)$ by \cite[Proposition 2.3]{Robin}.

\appendix
\section{The arithmetic classification}\label{sec:arithmetic}

Put $\beta=y-2$ and $b=q_{14}-2$. Thus every conjugate of $\beta$
lies in $[-2,b]$ and at least one exceeds two. We use
$\zeta_n=\exp(2\pi i/n)$, and let $N$ be the least positive integer
such that $\beta\in\QQ(\zeta_N)$. For any cyclotomic integer $v$
write $M(v)$ for the average of $|\sigma(v)|^2$ over the embeddings
of a cyclotomic field containing $v$.

\subsection{A trace bound}
\begin{lemma}\label{tracelemma}
Unless $\beta^2-\beta\in\{4,5\}$, one has $M(\beta)<112/25$.
\end{lemma}
\begin{proof}
Following the auxiliary polynomial method of
\cite[Lemma~5.1.1]{CMS}, put
\[
 P(x)=(x-2)^{174}(x^2-x-5)^{696}(x^2-x-4)^{71}
                (x^3-3x^2-4x+13)^{864}.
\]
On $[-2,2.801938]$ we claim
\[
                 1000x^2+\log |P(x)|<4480,
\]
with $\log0=-\infty$. For an explicit rational check, let
$f_i$ be the four displayed factors, $e_i$ their exponents.
The numerator of the derivative after multiplying by $\prod_i f_i$
is $2000x\prod_i f_i+\sum_i e_i f_i'\prod_{j\ne i}f_j$.
It has degree nine and changes sign in each of the nine intervals
$[a,a+1]/10^6$ in the table. Include also the two endpoints as
singletons. The second row in each pair gives $k$ with $|P|<2^k$.
\[
\begin{array}{c|rrrrr}
a&-1952803&-1601885&-1389780&172372&1777832\\
k&953&2484&3668&5063&1893\\ \hline
a&2111438&2533320&2590561&2758940&\\
k&-170&-2827&-3228&-4557&\\ \hline
\text{endpoint}&-2&2.801938\\
k&420&-4872
\end{array}
\]
On each interval use the larger absolute endpoint value of each
factor, which is monotone there. Direct substitution gives
$1000x^2+\max(0.6931k,0.6932k)<4480$ throughout each interval.
The bounds on $\log 2$ follow from the first five terms of
$2\sum_{j\ge0}3^{-2j-1}/(2j+1)$ and a geometric tail.
The integer comparisons are reproduced by \suppfile{trace_bound.py}.

If $P(\beta)\ne0$, its integral norm shows that the average
logarithmic term is nonnegative. If $P(\beta)=0$, the first factor
cannot give a conjugate above two, and the irreducible cubic
has a root below $-2$. The two quadratic factors give $h_{17}$
and $h_{21}$ after adding two and taking the larger root.
\end{proof}

We record two facts about the coefficients used below.
For $v\ne0$, the norm gives $M(v)\ge1$. Unless $v$ is a root of
unity, $M(v)\ge3/2$ and some conjugate has modulus at least $\sqrt2$.
Indeed, if every conjugate has modulus below $\sqrt2$, then
all conjugates of $v\bar v-1$ have modulus below one, so
$v\bar v=1$ and Kronecker's theorem applies.
For the mean bound, induct on the conductor. At a repeated prime
the expansion in the proof of Lemma~\ref{lem:repeated14} expresses
$M$ as a sum of the means of the coefficients. A single term
reduces to a smaller conductor and two terms suffice. At a prime
occurring once translate a most frequent coefficient to zero,
as in \eqref{eq:prime-pair-count} below. If $X$ terms remain,
$X=1$ reduces to the induction hypothesis, and $2\le X\le p-2$
gives $M(v)\ge X(p-X)/(p-1)\ge3/2$. For $X=p-1\ge2$ all
coefficients are distinct and $M(v)\ge p/2$. These formulas are
valid also for complex $v$, and the integer case is immediate.

\subsection{Repeated prime factors of the conductor}\label{sec:repeated14}

\begin{lemma}\label{lem:repeated14}
Let $\beta$ be a cyclotomic integer with all conjugates in
$[-2,q_{14}-2]$ and at least one above $2$. Let $N$ be the smallest
positive integer with $\beta\in\mathbb Q(\zeta_N)$. If $8\mid N$ or
$p^2\mid N$ for an odd prime $p$, then $\beta$ is a conjugate of
$q_8-2$ or $q_9-2$.
\end{lemma}

\begin{proof}
Write $B=2801938/10^6>q_{14}-2$, $W=B+2$ and $\phi=(1+\sqrt5)/2$.
We use the elementary fact that an algebraic integer with all
conjugates in $[0,3)$ is one of
\[
                  0,\quad 1,\quad 2,\quad \phi^2,\quad \phi^{-2}.
\]
Indeed, by Kronecker's theorem it is $2+\xi+\xi^{-1}$ for a root
of unity $\xi$, and the largest conjugate forces its order to lie
between two and five.

\smallskip\noindent\textit{The cubic extension.}
Suppose $9\mid N$. Over $F=\mathbb Q(\zeta_{N/3})$ the integral
basis $1,\zeta_N,\zeta_N^{-1}$ and reality give
\[
 \beta=u+t+\bar t,\qquad t=\zeta_N v,\qquad
 u=\bar u,\quad u,v\in\mathbb Z[\zeta_{N/3}],\quad v\ne0.
\]
The three relative conjugates of $t+\bar t$ are
$2|t|\cos(\theta+2\pi j/3)$ for $j=0,1,2$.
Their maximum is at least $|t|$, their minimum at most $-|t|$,
and their spread at least $3|t|$. For the last assertion, reduce
$\theta$ to $[0,\pi/3]$, where the spread is
$2\sqrt3|t|\sin(\theta+\pi/3)$. At every embedding we have
\[
 |t|^2\le W^2/9<\phi^2,\qquad -2+|t|\le u\le B-|t|.
\]
Applying the elementary fact to $t\bar t$ gives $|t|^2=1$ or $2$.

If $|t|=1$, then $t$ is a root of unity of order $n$ divisible by
nine, since the root $v$ lies in $F$ and $\zeta_N$ has strictly
larger $3$-part in its order. The possibilities for $u+1$ are
the five values above. If $u$ is irrational, choose a conjugate
with $u=\phi$. Varying just the $3$-part of $t$ fixes $u$.
For $3^a\Vert n$, the primitive $3^a$-th roots have successive
angular gaps at most $4\pi/3^a$. Thus some such conjugate of $t$
has argument of absolute value at most $2\pi/9$. This would give
$\beta\ge\phi+2\cos(2\pi/9)>B$. Hence $u$ is rational, and
a conjugate above two forces $u=1$. Now $q_n\le q_{14}$ and
$9\mid n$ give $n=9$.

If $|t|^2=2$, the same bounds give $u=0$ or $1$. The three
relative conjugates of $t+\bar t$ are the roots of
$X^3-6X-a$, where $a=t^3+\bar t^3$. Hence
\[
        (-2-u)^3-6(-2-u)\le a\le (B-u)^3-6(B-u).
\]
If $u=0$, these inequalities give $4\le a<5.19$ at every
embedding. If $u=1$, we have $-6<-4\sqrt2\le a<-4.96$.
Applying the elementary fact to $a-4$ in the first case and to
$a+6$ in the second gives $a\in\{4,5\}$ and $a=-5$, respectively.
For $a=4,5,-5$, the polynomial $X^3-6X-a$ has the rational root
$-2,-1,1$, respectively. This is impossible since $\beta-u$
has degree three over $F$.

\smallskip\noindent\textit{The other prime powers.}
Let $p^a\Vert N$ with $p\ne3$ and $h=p^{a-1}\ge4$.
The exceptional quadratics $X^2-X-4$ and $X^2-X-5$ have
conductors $17$ and $21$, respectively. Thus the trace estimate
gives $M(\beta)<4.48$.
Expand
\[
 \beta=\sum_{i=0}^{h-1}t_i,\quad
 t_i\in\zeta_{p^a}^{\,i}\mathbb Z[\zeta_{N/h}],\qquad
 M(\beta)=\sum_i M(t_i).
\]
Indeed the indicated powers of $\zeta_{p^a}$ give a relative
integral basis, and the $h$ relative automorphisms multiply $t_i$
by $\zeta_h^{ri}$, $0\le r<h$. There are at most four nonzero
terms. Minimality gives a frequency prime to $p$, which we
normalize to $1$ by reindexing the rotations. Reality pairs the
corresponding term $t$ with $\bar t$ at frequency $-1$.
If $t$ is a root of unity, its order is divisible by $p^a$, since
the roots of unity in $\mathbb Q(\zeta_{N/h})$ have orders with
$p$-part at most $p$.

Suppose first there is just one pair and at most one other term,
denoted by $\eta$ and taken to be zero if absent. It is real of
frequency zero or, for even $h$, possibly $h/2$.
For odd $h\ge5$ the spread of the rotations is at least
$2|t|(1+\cos(\pi/h))$. In fact the distances of the closest
directions to angles $0$ and $\pi$ are $x$ and $\pi/h-x$, and
the sum of their cosines is minimized at an endpoint.
Thus $|t|\le W/(2+2\cos(\pi/5))<\sqrt2$ at every embedding,
so $t$ is a root of unity. Rotating toward both extremes gives
$-2+2\cos(\pi/h)\le\eta\le B-2\cos(\pi/h)$.
Applying the elementary fact to $\eta+1$ leaves $\eta=0,1$,
and only $1$ permits a conjugate above two. This is impossible
since the order of $t$ is at least $25$.

For even $h$, opposite rotations leave $\eta$ unchanged, and
quarter turns preserve its modulus. At every embedding this yields
\[
           2\sqrt2|t|\le W,\qquad |\eta|+\sqrt2 |t|\le B.
\]
Here $\eta\ne0$, since otherwise $-\beta$ would be a conjugate.
As $W^2/8<3$, we have $|t|^2=1,2$ or $\phi^{\pm2}$. The value
$2$ gives $|\eta|<1$ everywhere. In the irrational case the two
values occur equally often, and
\[
       (B-\sqrt2\phi)(B-\sqrt2/\phi)<0.991.
\]
Both cases contradict the norm of $\eta$. Thus $t$ is a root of
unity, and $|\eta|\le B-\sqrt2<\sqrt2$ forces $\eta=\pm1$.
Only $+1$ allows a conjugate above two. The order of $t$ is a
multiple of eight and at most fourteen, hence eight.

\smallskip\noindent\textit{Four nonzero terms.}
Since every nonzero term that is not a root of unity contributes
at least $3/2$ to $M(\beta)$, all four terms are roots of unity.
A real singleton of frequency $h/2$ is impossible since it would
be $\pm1$ and also change sign under a rotation. We therefore
have two pairs $t,\bar t,s,\bar s$ of frequencies $\pm1,\pm j$.
For the mean $m_k$ of $\beta^k$ over the $h$ rotations, $m_2=4$,
and averaging $\beta^2(\beta+2)(\beta-B)$ gives
\begin{equation}\label{eq:powers-four}
                    m_4-(B-2)m_3\le8B.
\end{equation}

For odd $h\ge7$ an unbalanced word of length four and frequency
zero requires $j=\pm3$ or $3j=\pm1$ modulo $h$. At most one
relation holds, since $h$ divides neither eight nor ten. Its
contribution has modulus at most eight, from four placements
and their negatives. Likewise $j=\pm2$ or $2j=\pm1$ gives
$|m_3|\le6$. For even $h$ we have $h\ge8$ and $j$ even, since
otherwise a half turn negates $\beta$. The only extra fourth-order
relation is $4j=0$, contributing at most two in modulus, and the
only third-order possibility is $j=\pm2$. The balanced words
contribute $6+6+24=36$ to $m_4$, so in both cases
$m_4-(B-2)m_3\ge28-6(B-2)>8B$, contradicting
\eqref{eq:powers-four}.

Finally let $h=5$ and normalize $j=2$. Put $A=t^2/s$ and $D=s^2t$.
Counting the words of frequency zero gives
\[
             m_3=6\Re(A+D),\qquad m_4=36+8\Re(AD+D/A).
\]
At least one of $A,D$ has order divisible by five, since
$A^2D=t^5$ and $25$ divides the order of $t$. The mean of a root
of unity of order $n$ over all embeddings is
$\mu(n)/\varphi(n)$, of modulus at most $1/4$ if $5\mid n$.
If both orders are divisible by five, at least one of $AD,D/A$
also has this property. Hence the global averages of $m_3,m_4$
satisfy $\overline m_3\le3$ and $\overline m_4\ge26$.
If exactly one order is divisible by five, both $AD,D/A$ have
order divisible by five, so $\overline m_3\le15/2$ and
$\overline m_4\ge32$. Either pair of bounds contradicts the
average of \eqref{eq:powers-four}.
\end{proof}

\subsection{Prime divisors occurring once}\label{subsec:words}

Suppose $p\parallel N$ with $p\ge11$. As above, exclude the orbits
$\beta^2-\beta-4=0$ and $\beta^2-\beta-5=0$, so that $M(\beta)<112/25$. Write
\[
  \beta=\sum_{i\bmod p}b_i\zeta_p^i,
  \qquad b_i\in\mathbb Z[\zeta_{N/p}].
\]
The coefficients are unique up to common translation, since the
relative degree is $p-1$. Let $m_j$ be the multiplicities of their
distinct values, and set $X=p-\max_j m_j$. Averaging over the
$p-1$ rotations and then over the coefficient field gives
\begin{equation}\label{eq:prime-pair-count}
 \max\{X(p-X),pX/2\}
 \le \frac{p^2-\sum_j m_j^2}{2}
 \le \sum_{i<j} M(b_i-b_j)
 = (p-1)M(\beta)<\frac{112}{25}(p-1).
\end{equation}
For the first inequality count unequal pairs of labels, using
$\sum_jm_j^2\le p(p-X)$ for the second lower bound. If $X<p/2$,
translate the unique most frequent value to zero. Reality then gives
$b_{-i}=\overline{b_i}$, since conjugation preserves the normalization.
The cases $X=0,1$ contradict minimality of $N$.

\para{Sparse expansions}
Assume $p\ge17$. For $X=2$ there is one pair of coefficients
$a,\bar a$. If $a$ is a root of unity, all conjugates of $\beta$ lie
in $[-2,2]$. Otherwise take an embedding with $|a|\ge\sqrt2$.
Rotating toward the negative real axis, even with the zeroth
rotation omitted, gives a conjugate at most
$-2\sqrt2\cos(2\pi/p)<-2$. For $X=3$ there is an
additional nonzero real term $c$. At each embedding, rotating toward
the sign of $c$ gives modulus at least
$|c|+2|a|\cos(2\pi/p)$. The average is at least
$1+2\cos(2\pi/p)>2.802$ by the norms. Both numerical inequalities
follow from $\cos t\ge1-t^2/2$ and $\pi<22/7$.

For $p\ge41$, \eqref{eq:prime-pair-count} first gives $X\le8$,
then $X\le4$ since $5(p-5)\ge9(p-1)/2$. For $X=4$ each member
of the two conjugate pairs is a root of unity. Indeed a non-root
pair would contribute, together with the other pair against zero,
at least $5(p-4)$, again too large. Normalize one frequency to one
and write
\[
 T_r=2\Re(a\zeta_p^r+c\zeta_p^{jr}),\qquad
 m_k'=p^{-1}\sum_{r=0}^{p-1}T_r^k,\qquad
 j\not\equiv0,\pm1\pmod p.
\]
Here $|a|=|c|=1$. We have $m_2'=4$. Among the words of length four
in $\{\pm1,\pm j\}$, the balanced words contribute $36$ to $m_4'$.
An extra zero sum requires $j\equiv\pm3$ or $3j\equiv\pm1$, and
its contribution including all permutations and negatives has modulus
at most eight. A zero sum of length three requires $j\equiv\pm2$
or $2j\equiv\pm1$, and then $|m_3'|\le6$. The two cases are disjoint.
Putting $U=2.802$ gives
$m_4'-(U-2)m_3'\ge28$.

All rotations except possibly $r=0$ belong to $[-2,U]$.
Applying the preceding estimate to $F(t)=t^2(t+2)(t-U)$ yields
\[
  F(T_0)\ge\sum_{r=0}^{p-1}F(T_r)
     \ge p(28-8U)>32(4+U).
\]
But $|T_0|\le4$, and the maximum of $(t+2)(t-U)$ on $[-4,4]$
is $2(4+U)$. This excludes every $p\ge41$.

\para{The finite coefficient test}
We describe the computation for $11\le p\le37$. Set
$B=2801938/10^6>q_{14}-2$ and $m=(p-1)/2$. Translate $b_0$ to zero,
so $b_{-i}=\overline{b_i}$ regardless of multiplicities. Record
$b_1,\ldots,b_m$ as a word. The digit $0$ represents zero,
$1,2,\ldots$ are distinct nonzero real labels, and
$\mathtt A,\mathtt a,\mathtt B,\mathtt b,\ldots$ denote pairs of
nonreal conjugate labels. At each step append any existing label
(including either member of a conjugate pair), a new real label,
or a new capital letter. Keep one representative up to multiplication
of indices by a unit modulo $p$ and canonical relabelling in order
of first occurrence. We impose \eqref{eq:prime-pair-count} and
$X\ge2$, strengthened to $X\ge4$ for $p\ge17$. For a partial word
the sum $\sum m_j^2$ is maximized by assigning all remaining positions
to the largest real class or all to the largest conjugate pair,
whichever gives more, by convexity.

Take one coordinate for each nonzero real label and two for each
nonreal pair. At every embedding of the coefficient field these
coordinates satisfy
\[
   -2\le L_r=2\sum_{i=1}^m\Re(b_i\zeta_p^{ir})\le B
       \qquad(1\le r<p).
\]
Fourier inversion and $b_0=0$ give
$b_i=p^{-1}\sum_{r=1}^{p-1}L_r(\zeta_p^{-ir}-1)$, whence
$|b_i|<6$. In the cube $[-6,6]^d$ of these coordinates,
\suppfile{small_primes.py} and \suppfile{large_primes.py}
approximate doubled cosines and sines to within $10^{-9}$, enlarging
both ends of each interval by $12m\cdot10^{-9}$.
The trigonometric bounds use Machin's formula for $\pi$, the
alternating series for the arctangent and Taylor polynomials through
degree forty on $[-\pi,\pi]$.

Starting from the cube vertices, cut by the resulting rational
half-spaces successively. Retain points on the allowed side and add
the intersection of the cutting plane with every segment joining
points on opposite sides that share at least $d-1$ active constraints.
All vertices are retained, since each new vertex lies on an old edge
and the origin remains interior. Extra points are harmless.
For any two distinct labels $u,v$, the squared distance
$D_{uv}=|u-v|^2$ has mean at least one, or at least $3/2$ if
$u-v$ is not a root of unity. A nonnegative weighted sum of these
squares is convex. Thus if its maximum over the vertex list is
strictly smaller than the sum of the weights the word is impossible.
Increasing a single mean lower bound to $3/2$ in this test can
similarly force the corresponding difference to be a root of unity.

\para{The primes from 17 to 37}
The calculation in \suppfile{large_primes.py}, using the common
routines of \suppfile{small_primes.py}, gives
\[
\begin{array}{c|rrrrrr}
 p&17&19&23&29&31&37\\ \hline
 d=1&22&18&10&14&14&18\\
 d\ge2&62&68&70&47&49&52\\
 \text{remaining after unit weights}&4&4&1&0&0&0
\end{array}
\]
For $d=1$ the single coefficient has modulus less than $\sqrt2$
at every vertex, hence is a sign. Neither sign satisfies all the
inequalities. For $d\ge2$ we test unit weights on all distances
together and on each subset of at most three. Each remaining
word has the form $1^{m-2}VW$, with $VW$ among
$\mathtt{23},\mathtt{2A},\mathtt{A2},\mathtt{AB}$.
Writing $u$ for the first real label and $v,w$ for the values of
the final two letters in order, the vertex test gives
\[
    |u|^2+4|u-v|^2+3|u-w|^2<8.
\]
This contradicts the mean lower bound and completes the exclusion
for $p\ge17$.

\para{The primes 11 and 13}
For these two primes the same finite test gives the following counts.
The four rightmost columns classify the words still to be treated
in dimension at least two.
\[
\begin{array}{c|rrr|rrrr}
 p&\text{total}&d=1&\text{excluded}&
 \text{one frequency}&\text{two frequencies}&\text{repeated}&
 \text{nonreal pair}\\ \hline
 11&164&6&134&3&18&2&1\\
 13&123&12&93&3&12&2&1
\end{array}
\]
Here are details of the computation in \suppfile{small_primes.py}.
Besides the vertex test we use \eqref{eq:prime-pair-count} directly.
If the difference of two labels of multiplicities $m_i,m_j$ is
not a root of unity, the lower bound from unequal pairs increases
by $m_i m_j/2$, and by the same amount again if the conjugate
unordered pair is different. A contradiction forces the difference
to be a root of unity. We discard a word whenever three real labels
or four complex labels are forced to be mutually at distance one.
For the vertex test we use weights in $\{1,2,3\}$ on at most
three distances, supplemented by eight combinations listed
in \suppfile{small_primes.py}. We use the test both to discard words and to force
further differences to be roots of unity.

\emph{Scalar words.}
For $d=1$ the unique nonzero label has modulus below $\sqrt2$ at
every vertex and hence is a sign. At either prime there is the
word ending in $1$ with all earlier digits zero, with either sign.
It gives no conjugate above two. Every other surviving sign is $-1$.
The word beginning with $0$ followed only by $1$'s gives
$1+2\cos(2\pi/p)$. The remaining three words all occur at $13$.
Writing $D_j=\zeta_{13}^j+\zeta_{13}^{-j}$, we obtain
\[
\begin{array}{c|c|c}
 \text{word}&\beta&\text{polynomial of }\beta+2\\ \hline
 \mathtt{000101}&-D_4-D_6 & X^3-7X^2+12X-5\\
 \mathtt{010011}&-D_2-D_5-D_6 & X^2-5X+3\\
 \mathtt{011101}&1+D_1+D_5 & X^3-8X^2+17X-5 .
\end{array}
\]
The polynomial identities follow by multiplying with
$D_iD_j=D_{i+j}+D_{i-j}$ and using $\sum_{j=1}^6D_j=-1$.

\emph{One frequency.}
All but one of $b_1,\ldots,b_m$ equal a real label $u$,
possibly zero. Write the exceptional label as $u+a$.
After permuting the rotations they have the form
$-u+2\Re(a\zeta_p^r)$ for $1\le r<p$.
At most one of the directions nearest to $1$ and $-1$ is omitted,
so their range has length at least
$2|a|(\cos(\pi/p)+\cos(2\pi/p))$.
As $B+2<4.802$, every conjugate of $a$ has modulus below $\sqrt2$.
Thus $a$ is a root of unity. Rotating towards the extremes gives
\[
 -0.32<-2+2\cos(2\pi/p)\le -u
 \le B-2\cos(2\pi/p)<1.12
\]
at every embedding. Hence $|u(u+1)|<1$ everywhere and $u=0$ or
$-1$. The former gives no conjugate above two. In the latter case
each nonzero rotation of $a$ stays at angular distance at least
$2\pi/14$ from $1$, by the exact upper endpoint $q_{14}-2$.
The nearest rotation must therefore be the omitted one. The
second nearest then gives
$|\arg a|\le 2\pi/p-2\pi/14<0.13$.
This holds at every embedding, so $a=1$ by the norm of $1-a$.
The resulting word is scalar.

\emph{Two frequencies.}
All but two entries equal a real label $u$. The exceptional entries
are $u+a,u+c$, with $a,c$ forced to be roots of unity. In this
column the exceptional entries are distinct or nonreal.
Up to a shift and a permutation the rotations are
\[
       2\Re(a\zeta_p^r+c\zeta_p^{jr}),\qquad 1\le r<p.
\]
We show that $a=c=\bar c$, which rules out these words.
Up to exchange of frequencies and conjugating either amplitude,
one need only test $j=2,3$ for $p=11$ and $j=2,3,5$ for $p=13$.
Round the arguments of $a,c$ to multiples of $2\pi/128$.
The range increases by at most $8\pi/128<0.197$. For each $j$,
\suppfile{small_primes.py} checks on all $128^2$ grid pairs that whenever the rounded
range is at most $4.999$, the distances from the first rounded
point to the second and to its conjugate are both below $0.9$.
Each distance changes by at most $2\pi/128<0.05$.
Consequently $|a-c|,|a-\bar c|<1$ at every embedding, as required.

\emph{Repeated real labels.}
The words are $\mathtt{11122},\mathtt{11212}$ for $11$ and
$\mathtt{111212},\mathtt{121122}$ for $13$. Write $u,v$ for
the labels $1,2$. Now $v-u=e=\pm1$ by the difference test, and
$L_r=-u+eS_r$, where $S_r$ is the sum of doubled cosines for the
positions marked $2$. For each word $\min S_r<-2$ and
$\max S_r>1$, as checked by the same trigonometric bounds.
If $e=1$, then $-2<u<0$ at every embedding, forcing $u=-1$
and $v=0$. If $e=-1$, then $-1<u<1$ everywhere, forcing $u=0$.
Both are impossible.

\emph{One nonreal pair.}
The last words are $\mathtt{AaAAA}$ and $\mathtt{AaAaaa}$,
respectively. The difference $A-\bar A$ is forced to be a root
of unity, so $A=x\pm i/2$ with $x$ real. The rotations include
$-x\pm s$ with $s>1.65$, since the coefficient of $\Im A$
has modulus above $3.3$ for some rotation and changes sign
under $r\mapsto-r$. Thus $-1.152<x<0.35$ at every embedding,
and $|A|^2=x^2+1/4<2$. Hence $A$ too is a root of unity and
$x^2=3/4$, contradicting the upper bound at the positive conjugate.

\subsection{The remaining field}
Outside the listed orbits we now have $N\mid420$. We give the
finite calculation in the full real field
$K_0=\QQ(\zeta_{420}+\zeta_{420}^{-1})$, of degree $48$.
Write $u_{st}=\zeta_3\zeta_5^s\zeta_7^t$ for $1\le s\le4$,
$1\le t\le6$. An integral basis consists of
\[
                  u_{st}+\bar u_{st},\qquad
                  i(u_{st}-\bar u_{st}).
\]
Indeed the products $i^e\zeta_3^j\zeta_5^s\zeta_7^t$ for
$e=0,1$, $j=1,2$ and the indicated $s,t$ span $\ZZ[\zeta_{420}]$
because the four orders are pairwise coprime. They form a basis
by the degree. Taking invariants under conjugation gives the claim.

Set $c_p(k)=p-1$ if $p\mid k$ and $-1$ otherwise for $p$ prime.
In the displayed basis the form $24M=\frac12\Tr_{K_0/\QQ}(\beta^2)$
is the orthogonal sum of the two integral matrices
\[
 (G_\pm)_{(s,t),(j,l)}
   =2c_5(s-j)c_7(t-l)\mp c_5(s+j)c_7(t+l).
\]
This follows by averaging at the four coprime factors separately.
Changing the sign of $i$ while fixing $\zeta_{105}$ gives
orthogonality. In view of Lemma~\ref{tracelemma}, the integer
$24M$ is at most $107$.

The calculation in \suppfile{lattice.py} factors each Gram matrix
as $L\operatorname{diag}(d_k)L^{\mathsf T}$ over $\QQ$ with $L$
unit lower triangular. In descending order it takes all integers
$x_k$ for which
$d_k(x_k+\sum_{j>k}L_{jk}x_j)^2$ fits in the remaining bound.
The two lists have $12\,177$ and $13\,641$ vectors, giving $41\,489$
pairs of total value at most $107$. There are $1\,459$ Galois
orbits. Indeed, modulo conjugation one can fix $\zeta_3$ and
independently multiply the indices modulo five and seven and change
the sign of the second block.

Test one vector per orbit under all embeddings. The cosine bounds
of Section~\ref{subsec:words} give intervals of radius at most
$10^{-9}\sum|x_j|$ for the values in basis coordinates $x_j$.
Discard a vector if any interval misses $[-2,2.801938]$.
The $221$ remaining vectors are identified exactly by their trace
pairings with the basis. Put $C_j=\zeta_{420}^j+\zeta_{420}^{-j}$.
The identities
\[
 C_j C_l=C_{j+l}+C_{j-l},\qquad
 \Tr_{K_0/\QQ}(C_j)=96\mu(m)/\varphi(m),\quad
 m=420/\gcd(420,j)
\]
give the pairings by summing primitive roots. Nondegeneracy of the
trace form identifies the survivors as
\[
 \{C_j:0\le j\le210\}\ \cup\
 \{1+C_j:j=30,35,42,60,90,120,126,150,175,180\}.
\]
The second set consists precisely of the orbits of $q_7-2$,
$q_{10}-2$, $q_{12}-2$ and $q_{14}-2$.

\begin{proof}[Proof of Proposition~\ref{prop:list}]
Lemma~\ref{tracelemma} provides two exceptional quadratics and
Lemma~\ref{lem:repeated14} gives $q_8,q_9$. The primes occurring
once contribute $q_{11},q_{13}$, the Haagerup and extended Haagerup
indices, and $\alpha$. The remaining field gives the last four
values. Conversely, the cosine expressions give the required
properties for $q_7,\ldots,q_{14}$. The remaining three quadratic and
two cyclic cubic fields are abelian, hence cyclotomic by Kronecker--Weber.
For both cubics the discriminant is $13^2$. Signs at rational
endpoints isolate the roots of the five polynomials in $(0,q_{14})$
and give the order in \eqref{eq:order}. For example, one may separate
the roots on a grid of step $1/100$ and bisect each interval sixteen
times, as in \suppfile{check_interval.py}.
\end{proof}

\subsection*{Verification of the finite calculations}
The supplementary files are available at
\begin{center}
\href{\githubroot}{\texttt{github.com/sebastienpalcoux/Frobenius-Indices}}.
\end{center}
The links below point to the version used in this paper. From the
\texttt{verification} directory, run
\supplink{verify_all.py}{\texttt{python3 verify\_all.py}} with assertions
enabled. The programs use only the standard library of Python~3.10 or
later. The \supplink{README.md}{verification guide} describes the
individual tests, and \suppfile{verification.txt} records their output.

\para{Arithmetic}
The program \suppfile{check_interval.py} isolates the roots in
Proposition~\ref{prop:list}. The programs \suppfile{trace_bound.py},
\suppfile{small_primes.py}, \suppfile{large_primes.py} and
\suppfile{lattice.py} implement the finite tests in this appendix.
The proof derives the conductor bound used in the enumeration.

\para{Rooted graphs and spectral weights}
The files \suppfile{check_residues.py} and \suppfile{check_q9.py}
verify the graph and residue calculations through $q_9$.
The programs \suppfile{path_residues.py} and \suppfile{local_checks.py}
check the initial paths, local inequalities and residue comparisons
for the five candidates in \eqref{eq:remaining}. The program
\suppfile{cubic_graphs.py} enumerates the two trees in
Lemma~\ref{lem:cubictrees} over $\QQ(\alpha)$ without a rank cutoff.
For Proposition~\ref{prop:next}, \suppfile{check_scope.py} checks the
residues and order computations.

\para{Computational certificate}
The file \suppfile{certificate.json} contains rational intervals for
the roots of the thirteen candidate polynomials, the incidence data
for both trees, their Gram characteristic polynomials and selected
eigenvectors. The program \suppfile{check_certificate.py} verifies
these finite data independently of the search programs. Exhaustiveness
follows from the arguments of Section~\ref{gap} and this appendix
together with the enumerations above.

\para{The rank-six ring and its powers}
The program \suppfile{check_rank_six.py} verifies the associativity
and character calculations in Section~\ref{sec:schop}.
The file \suppfile{check_center.py} checks the matrices, orbit sums
and field norms of Section~\ref{sec:center}. It also recovers the
multiset of central columns by a separate finite enumeration.
The proof of Theorem~\ref{thm:braid} uses no such enumeration.
The program \suppfile{verify_two_counts.py} checks the formulas
of Propositions~\ref{prop:ranks} and~\ref{prop:count} for $1\le n\le20$.
The proofs for general $n$ are independent of these checks.

\section*{Acknowledgments}
Sebastian Burciu was supported by the Romanian Ministry of Research,
Innovation and Digitization through CNCS--UEFISCDI, project
PN-IV-P1-PCE-2023-0264, within PNCDI~IV.
Sébastien Palcoux is supported by the National Natural Science Foundation
of China (NSFC) under Grant No.~12471031.

\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup\raggedright
\endgroup

\par\bigskip
\begin{samepage}
\begingroup\small\raggedright
\noindent\textsc{Sebastian Burciu}\\
Institute of Mathematics “Simion Stoilow” of the Romanian Academy,\\
P.O. Box 1-764, RO-014700 Bucharest, Romania\\
\href{mailto:sebastian.burciu@imar.ro}{\texttt{sebastian.burciu@imar.ro}}\par
\medskip
\noindent\textsc{Sébastien Palcoux}\\
Beijing Institute of Mathematical Sciences and Applications,\\
Huairou District, Beijing 101408, China\\
\href{mailto:sebastien.palcoux@gmail.com}{\texttt{sebastien.palcoux@gmail.com}}\par
\endgroup
\end{samepage}
\end{document}